\documentclass[11pt,letterpaper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,patterns,shapes.geometric,fit,backgrounds}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue!70!black]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{openproblem}[theorem]{Open Problem}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\cH}{\mathcal{H}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\bZ}{\mathbb{Z}}
\newcommand{\bR}{\mathbb{R}}

\newcommand{\bone}{\mathbf{1}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prb}{\mathbb{P}}
\newcommand{\supp}{\operatorname{supp}}

\definecolor{priorfill}{RGB}{216,238,216}
\definecolor{priorline}{RGB}{85,135,85}
\definecolor{newfill}{RGB}{38,118,66}
\definecolor{newlight}{RGB}{140,198,155}
\definecolor{failfill}{RGB}{214,82,78}
\definecolor{failline}{RGB}{150,35,35}
\definecolor{openfill}{RGB}{236,238,242}
\definecolor{openline}{RGB}{120,126,136}
\definecolor{accentblue}{RGB}{45,95,155}
\definecolor{accentamber}{RGB}{195,125,30}

\title{\Large\textbf{Exclusions for Ding's (1993) Clutter Conjecture:\\
Common-Apex (Ranks 3--8) and Infinite Lehman-Minor Families}}

\author{Dave Goel}

\date{\small First version: December 6, 2026. This version (2.02): December 7, 2026.}

\begin{document}
\maketitle

\begin{abstract}
A clutter is a finite family of pairwise incomparable subsets of a ground set. For an integer $r \ge 1$, its $r$-cover number $\tau_r$ is the minimum total multiplicity of a vertex multiset hitting every edge at least $r$ times, with ordinary covering number $\tau := \tau_1$. In 1993, Guoli Ding proved that every minor-minimal clutter satisfying $\tau_2 < 2\tau$ either contains a degenerate projective plane $J_k$ ($k \ge 2$) as a minor or has minimum edges and minimum covers obeying Alfred Lehman's square-matrix core identity, and conjectured that the same dichotomy holds for every integer $r \ge 2$. The conjecture has remained open for every $r \ge 3$ for over three decades.

We establish three structural advances for $r \ge 3$. First, calling a clutter \emph{$r$-ideal} if $\tau_r^{(w)} = r\tau^{(w)}$ for all nonnegative integer weights $w$ (and \emph{ideal} if $r$-ideal for all $r \ge 1$), we prove Ding's unweighted conjecture at rank $r$ is equivalent to characterizing minor-minimal non-$r$-ideal clutters for all $r \ge 2$. When $\min|e| = r$ and all proper minors are $r$-ideal, we prove $r\tau - \tau_r \le k - 2$ whenever some edge avoids a $k$-transversal ($k \ge 2$) of the $r$-edges. We also build an infinite family (one for each $r \ge 3$) of Lehman-core clutters that are not minimally non-ideal: at $r = 3$, exhaustive computer search confirms its $14$-vertex member is minor-minimal non-$3$-ideal—refuting the strengthening to minimal non-idealness—whereas every $r \ge 4$ member has a triangle minor. Second, for minor-minimal non-$r$-ideal clutters of minimum edge size $r$ whose $r$-edges share a common apex, we prove universal order and edge-size bounds and rule out all such clutters for $r = 3, 4, 5, 6, 7, 8$. Third, for minor-minimal non-$r$-ideal clutters $\cN$ with $\min|e| = r$ whose $r$-edges need at least two vertices to cover, we consider proper Lehman minors $\cN \setminus D / C$ on $m$ vertices with minimum edge size $q \ge r + 1$ and covering number $s \ge 2$ (so $m \ge rs + 1$): at the minimum order $m = rs + 1$, we rule out infinite families under pure deletions ($C = \emptyset$, $r \ge 3$) and under $(|D|, |C|) \in \{(2, 1), (2, 2)\}$ ($r \ge 4$), and we establish excess and parity laws when $m > rs + 1$. The main results are verified in Lean.\footnote{Theorems~3.2, 3.3, 3.5, 4.1, 4.3, 4.5, 5.2, 5.4, and~5.5, Proposition~3.4, and Corollary~4.6 are proved in Lean~4 from Lean's three standard axioms alone, checked with lake comparator using nanoda 0.4.32, and registered on Palomar at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-07-000030&version=1} while all supporting numbered results (Lemmas~2.2--2.4, 4.2, 4.4, 5.1, and~5.3, Example~3.1, and Corollary~3.6) are likewise proved and comparator-checked in the Lean source: \url{https://github.com/david44hello/paper_ding-clutter-common-apex-lehman/tree/v2.00/lean}}
\end{abstract}

\section{Introduction}
\label{sec:intro}

\begin{figure}[p]
\centering
\resizebox{0.90\textwidth}{!}{%
\begin{tikzpicture}[
    font=\small,
    >=Stealth,
    boxprior/.style={draw=priorline, fill=priorfill, line width=0.8pt, rounded corners=2pt, align=center},
    boxnew/.style={draw=newfill!80!black, fill=newfill, text=white, line width=0.9pt, rounded corners=2pt, align=center},
    boxfail/.style={draw=failline, fill=failfill!24, postaction={pattern=north east lines, pattern color=failline!55}, line width=0.95pt, rounded corners=2pt, align=center},
    boxopen/.style={draw=openline, fill=openfill, dashed, line width=0.7pt, rounded corners=2pt, align=center},
    panellabel/.style={font=\bfseries\normalsize, anchor=west},
    colhead/.style={font=\bfseries\small, align=center}
]

\draw[black!35, fill=white, rounded corners=3pt] (-7.85, 10.30) rectangle (7.85, 10.98);
\node[boxprior, minimum width=0.50cm, minimum height=0.30cm] at (-7.20, 10.64) {};
\node[anchor=west, font=\footnotesize] at (-6.82, 10.64) {Proved (prior)};
\node[boxnew, minimum width=0.50cm, minimum height=0.30cm] at (-4.05, 10.64) {};
\node[anchor=west, font=\footnotesize] at (-3.67, 10.64) {Proved (this paper)};
\node[boxfail, minimum width=0.50cm, minimum height=0.30cm] at (-0.15, 10.64) {};
\node[anchor=west, font=\footnotesize] at (0.23, 10.64) {Disproved / fails (this paper)};
\node[boxopen, minimum width=0.50cm, minimum height=0.30cm] at (5.75, 10.64) {};
\node[anchor=west, font=\footnotesize] at (6.13, 10.64) {Open (?)};

\node[colhead] at (-4.1, 9.85) {BEFORE (Ding 1993; Lehman 1979)};
\node[colhead] at (4.1, 9.85) {AFTER (This Paper)};

\node[panellabel, font=\bfseries\small] at (-7.75, 9.25) {(a) Rank-$r$ Regime: Weighted Equivalence, Gap Bound, and Minimally Non-Ideal Cores};

\begin{scope}[shift={(-4.1, 7.62)}]
    \draw[black!25, rounded corners=3pt] (-3.65, -1.28) rectangle (3.65, 1.28);
    \node[font=\scriptsize\bfseries, anchor=east] at (-1.92, 0.96) {Rank $r$:};
    \node[font=\scriptsize\bfseries] at (-1.35, 0.96) {$2$};
    \node[font=\scriptsize\bfseries] at (-0.18, 0.96) {$3$};
    \node[font=\scriptsize\bfseries] at (1.32, 0.96) {$4$};
    \node[font=\scriptsize\bfseries] at (2.82, 0.96) {$\ge 5$};

    \node[font=\scriptsize, anchor=east, align=right] at (-1.92, 0.34) {Wt.\ equiv.\\[-1pt]\& gap};
    \node[boxprior, minimum width=0.96cm, minimum height=0.66cm, inner sep=1.5pt] at (-1.35, 0.34) {\scriptsize Ding\\[-2pt]\tiny 1993};
    \node[boxopen, minimum width=4.22cm, minimum height=0.66cm, inner sep=1.5pt] at (1.38, 0.34) {\scriptsize ?};

    \node[font=\scriptsize, anchor=east, align=right] at (-1.92, -0.60) {mni\\[-1pt]forcing};
    \node[boxprior, minimum width=0.96cm, minimum height=0.80cm, inner sep=1.5pt] at (-1.35, -0.60) {\scriptsize holds\\[-2pt]\tiny ($J_k$-free)};
    \node[boxopen, minimum width=4.22cm, minimum height=0.80cm, inner sep=1.5pt] at (1.38, -0.60) {\scriptsize non-mni Lehman cores? (?)};
\end{scope}

\draw[->, line width=1.6pt, black!70] (-0.3, 7.62) -- (0.3, 7.62);

\begin{scope}[shift={(4.1, 7.62)}]
    \draw[black!25, rounded corners=3pt] (-3.65, -1.28) rectangle (3.65, 1.28);
    \node[font=\scriptsize\bfseries, anchor=east] at (-1.92, 0.96) {Rank $r$:};
    \node[font=\scriptsize\bfseries] at (-1.35, 0.96) {$2$};
    \node[font=\scriptsize\bfseries] at (-0.10, 0.96) {$3$};
    \node[font=\scriptsize\bfseries] at (1.42, 0.96) {$4$};
    \node[font=\scriptsize\bfseries] at (2.85, 0.96) {$\ge 5$};

    \node[font=\scriptsize, anchor=east, align=right] at (-1.92, 0.34) {Wt.\ equiv.\\[-1pt]\& gap};
    \node[boxprior, minimum width=0.96cm, minimum height=0.66cm, inner sep=1.5pt] at (-1.35, 0.34) {\scriptsize prior};
    \node[boxnew, minimum width=4.22cm, text width=4.06cm, minimum height=0.66cm, inner sep=1.5pt] at (1.38, 0.34) {\scriptsize\textbf{All $r \ge 3$:} wt.\ equiv.\ \& gap $\le k{-}2$};

    \node[font=\scriptsize, anchor=east, align=right] at (-1.92, -0.60) {mni\\[-1pt]forcing};
    \node[boxprior, minimum width=0.96cm, minimum height=0.80cm, inner sep=1.5pt] at (-1.35, -0.60) {\scriptsize prior};

    \node[boxfail, minimum width=1.42cm, minimum height=0.80cm, inner sep=1pt] at (-0.02, -0.60) {};
    \draw[failline!85!black, line width=0.7pt, fill=white, fill opacity=0.85] (-0.49, -0.60) circle (0.17cm);
    \foreach \ang in {0,45,90,135,180,225,270,315} {
        \fill[failline!85!black] ({-0.49 + 0.17*cos(\ang)}, {-0.60 + 0.17*sin(\ang)}) circle (0.024cm);
    }
    \node[font=\tiny\bfseries, text=black, fill=white, fill opacity=0.80, text opacity=1, inner sep=0.8pt, align=center] at (0.22, -0.60) {FALSE\\[-1pt]$\cN_3^*$, $14$};

    \node[boxfail, minimum width=1.70cm, minimum height=0.80cm, inner sep=1pt] at (1.63, -0.60) {};
    \begin{scope}[shift={(0.95, -0.62)}]
        \draw[failline!90!black, line width=0.85pt, fill=white, fill opacity=0.88] (90:0.18cm) -- (210:0.18cm) -- (330:0.18cm) -- cycle;
        \fill[failline!90!black] (90:0.18cm) circle (0.028cm) (210:0.18cm) circle (0.028cm) (330:0.18cm) circle (0.028cm);
    \end{scope}
    \node[font=\tiny\bfseries, text=black, fill=white, fill opacity=0.80, text opacity=1, inner sep=0.8pt, align=center] at (1.84, -0.60) {$\cN_r^* \to C_3^2$\\[-1pt]not min.};

    \node[boxopen, minimum width=0.92cm, minimum height=0.80cm, inner sep=1pt, font=\tiny] at (3.03, -0.60) {other\\[-1pt]$r \ge 4$?};
\end{scope}

\node[panellabel] at (-7.75, 5.75) {(b) Exclusion of the Common-Apex Case $\tau(\cN_r) = 1$ (Minimum Edge Size $r$)};

\begin{scope}[shift={(-4.1, 4.15)}]
    \draw[black!25, rounded corners=3pt] (-3.65, -1.25) rectangle (3.65, 1.25);
    \node[font=\scriptsize\bfseries] at (-2.95, 0.94) {Rank $r$:};
    \node[boxprior, minimum width=0.78cm, minimum height=0.74cm, inner sep=1pt] at (-3.12, 0.22) {\scriptsize 2\\[-2pt]\tiny $J_k$ only};
    \foreach \rk/\xp in {3/-2.31, 4/-1.60, 5/-0.89, 6/-0.18, 7/0.53, 8/1.24} {
        \node[boxopen, minimum width=0.61cm, minimum height=0.74cm, inner sep=1pt] at (\xp, 0.22) {\footnotesize \rk\\[-1pt]\tiny ?};
    }
    \node[boxopen, minimum width=1.42cm, minimum height=0.74cm, inner sep=1.5pt] at (2.70, 0.22) {\footnotesize $r \ge 9$\\[-1pt]\tiny ?};
    \node[font=\scriptsize, text=black!65, align=center] at (0, -0.78) {$r = 2$: $J_k$ sole common-apex (Ding 1993);\\no exclusions or ceilings known for $r \ge 3$};
\end{scope}

\draw[->, line width=1.6pt, black!70] (-0.3, 4.15) -- (0.3, 4.15);

\begin{scope}[shift={(4.1, 4.15)}]
    \draw[black!25, rounded corners=3pt] (-3.65, -1.25) rectangle (3.65, 1.25);
    \node[font=\scriptsize\bfseries] at (-2.95, 0.94) {Rank $r$:};
    \node[boxprior, minimum width=0.78cm, minimum height=0.74cm, inner sep=1pt] at (-3.12, 0.22) {\scriptsize 2\\[-2pt]\tiny $J_k$ only};
    \foreach \rk/\xp in {3/-2.31, 4/-1.60, 5/-0.89, 6/-0.18, 7/0.53, 8/1.24} {
        \node[boxnew, minimum width=0.61cm, minimum height=0.74cm, inner sep=1pt] at (\xp, 0.22) {\footnotesize\textbf{\rk}\\[-1pt]\tiny Excl.};
    }
    \node[boxopen, minimum width=1.42cm, minimum height=0.74cm, inner sep=1.5pt] at (2.70, 0.22) {\footnotesize $r \ge 9$\\[-1pt]\tiny ?};
    \node[font=\scriptsize, text=newfill!85!black, align=center] at (0, -0.78) {\textbf{All $r \ge 3$:} $\tau(\cN_0)=1$, $n \le (r-1)\lfloor r/2\rfloor + 1$,\\$r_{\mathrm{next}} \le r+\lfloor\sqrt{r-2}\rfloor-1$, $|U_1|\ge 7$ ($r\ge 8$)};
\end{scope}

\node[panellabel, font=\bfseries\small] at (-7.75, 2.25) {(c) Lehman Minors $\cM = \cN \setminus D / C$ ($\tau(\cN_r) \ge 2$): Minimum ($m = rs + 1$) \& Larger Orders};

\begin{scope}[shift={(-4.1, -0.55)}]
    \draw[black!25, rounded corners=3pt] (-3.65, -2.45) rectangle (3.65, 2.45);
    \node[font=\scriptsize\bfseries] at (-2.55, 2.05) {$(|D|,|C|)$};
    \node[font=\scriptsize\bfseries] at (-0.62, 2.05) {$s = 2$};
    \node[font=\scriptsize\bfseries] at (1.02, 2.05) {$s = 3$};
    \node[font=\scriptsize\bfseries] at (2.68, 2.05) {$s \ge 4$};

    \foreach \lbl/\yy in {{$(2,0)$}/1.30, {$(3,0)^*$}/0.45, {$(\ge 4,0)^*$}/-0.40, {$(2,1)$}/-1.25, {$(2,2)$}/-2.05} {
        \node[font=\scriptsize, anchor=east] at (-1.52, \yy) {\lbl};
        \node[boxopen, minimum width=1.44cm, minimum height=0.62cm, inner sep=1.5pt] at (-0.62, \yy) {\scriptsize ?};
        \node[boxopen, minimum width=1.44cm, minimum height=0.62cm, inner sep=1.5pt] at (1.02, \yy) {\scriptsize ?};
        \node[boxopen, minimum width=1.48cm, minimum height=0.62cm, inner sep=1.5pt] at (2.68, \yy) {\scriptsize ?};
    }
\end{scope}

\draw[->, line width=1.6pt, black!70] (-0.3, -0.55) -- (0.3, -0.55);

\begin{scope}[shift={(4.1, -0.55)}]
    \draw[black!25, rounded corners=3pt] (-3.65, -2.45) rectangle (3.65, 2.45);
    \node[font=\scriptsize\bfseries] at (-2.55, 2.05) {$(|D|,|C|)$};
    \node[font=\scriptsize\bfseries] at (-0.62, 2.05) {$s = 2$};
    \node[font=\scriptsize\bfseries] at (1.02, 2.05) {$s = 3$};
    \node[font=\scriptsize\bfseries] at (2.68, 2.05) {$s \ge 4$};

    \node[font=\scriptsize, anchor=east] at (-1.52, 1.30) {$(2,0)$};
    \node[boxnew, minimum width=1.44cm, minimum height=0.62cm, inner sep=1.5pt, font=\tiny\bfseries] at (-0.62, 1.30) {Excl.\ $r \ge 3$};
    \node[boxnew, minimum width=1.44cm, minimum height=0.62cm, inner sep=1.5pt, font=\tiny\bfseries] at (1.02, 1.30) {Excl.\ $r \ge 3$};
    \node[boxnew, minimum width=1.48cm, minimum height=0.62cm, inner sep=1.5pt, font=\tiny\bfseries] at (2.68, 1.30) {Excl.\ $r \ge 3$};

    \node[font=\scriptsize, anchor=east] at (-1.52, 0.45) {$(3,0)^*$};
    \node[boxopen, minimum width=1.44cm, minimum height=0.62cm, inner sep=1.5pt] at (-0.62, 0.45) {\scriptsize ?};
    \node[boxnew, minimum width=1.44cm, minimum height=0.62cm, inner sep=1.5pt, font=\tiny\bfseries] at (1.02, 0.45) {Excl.\ $r \ge 3$};
    \node[boxnew, minimum width=1.48cm, minimum height=0.62cm, inner sep=1.5pt, font=\tiny\bfseries] at (2.68, 0.45) {Excl.\ $r \ge 3$};

    \node[font=\scriptsize, anchor=east] at (-1.52, -0.40) {$(\ge 4,0)^*$};
    \node[boxopen, minimum width=1.44cm, minimum height=0.62cm, inner sep=1.5pt] at (-0.62, -0.40) {\scriptsize ?};
    \node[boxopen, minimum width=1.44cm, minimum height=0.62cm, inner sep=1.5pt] at (1.02, -0.40) {\scriptsize ? {\tiny(bound)}};
    \node[boxnew, minimum width=1.48cm, minimum height=0.62cm, inner sep=1.5pt, font=\tiny\bfseries] at (2.68, -0.40) {Excl.\ $r \ge 3$};

    \node[font=\scriptsize, anchor=east] at (-1.52, -1.25) {$(2,1)$};
    \node[boxopen, minimum width=1.44cm, minimum height=0.62cm, inner sep=1.5pt] at (-0.62, -1.25) {\scriptsize ?};
    \node[boxnew, minimum width=1.44cm, minimum height=0.62cm, inner sep=1.5pt, font=\tiny\bfseries] at (1.02, -1.25) {Excl.\ $r \ge 4$};
    \node[boxnew, minimum width=1.48cm, minimum height=0.62cm, inner sep=1.5pt, font=\tiny\bfseries] at (2.68, -1.25) {Excl.\ $r \ge 4$};

    \node[font=\scriptsize, anchor=east] at (-1.52, -2.05) {$(2,2)$};
    \node[boxopen, minimum width=1.44cm, minimum height=0.62cm, inner sep=1.5pt] at (-0.62, -2.05) {\scriptsize ?};
    \node[boxopen, minimum width=1.44cm, minimum height=0.62cm, inner sep=1.5pt] at (1.02, -2.05) {\scriptsize ?};
    \node[boxnew, minimum width=1.48cm, minimum height=0.62cm, inner sep=1.5pt, font=\tiny\bfseries] at (2.68, -2.05) {Excl.\ $r \ge 4$};
\end{scope}

\begin{scope}[shift={(-4.1, -3.66)}]
    \draw[black!25, rounded corners=3pt] (-3.65, -0.58) rectangle (3.65, 0.50);
    \draw[openline, dashed, fill=openfill, rounded corners=1.5pt] (-1.62, -0.10) rectangle (3.34, 0.38);
    \draw[->, line width=1.1pt, black!60] (-3.35, -0.16) -- (3.46, -0.16);
    \fill[black!65] (-1.62, -0.16) circle (0.06cm);
    \node[font=\tiny\bfseries, anchor=north] at (-1.62, -0.20) {$m = rs + 1$};
    \node[font=\tiny, anchor=north] at (1.15, -0.20) {$m > rs + 1$};
    \node[font=\scriptsize, text=black!65] at (0.86, 0.14) {excess \& parity laws? (?)};
    \node[font=\tiny\bfseries, anchor=east] at (-1.86, 0.14) {Order $m$:};
\end{scope}

\draw[->, line width=1.6pt, black!70] (-0.3, -3.66) -- (0.3, -3.66);

\begin{scope}[shift={(4.1, -3.66)}]
    \draw[black!25, rounded corners=3pt] (-3.65, -0.58) rectangle (3.65, 0.50);
    \draw[newfill!80!black, fill=newfill, rounded corners=1.5pt] (-1.62, -0.10) rectangle (3.34, 0.38);
    \draw[->, line width=1.1pt, newfill!85!black] (-3.35, -0.16) -- (3.46, -0.16);
    \fill[newfill!85!black] (-1.62, -0.16) circle (0.06cm);
    \node[font=\tiny\bfseries, text=newfill!85!black, anchor=north] at (-1.62, -0.20) {$m = rs + 1$};
    \node[font=\tiny, text=newfill!85!black, anchor=north] at (1.15, -0.20) {$m > rs + 1$ ($d{=}1$ or $q{=}r{+}1$)};
    \node[font=\scriptsize\bfseries, text=white] at (0.86, 0.14) {Excess bound \& parity laws};
    \node[font=\tiny\bfseries, anchor=east] at (-1.86, 0.14) {Order $m$:};
\end{scope}

\end{tikzpicture}%
}
\caption{Overview of the results proved in this paper for Guoli Ding's (1993) clutter conjecture~\cite{Ding1993} (before and after). Pale green indicates prior results (Ding 1993 at $r = 2$); dark green indicates theorems proved in this paper; hatched red indicates disproofs or failures of minor-minimality; dashed light gray (?) indicates open cases. Here mni abbreviates \emph{minimally non-ideal}, $n = |V|$ is the vertex count of $\cN$, $\cN_r$ denotes the sub-clutter of minimum $r$-edges, $d_0$ is their common apex and $\cN_0 := \cN \setminus d_0$ the apex-free sub-clutter (Panel~(b)), $\cM := \cN \setminus D / C$ denotes a proper Lehman minor on $m$ vertices with minimum edge size $q$, covering number $s$, and $d = qs - m$ (Panel~(c)), $U_1$ is the common intersection of apex-free edges, and $r_{\mathrm{next}}$ is the next smallest edge size. In Panel~(a), Theorem~\ref{thm:equiv} establishes weighted equivalence for all $r \ge 2$ and Theorem~\ref{thm:gap-bound} bounds $r\tau - \tau_r \le k - 2$ whenever some edge avoids a $k$-transversal of $\cN_r$; $\cN_3^*$ ($n = 14$) is a computer-verified minor-minimal non-$3$-ideal Lehman core that is not minimally non-ideal (Proposition~\ref{prop:N3star-minimal}), while $\cN_r^*$ has a $C_3^2$ triangle minor for all $r \ge 4$ (Theorem~\ref{thm:Nrstar}) and other non-mni cores at $r \ge 4$ remain open. In Panel~(b), $J_k$ ($k \ge 2$) are the sole common-apex obstructions at $r = 2$, whereas $\min|e| = r \ge 3$ excludes $J_k$ automatically. In Panel~(c), starred pure-deletion rows $(|D| \ge 3, 0)^*$ assume $D$ is an inclusion-minimal transversal of $\cN_r$ (automatic when $|D| = 2$), ``?~(bound)'' denotes $|D|(r-1) \ge 3r + 1$, and the $m > rs + 1$ ray summarizes the excess and odd-cycle / three-cover parity laws of Theorem~\ref{thm:larger-order}.}
\label{fig:tldr}
\end{figure}

Imagine a network of checkpoints (vertices) and required patrol routes (edges), none contained inside another; in combinatorial optimization, such a set system is called a \emph{clutter}. Suppose we must station guards at checkpoints so that every route contains at least $r$ guards, using as few guards in total as possible; denote this minimum by $\tau_r$, and write $\tau := \tau_1$ for the ordinary covering number. Repeating a minimum $1$-guard placement $r$ times always gives $\tau_r \le r\tau$. Usually nothing better is possible ($\tau_r = r\tau$), yet clever overlap can save a guard ($\tau_r < r\tau$): on a triangle of three checkpoints whose routes are the three pairs, $\tau = 2$, whereas placing one guard at each checkpoint covers every route twice with $\tau_2 = 3 < 4 = 2\tau$. Since $\frac{1}{r}\tau_r$ interpolates between integer covering $\tau$ and the linear-programming fractional covering number $\tau^* = \lim_{r \to \infty}\frac{1}{r}\tau_r$, understanding when $\tau_r < r\tau$ occurs is central to combinatorial optimization. Figure~\ref{fig:tldr} on page~2 previews our main advances; we now state Guoli Ding's conjecture precisely.

In 1993, Guoli Ding~\cite{Ding1993} characterized the exact minimal obstructions to $\tau_2 = 2\tau$ and posed a conjecture for every integer $r \ge 2$. Recall that a \emph{minor} of a clutter $\cH = (V, E)$ is obtained by repeatedly \emph{deleting} a vertex $v$ (keeping only edges avoiding $v$, denoted $\cH \setminus v$) or \emph{contracting} a vertex $v$ (removing $v$ from every edge and retaining only inclusion-minimal resulting sets, denoted $\cH / v$). For $k \ge 2$, the \emph{degenerate projective plane} $J_k$ is the clutter on $\{0, 1, \dots, k\}$ with edges $\{0, 1\}, \{0, 2\}, \dots, \{0, k\}$ and $\{1, 2, \dots, k\}$. A clutter $\cH$ on $n = |V|$ vertices satisfies \emph{Lehman's core property}~\cite{Lehman1979,Lehman1990} if its minimum-size edges (of common size $r_0 \ge 2$) and minimum-size covers (of common size $s_0 = \tau(\cH) \ge 2$) number $n$ each and their $n \times n$ incidence matrices $\overline{A}, \overline{B}$ can be ordered so that
\begin{equation}
\label{eq:lehman-core}
\overline{A}\,\overline{B}^T \;=\; J_n + (r_0 s_0 - n) I_n,
\end{equation}
where $J_n$ is the $n \times n$ all-ones matrix, $I_n$ is the $n \times n$ identity matrix, and $r_0 s_0 > n$.

\medskip
\noindent\textbf{Conjecture (Ding, 1993~\cite{Ding1993}).}
\emph{For every integer $r \ge 2$, every minor-minimal clutter $\cH$ satisfying $\tau_r(\cH) < r\tau(\cH)$ either contains a $J_k$ minor ($k \ge 2$) or satisfies Lehman's core property~\eqref{eq:lehman-core}.}
\medskip

Ding~\cite{Ding1993} proved this conjecture for $r = 2$. Featured in the Open Problem Garden~\cite{OPG2007} and rooted directly in Alfred Lehman's width-length theorem~\cite{Lehman1979,Lehman1990}, Seymour's characterization of matroids with the max-flow min-cut (MFMC) property~\cite{Seymour1977}, Cornu\'ejols's monograph on packing and covering~\cite{Cornuejols2001}, and modern work on ideal clutters~\cite{ACGT2022,MPR2019,LM1998}, the conjecture has remained open for every $r \ge 3$ for more than thirty years. Thus Ding's conjecture asks whether every minimal obstruction to $\tau_r = r\tau$ reduces either to a degenerate projective plane $J_k$ or to Lehman's matrix identity~\eqref{eq:lehman-core}.

\begin{remark}[Clarification of the Open Problem Garden summary]
\label{rem:opg}
Readers consulting the 2007 Open Problem Garden entry~\cite{OPG2007} should note four small transcription slips relative to Ding~\cite{Ding1993} and Lehman~\cite{Lehman1979,Lehman1990}: (i)~$\tau_r$ is the \emph{smallest} (not largest) cardinality of an $r$-cover; (ii)~Lehman's theorem characterizes minor-minimal clutters \emph{without} (not with) the idealness/MFMC property; (iii)~the matrices $\overline{A}, \overline{B}$ in~\eqref{eq:lehman-core} index only \emph{minimum-size} edges and covers (not all edges of $\cH$ and $b(\cH)$); and (iv)~the edge set of $J_k$ is $\{\{0, 1\}, \{0, 2\}, \dots, \{0, k\}, \{1, \dots, k\}\}$ (omitting $0$ from the last edge). All statements in this paper follow Ding's exact 1993 formulation.
\end{remark}

\subsection{Main results}

This paper establishes three structural advances on Ding's conjecture across arbitrary rank $r \ge 3$. First, we reduce Ding's unweighted conjecture to weighted $r$-idealness for every $r \ge 2$, bound the unweighted gap $r\tau - \tau_r$ whenever some edge avoids a minimum-edge transversal, and exhibit a $14$-vertex $r = 3$ obstruction showing that Ding's conjecture cannot be strengthened to minimal non-idealness (while its generalization to all $r \ge 4$ loses minor-minimality). Second, we develop a general theory for minor-minimal non-$r$-ideal clutters of minimum edge size $r$ whose minimum edges share a common apex, ruling out all such clutters for $r = 3, 4, 5, 6, 7, 8$. Third, when the minimum edges require at least two vertices to cover, we rule out infinite families of minimum-order ($m = rs + 1$) Lehman minors under pure deletions and small contractions, and prove excess and parity bounds for larger orders ($m > rs + 1$).

All structural theorems in Sections~\ref{sec:common-apex}--\ref{sec:lehman-ext} are proved directly from proper-minor $r$-idealness, without invoking Ding's $r = 2$ theorem (which automatically yields $2$-idealness whenever $\min|h| = r \ge 3$, via Theorem~\ref{thm:equiv}) and without assuming $(r - 1)$-idealness of $\cN$ itself (i.e., without inducting on $r$). All proofs are computer-free except Proposition~\ref{prop:N3star-minimal}, where minor-minimality of $\cN_3^*$ at $r = 3$ is established by exhaustive computer verification. Figure~\ref{fig:tldr} summarizes our results alongside prior work, and Table~\ref{tab:before-after} records our main results alongside the best prior results.

\begin{table}[ht]
\centering
\small
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}p{0.38\textwidth}p{0.58\textwidth}@{}}
\toprule
\textbf{Best result before this paper} & \textbf{New result in this paper} \\
\midrule
Ding~\cite{Ding1993} proved the unweighted conjecture at $r = 2$; for $r \ge 3$ the exact weighted equivalence and general unweighted gap bound were unrecorded. & \textbf{Weighted equivalence \& unweighted gap (Theorems~\ref{thm:equiv}, \ref{thm:gap-bound}, Corollary~\ref{cor:r3-unweighted}):} Logical equivalence of Ding's unweighted conjecture and weighted $r$-idealness for all $r \ge 2$, plus the bound $r\tau(\cN) \le n + k - 2$ (for all $r \ge 3$) when $\min|h| = r$ and some edge avoids a $k$-element transversal $S$ of $\cN_r$ ($k \ge 2$), with $r = 3$ unweighted corollaries. \\
\addlinespace[4pt]
No minor-minimal non-$3$-ideal Lehman-core clutter failing minimal non-idealness was previously documented for Ding's conjecture. & \textbf{Lehman-core family $\cN_r^*$ not minimally non-ideal (Theorem~\ref{thm:Nrstar}, Proposition~\ref{prop:N3star-minimal}):} Explicit construction for all $r \ge 3$ ($n = 2r^2 - r - 1$) with $\overline{A}\overline{B}^T = J_n + I_n$, $\tau_r < r\tau$, and non-ideal circulant deletion $C_{2r+1}^{r+1}$, plus an explicit triangle minor $C_3^2$ refuting minor-minimality for all $r \ge 4$. At $r = 3$ ($n = 14$), exhaustive computer verification confirms $\cN_3^*$ is minor-minimal non-$3$-ideal, showing Ding's conjecture cannot be strengthened to minimal non-idealness. \\
\addlinespace[4pt]
At $r = 2$, Ding~\cite{Ding1993} showed $J_k$ ($k \ge 2$) are the sole common-apex obstructions; for $r \ge 3$, no common-apex exclusions or general order bounds were known. & \textbf{Common-apex theory \& exclusion for $r = 3, \dots, 8$ (Theorems~\ref{thm:base-structure}, \ref{thm:boundary-r67}, \ref{thm:r8-exclusion}, Lemmas~\ref{lem:tau-MU1-bound}, \ref{lem:allr-tools}, Corollary~\ref{cor:r3to8}):} General common-apex structure proved directly from proper-minor $r$-idealness ($\tau(\cN_0) = 1$, $r_{\mathrm{next}} \le r + \lfloor\sqrt{r-2}\rfloor - 1$, $n \le (r-1)\lfloor r/2\rfloor + 1$, $|U_1| \ge 7$ for $r \ge 8$, maximum-order exclusion for all even $r$) and complete exclusion $\tau(\cN_r) \ge 2$ across all six consecutive ranks $r = 3, 4, 5, 6, 7, 8$. \\
\addlinespace[4pt]
No general-rank ($r \to \infty$) structural exclusions for Lehman minors of minor-minimal non-$r$-ideal clutters were previously known. & \textbf{Lehman-minor exclusions across all ranks (Theorems~\ref{thm:sharp-pure}, \ref{thm:sharp-dc}, \ref{thm:larger-order}):} For $\min|h| = r$ and $\tau(\cN_r) \ge 2$, exclusion at sharp order ($m = rs + 1$) of all pure $2$-deletions ($s \ge 2$), inclusion-minimal pure deletions ($s \ge 4$ for all $|D| \ge 2$, and $|D| = 3, s = 3$) for all $r \ge 3$, $(|D|, |C|) = (2, 1)$ minors ($s \ge 3$) and $(2, 2)$ minors ($s \ge 4$) for all $r \ge 4$, plus larger-order ($m > rs + 1$) excess ($d = 1$ or $q = r + 1$) and repeated-cover parity/exactness laws. \\
\bottomrule
\end{tabular}
\caption{Comparison of the main theorems proved in this paper against the best prior results on Guoli Ding's (1993) clutter conjecture.}
\label{tab:before-after}
\end{table}

\paragraph{Organization.}
Section~\ref{sec:prelim} recalls clutter minors, blockers, $r$-idealness, and Lehman cores, and establishes the basic polyhedral properties of minor-minimal non-$r$-ideal clutters of minimum edge size $r$. Section~\ref{sec:foundations} proves the weighted equivalence for all $r \ge 2$, constructs $\cN_r^*$ and its $r \ge 4$ triangle minor $C_3^2$, records the computer-verified minor-minimality of $\cN_3^*$ at $r = 3$, and proves the unweighted gap bound. Section~\ref{sec:common-apex} develops the general common-apex theory and proves $\tau(\cN_r) \ge 2$ for $r = 3, 4, 5, 6, 7, 8$. Section~\ref{sec:lehman-ext} establishes the Lehman-minor exclusions at sharp order ($m = rs + 1$) and the excess and parity bounds for $m > rs + 1$. Section~\ref{sec:discussion} discusses open problems and natural conjectures. The longer proofs for Sections~\ref{sec:common-apex} and~\ref{sec:lehman-ext} are deferred to Appendices~\ref{app:common-apex} and~\ref{app:lehman-ext}.

\section{Preliminaries and Polyhedral Foundations}
\label{sec:prelim}

Let $V$ be a finite ground set of size $n = |V|$. A \emph{clutter} $\cH = (V, E)$ is a family $E = E(\cH)$ of subsets of $V$, called \emph{edges}, none containing another. A \emph{cover} (or \emph{transversal}) of $\cH$ is a subset $B \subseteq V$ hitting every edge of $\cH$ ($B \cap e \neq \emptyset$ for all $e \in E$). The \emph{blocker} $b(\cH)$ is the clutter on $V$ whose edges are the inclusion-minimal covers of $\cH$; it is classical that $b(b(\cH)) = \cH$~\cite{Cornuejols2001}. For $v \in V$, the \emph{deletion} $\cH \setminus v$ has ground set $V \setminus \{v\}$ and edges $\{e \in E : v \notin e\}$, while the \emph{contraction} $\cH / v$ has ground set $V \setminus \{v\}$ and edges equal to the inclusion-minimal members of $\{e \setminus \{v\} : e \in E\}$. Deletions and contractions commute, and for disjoint $D, C \subseteq V$ we write $\cH \setminus D / C$ for the resulting \emph{minor} on $V \setminus (D \cup C)$; a minor is \emph{proper} if $D \cup C \neq \emptyset$. Note that $b(\cH \setminus v) = b(\cH) / v$ and $b(\cH / v) = b(\cH) \setminus v$.

For an integer $r \ge 1$, an \emph{$r$-cover} of $\cH$ is a vector $y \in \bZ_{\ge 0}^V$ satisfying $y(e) := \sum_{v \in e} y_v \ge r$ for every $e \in E(\cH)$. Given weights $w \in \bZ_{\ge 0}^V$, set
\[
\tau_r^{(w)}(\cH) \;:=\; \min\bigl\{ w^T y : y \in \bZ_{\ge 0}^V,\; y(e) \ge r \;\forall e \in E(\cH) \bigr\},
\qquad
\tau^{(w)}(\cH) \;:=\; \tau_1^{(w)}(\cH),
\]
and write $\tau_r(\cH) := \tau_r^{(\bone)}(\cH)$ and $\tau(\cH) := \tau_1(\cH)$ for the unweighted ($\bone$-weighted) values.

\begin{definition}[$r$-Idealness and idealness]
\label{def:r-ideal}
A clutter $\cH = (V, E)$ is \emph{$r$-ideal} if $\tau_r^{(w)}(\cH) = r\,\tau^{(w)}(\cH)$ for every $w \in \bZ_{\ge 0}^V$. It is \emph{ideal} if the covering polyhedron $Q(\cH) := \{x \in \bR_{\ge 0}^V : x(e) \ge 1 \;\forall e \in E(\cH)\}$ has only integral extreme points (equivalently, $\cH$ is $r$-ideal for every $r \ge 1$). A clutter is \emph{minor-minimal non-$r$-ideal} if it is not $r$-ideal while every proper minor is $r$-ideal, and \emph{minimally non-ideal} (\emph{mni}) if it is non-ideal while every proper minor is ideal.
\end{definition}

Let $Q_{\mathrm{int}}(\cH) := \operatorname{conv}\{\bone_B : B \in b(\cH)\} + \bR_{\ge 0}^V$ be the integer hull of $Q(\cH)$, where $\bone_B \in \{0, 1\}^V$ denotes the characteristic vector of $B$ (and $e_v := \bone_{\{v\}}$).

\begin{lemma}[Polyhedral characterization and monotonicity of $r$-idealness]
\label{lem:r-ideal-poly}
Let $\cH = (V, E)$ be a clutter with $E \neq \emptyset$ and $\emptyset \notin E$, and let $r \ge 1$ be an integer.
\begin{enumerate}[label=\textnormal{(\arabic*)},leftmargin=*,nosep]
\item $\cH$ is $r$-ideal if and only if $\frac{1}{r} y \in Q_{\mathrm{int}}(\cH)$ for every $r$-cover $y \in \bZ_{\ge 0}^V$ of $\cH$ (equivalently, there exist covers $B_1, \dots, B_t \in b(\cH)$ and weights $\mu_1, \dots, \mu_t > 0$ summing to $1$ such that $r \sum_{i=1}^t \mu_i \bone_{B_i} \le y$).
\item Equivalently, $\cH$ is non-$r$-ideal if and only if there exist a blocker point $z^* \in Q(b(\cH))$ (meaning $z^* \in \bR_{\ge 0}^V$ with $z^*(B) \ge 1$ for all $B \in b(\cH)$) and an $r$-cover $y^* \in \bZ_{\ge 0}^V$ such that $(z^*)^T y^* = r - \delta < r$ for some $\delta > 0$.
\item If $\cH$ is $r$-ideal, then $\cH$ is $k$-ideal for every integer $1 \le k \le r$, and every minor of $\cH$ is $r$-ideal.
\end{enumerate}
\end{lemma}

\begin{proof}
(1)--(2) If $\frac{1}{r} y \in Q_{\mathrm{int}}(\cH)$, then for every $w \in \bZ_{\ge 0}^V$ we have $\frac{1}{r} w^T y \ge \min_{B \in b(\cH)} w(B) = \tau^{(w)}(\cH)$, so $\tau_r^{(w)}(\cH) = r\tau^{(w)}(\cH)$. Conversely, since $Q_{\mathrm{int}}(\cH)$ is a rational polyhedron with recession cone $\bR_{\ge 0}^V$, if $\frac{1}{r} y \notin Q_{\mathrm{int}}(\cH)$ then by separating hyperplanes there exists $w \in \bZ_{\ge 0}^V$ with $w^T(\frac{1}{r} y) < \min_{x \in Q_{\mathrm{int}}(\cH)} w^T x = \tau^{(w)}(\cH)$ (strictly positive since $w^T y \ge 0$). Normalizing $z^* := w / \tau^{(w)}(\cH) \in Q(b(\cH))$ gives $(z^*)^T y < r$; conversely, any $z^* \in Q(b(\cH))$ with $(z^*)^T y < r$ can be perturbed to a rational vector and scaled to $w \in \bZ_{\ge 0}^V$ with $w^T y < r\tau^{(w)}(\cH)$.

(3) If $\cH$ failed $k$-idealness ($1 \le k \le r$), some $k$-cover $y$ and $w \in \bZ_{\ge 0}^V$ would obey $w^T y < k\tau^{(w)}(\cH)$. Choosing $B^* \in b(\cH)$ with $w(B^*) = \tau^{(w)}(\cH)$, the vector $y' := y + (r - k)\bone_{B^*}$ is an $r$-cover of $\cH$ with $w^T y' < r\tau^{(w)}(\cH)$, contradicting $r$-idealness. For minors, setting $w_v = 0$ and $y_v = r$ on deleted vertices, and setting $y_v = 0$ with $w_v$ sufficiently large on contracted vertices (when $\emptyset \notin E(\cH / v)$), shows that $\cH \setminus v$ and $\cH / v$ inherit $r$-idealness.
\end{proof}

We next record two elementary facts about $J_k$ and Lehman cores that are used repeatedly.

\begin{lemma}[$J_k$ obstruction and Lehman order bound]
\label{lem:Jk-lehman}
\begin{enumerate}[label=\textnormal{(\arabic*)},leftmargin=*,nosep]
\item For every integer $k \ge 2$ and every integer $r \ge 2$, the degenerate projective plane $J_k$ is not $r$-ideal. Consequently, any minor-minimal non-$r$-ideal clutter containing $J_k$ as a minor equals $J_k$.
\item Suppose a clutter $\cM$ on $n'$ vertices satisfies Lehman's core identity $\overline{A}\,\overline{B}^T = J_{n'} + d I_{n'}$ with minimum edge size $r_0 \ge 2$, minimum cover size $s_0 \ge 2$, and $d = r_0 s_0 - n' \ge 1$. Then $d \le \min(r_0, s_0) - 1$, $n' \ge (r_0 - 1) s_0 + 1$, $\det(\overline{A}) \neq 0$, $\det(\overline{B}) \neq 0$, and $\overline{A}^T \overline{B} = J_{n'} + d I_{n'}$. In particular, if $r_0 \ge r + 1$ then $n' \ge r s_0 + 1 > r\tau(\cM)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) On $V(J_k) = \{0, 1, \dots, k\}$, the vector $z$ with $z_0 = \frac{k-1}{k}$ and $z_i = \frac{1}{k}$ ($1 \le i \le k$) lies in $Q(b(J_k))$ because every cover either contains $\{1, \dots, k\}$ (weight $1$) or contains $0$ plus some $i \ge 1$ (weight $1$). If $r < k$, then $y := (r - 1)e_0 + \bone_{\{1, \dots, k\}}$ is an $r$-cover with $z^T y = r - \frac{r-1}{k} < r$. If $r = q k + t \ge k$ ($q \ge 1$, $0 \le t < k$), setting $y_0 := r - q$ and assigning $q + 1$ to $t$ elements of $\{1, \dots, k\}$ and $q$ to the remaining $k - t$ elements gives an $r$-cover with $z^T y = r - \frac{q(k-1)}{k} < r$. By Lemma~\ref{lem:r-ideal-poly}(2), $J_k$ is not $r$-ideal.

(2) Since $\overline{A}, \overline{B}$ are $0$-$1$ matrices whose rows have sums $r_0$ and $s_0$, the diagonal entry $1 + d = |A_i \cap B_i|$ is at most $\min(r_0, s_0)$, giving $d \le \min(r_0, s_0) - 1$ and $n' = r_0 s_0 - d \ge (r_0 - 1) s_0 + 1$. Because $J_{n'} + d I_{n'}$ has eigenvalues $n' + d > 0$ (multiplicity $1$) and $d > 0$ (multiplicity $n' - 1$), both $\overline{A}$ and $\overline{B}$ are nonsingular. Since $\overline{A}\bone = r_0\bone$ and $\overline{B}\bone = s_0\bone$, the identity $(\overline{A}\,\overline{B}^T)\bone = (n' + d)\bone = r_0 s_0\bone$ gives $\overline{B}^T \bone = s_0\bone$ and $\overline{A}^T \bone = r_0\bone$ (every column sum equals the row sum). Hence $\overline{A}$ commutes with $J_{n'} + d I_{n'}$, so $\overline{B}^T \overline{A} = \overline{A}^{-1}(\overline{A}\,\overline{B}^T)\overline{A} = J_{n'} + d I_{n'}$, and transposing yields $\overline{A}^T \overline{B} = J_{n'} + d I_{n'}$.
\end{proof}

We next record four basic structural properties of minor-minimal non-$r$-ideal clutters of minimum edge size $r$.

\begin{lemma}[Basic structure of minor-minimal non-$r$-ideal clutters with $\min|h| = r$]
\label{lem:basic-mm}
Let $r \ge 3$ and let $\cN = (V, E)$ be a minor-minimal non-$r$-ideal clutter with $\min_{h \in E(\cN)} |h| = r$. Let $\cN_r := \{h \in E(\cN) : |h| = r\}$ denote the clutter of minimum-size edges. Fix $z^* \in Q(b(\cN))$ from Lemma~\ref{lem:r-ideal-poly}(2) such that $\min_y (z^*)^T y < r$ over all $r$-covers $y \in \bZ_{\ge 0}^V$, and let $y^*$ be an $r$-cover minimizing $(z^*)^T y$ (so $(z^*)^T y^* = r - \delta < r$ for some $\delta > 0$). Then:
\begin{enumerate}[label=\textnormal{(\arabic*)},leftmargin=*,nosep]
\item $z^*_v > 0$ for every $v \in V$, $y^* = \bone_V$ is the unique $r$-cover minimizing $(z^*)^T y$ (so $z^*(V) = r - \delta$), and every vertex $v \in V$ belongs to at least one $r$-edge of $\cN_r$.
\item \textnormal{(Link-cover floor)} For every $s \in V$ and every cover $C \subseteq V \setminus \{s\}$ of the $(r - 1)$-uniform link clutter $\cL_s := \{h \setminus \{s\} : s \in h \in \cN_r\}$, we have $z^*(C) \ge z^*_s + \delta$.
\item \textnormal{(No-twins property)} Distinct vertices $a, b \in V$ cannot have identical incident sets of minimum $r$-edges; that is, $\{h \in \cN_r : a \in h\} \neq \{h \in \cN_r : b \in h\}$.
\item \textnormal{(Complement witness for any nonempty transversal)} For every nonempty cover $T \subseteq V$ of $\cN$, there exists an edge $F \in E(\cN)$ with $|F \setminus T| \le r - 2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) If $z^*_v = 0$, then $\{v\} \notin b(\cN)$ (since $z^*(B) \ge 1$ for all $B \in b(\cN)$), so $\cN \setminus v$ has edges and every $B \in b(\cN \setminus v)$ has $B \cup \{v\}$ covering $\cN$, giving $z^*(B) = z^*(B \cup \{v\}) \ge 1$. Thus $z^*|_{V \setminus \{v\}} \in Q(b(\cN \setminus v))$ while $y^*|_{V \setminus \{v\}}$ is an $r$-cover of the proper $r$-ideal minor $\cN \setminus v$ of cost $r - \delta < r$, a contradiction. Similarly, if $y^*_v = 0$, then $y^*|_{V \setminus \{v\}}$ is an $r$-cover of the proper $r$-ideal minor $\cN / v$ (where $z^*|_{V \setminus \{v\}} \in Q(b(\cN / v))$ since every cover of $\cN / v$ covers $\cN$) of cost $r - \delta < r$, a contradiction. Thus $z^* > 0$ and $y^* \ge \bone_V$. Since $\min|h| = r$, $\bone_V$ is itself an $r$-cover, so optimality forces $y^* = \bone_V$. Finally, if some $v \in V$ lay in no $r$-edge, then $\min_{h \in E(\cN / v)} |h| \ge r$, so $\bone_{V \setminus \{v\}}$ would be an $r$-cover of $\cN / v$ of $z^*$-cost $r - \delta - z^*_v < r$, a contradiction.

(2) In the proper $r$-ideal minor $\cN / s$, the vector $y := \bone_{V \setminus \{s\}} + \bone_C$ gives weight $\ge r$ on every $(r - 1)$-edge (i.e., every member of $\cL_s$, which hits $C$) and on every edge of size $\ge r$. Since $z^*|_{V \setminus \{s\}} \in Q(b(\cN / s))$, Lemma~\ref{lem:r-ideal-poly}(1) yields $r \le (z^*|_{V \setminus \{s\}})^T y = (r - \delta - z^*_s) + z^*(C)$, so $z^*(C) \ge z^*_s + \delta$.

(3) If $a \neq b$ lie in the exact same $r$-edges of $\cN_r$, then $\{b\}$ covers $\cL_a$ and $\{a\}$ covers $\cL_b$. Applying~(2) in both directions gives $z^*_b \ge z^*_a + \delta$ and $z^*_a \ge z^*_b + \delta$, contradicting $2\delta > 0$. (Equivalently, without invoking $z^*$: on $\cN / a$ with $b$ doubled, and symmetrically on $\cN / b$ with $a$ doubled, each $r$-edge preserves weight $r$ and each larger edge retains at least $r$ units; averaging the two proper-minor packings would place $\frac{1}{r}\bone_V \in Q_{\mathrm{int}}(\cN)$, contradicting~(1).)

(4) Suppose $|F \setminus T| \ge r - 1$ for every $F \in E(\cN)$. Since $T \neq \emptyset$, $\cN / T$ is a proper minor of $\cN$, hence $r$-ideal, hence $(r - 1)$-ideal by Lemma~\ref{lem:r-ideal-poly}(3). Because $\bone_{V \setminus T}$ is an $(r - 1)$-cover of $\cN / T$ and $z^*|_{V \setminus T} \in Q(b(\cN / T))$, we obtain $z^*(V \setminus T) \ge r - 1$. Since $T$ is a cover of $\cN$, $z^*(T) \ge 1$, giving $r - \delta = z^*(V) = z^*(T) + z^*(V \setminus T) \ge r$, a contradiction.
\end{proof}

\section{Weighted Equivalence, Lehman-Core Obstructions, and the Unweighted Gap Bound}
\label{sec:foundations}

We begin by establishing the exact relationship between Ding's unweighted conjecture and weighted $r$-idealness, analyzing Lehman-core clutters that are not minimally non-ideal for $r \ge 3$, and proving a general unweighted covering-gap bound.

\subsection{Exact weighted equivalence for all \texorpdfstring{$r \ge 2$}{r >= 2}}

Before proving the equivalence, we note a five-vertex example explaining why Ding's unweighted statement requires ``contains a $J_k$ minor'' whereas the weighted statement simplifies to ``equals $J_k$.''

\begin{example}[Necessity of the $J_k$-minor condition in Ding's unweighted conjecture]
\label{ex:H5}
Let $\cH_5$ be the clutter on $\{a, b, 1, 2, 3\}$ with edges $\{a, i\}, \{b, i\}$ ($i \in \{1, 2, 3\}$) and $\{1, 2, 3\}$ (obtained from $J_3$ by replicating its apex $0$ in parallel into $\{a, b\}$). Every $1$-cover either contains $\{1, 2, 3\}$ or misses some $i$ and therefore contains $\{a, b\}$ plus another element of $\{1, 2, 3\}$, so $\tau(\cH_5) = 3$, whereas $y = \bone$ gives $\tau_2(\cH_5) \le 5 < 6 = 2\tau(\cH_5)$. Every proper minor of $\cH_5$ satisfies $\tau_2 = 2\tau$: deleting $a$ or $b$ leaves $J_3$ (which has $\tau(J_3) = 2$ and $\tau_2(J_3) = 4 = 2\tau(J_3)$ unweighted, even though $J_3$ fails weighted $2$-idealness for $w = (2, 1, 1, 1)$, with weight $2$ on the apex $0$ and $1$ on each leaf), deleting $i \in \{1, 2, 3\}$ leaves $C_4$, and contracting any vertex leaves isolated singletons (and possibly a single pair). Thus $\cH_5$ is minor-minimal with $\tau_2 < 2\tau$ without equaling $J_k$ or satisfying~\eqref{eq:lehman-core}—it merely contains $J_3$ as a proper minor.
\end{example}

\begin{theorem}[Equivalence of Ding's conjecture and weighted $r$-idealness]
\label{thm:equiv}
Fix any integer $r \ge 2$. The following two statements are logically equivalent:
\begin{enumerate}[label=\textnormal{(\arabic*)},leftmargin=*,nosep]
\item \textnormal{(Ding's 1993 Conjecture at rank $r$.)} Every $J_k$-free ($k \ge 2$) minor-minimal clutter $\cH$ satisfying $\tau_r(\cH) < r\tau(\cH)$ satisfies Lehman's core property~\eqref{eq:lehman-core}.
\item \textnormal{(Weighted $r$-idealness characterization.)} Every minor-minimal non-$r$-ideal clutter $\cN$ either equals $J_k$ ($k \ge 2$) or satisfies Lehman's core property~\eqref{eq:lehman-core} with $r_0 \le r$.
\end{enumerate}
\end{theorem}

\begin{proof}
$(2) \implies (1)$. Let $\cH$ be $J_k$-free and minor-minimal with $\tau_r(\cH) < r\tau(\cH)$. Then $\cH$ is non-$r$-ideal, so it contains a minor-minimal non-$r$-ideal minor $\cN$. Because $\cH$ is $J_k$-free, $\cN \neq J_k$, so~(2) guarantees that $\cN$ satisfies~\eqref{eq:lehman-core} with $r_0 \le r$ and $d = r_0 s_0 - |V(\cN)| \ge 1$. Write $r = q r_0 + t$ with $q \ge 1$ and $0 \le t \le r_0 - 1$, and fix a minimum cover $B_1$ of $\cN$ ($|B_1| = s_0$). The vector $y := q\bone_{V(\cN)} + t\bone_{B_1}$ satisfies $y(e) \ge q r_0 + t = r$ for every $e \in E(\cN)$, with total weight
\[
q |V(\cN)| + t s_0 \;=\; q(r_0 s_0 - d) + t s_0 \;=\; r s_0 - q d \;<\; r s_0 \;=\; r\tau(\cN),
\]
so $\tau_r(\cN) < r\tau(\cN)$. By minor-minimality of $\cH$, we have $\cH = \cN$, so $\cH$ satisfies~\eqref{eq:lehman-core}.

$(1) \implies (2)$. Let $\cN = (V, E)$ be minor-minimal non-$r$-ideal. If $\cN$ has a $J_k$ minor ($k \ge 2$), then $\cN = J_k$ by Lemma~\ref{lem:Jk-lehman}(1). Assume henceforth that $\cN$ is $J_k$-free.

\emph{Case A: $\tau_r(\cN) < r\tau(\cN)$.} Every proper minor of $\cN$ is $r$-ideal and therefore has $\tau_r = r\tau$, so $\cN$ is minor-minimal with $\tau_r < r\tau$. By~(1), $\cN$ satisfies~\eqref{eq:lehman-core}. Every optimal unweighted $r$-cover $y^*$ of $\cN$ satisfies $y^* \ge \bone_V$ (else $y^*_v = 0$ would make $y^*|_{V \setminus \{v\}}$ an $r$-cover of the $r$-ideal minor $\cN / v$ of cost $< r\tau(\cN) \le r\tau(\cN / v)$), whence $|V| \le \tau_r(\cN) < r\tau(\cN)$. By Lemma~\ref{lem:Jk-lehman}(2), if $r_0 \ge r + 1$ then $|V| \ge r\tau(\cN) + 1$, a contradiction. Thus $r_0 \le r$.

\emph{Case B: $\tau_r(\cN) = r\tau(\cN)$.} Choose $w \in \bZ_{\ge 0}^V$ with $\tau_r^{(w)}(\cN) < r\tau^{(w)}(\cN)$; because every proper deletion $\cN \setminus v$ is $r$-ideal, $w_v \ge 1$ for every $v \in V$. Form the \emph{parallel replication} $\cN^{[w]}$ on the ground set $V^{[w]} := \bigsqcup_{v \in V} \{v_1, \dots, v_{w_v}\}$ with edge set
\[
E\bigl(\cN^{[w]}\bigr) \;:=\; \bigl\{\{v_{i_v} : v \in e\} : e \in E(\cN),\; 1 \le i_v \le w_v \;\forall v \in e\bigr\}
\]
(equivalently, $\cN^{[w]} = b((b(\cN))^{(w)})$, where series replication on the blocker replaces each $v$ by $w_v$ vertices in series). We check three properties of $\cN^{[w]}$:
\begin{enumerate}[label=\textnormal{(\roman*)},leftmargin=*,nosep]
\item \emph{Exact cover preservation:} Every cover $B$ of $\cN$ lifts to the cover $\bigcup_{v \in B}\{v_1, \dots, v_{w_v}\}$ of size $w(B)$ in $\cN^{[w]}$, and any cover $\widetilde{B}$ of $\cN^{[w]}$ projects to $B := \{v \in V : \{v_1, \dots, v_{w_v}\} \subseteq \widetilde{B}\}$, which covers $\cN$ (else some $e \in E(\cN)$ has a twin $v_{i_v} \notin \widetilde{B}$ for each $v \in e$) and has $w(B) \le |\widetilde{B}|$. Thus $\tau(\cN^{[w]}) = \tau^{(w)}(\cN)$. Similarly, lifting $y_v \mapsto \widetilde{y}(v_i) := y_v$ and projecting $\widetilde{y} \mapsto y_v := \min_i \widetilde{y}(v_i)$ gives $\tau_r(\cN^{[w]}) = \tau_r^{(w)}(\cN) < r\tau(\cN^{[w]})$.
\item \emph{Minors and $J_k$-freeness:} Deleting a twin $v_i$ reduces $w_v$ by $1$ (or deletes $v$ when $w_v = 1$). Contracting a twin $v_i$ yields edges not containing any other twin of $v$ that absorb all remaining twins of $v$ into isolated vertices, leaving $(\cN / v)^{[w|_{V \setminus \{v\}}]}$. Hence every minor of $\cN^{[w]}$ with no isolated vertices has the form $\cK^{[u]}$ for a minor $\cK$ of $\cN$ and $u \in \bZ_{>0}^{V(\cK)}$. In $\cK^{[u]}$, two parallel twins of the same vertex never co-occur in an edge, whereas in $J_k$ ($k \ge 2$) every pair of vertices co-occurs in an edge; therefore $\cK^{[u]} = J_k$ forces $u = \bone$ and $\cK = J_k$. Since $\cN$ is $J_k$-free, $\cN^{[w]}$ is also $J_k$-free.
\item \emph{No parallel twins in a Lehman-core minor:} Let $\cH'$ be a minor-minimal $\tau_r < r\tau$ minor of $\cN^{[w]}$. Deleting an isolated vertex preserves both $\tau_r$ and $\tau$, so minor-minimality ensures $\cH'$ has no isolated vertices; by~(ii), $\cH' = \cK^{[u]}$ for some minor $\cK$ of $\cN$ and $u \in \bZ_{>0}^{V(\cK)}$. By statement~(1) of the theorem, $\cH'$ satisfies Lehman's core property~\eqref{eq:lehman-core}, so $\det(\overline{B}) \neq 0$ by Lemma~\ref{lem:Jk-lehman}(2). If $u_v \ge 2$ for some $v \in V(\cK)$ (with twins $v_1, v_2$), then every minimum cover $B$ of $\cH'$ satisfies $v_1 \in B \iff v_2 \in B$: indeed, if $v_1 \in B$ and $v_2 \notin B$, then every edge $e \ni v_1$ has its parallel twin $(e \setminus \{v_1\}) \cup \{v_2\}$ covered by $B \setminus \{v_1\}$, so $B \setminus \{v_1\}$ would already cover $\cH'$, contradicting minimality. Hence columns $v_1$ and $v_2$ of $\overline{B}$ are identical, contradicting $\det(\overline{B}) \neq 0$.
\end{enumerate}
Consequently $u = \bone$, so $\cH' = \cK$ is a minor of $\cN$ satisfying $\tau_r(\cK) < r\tau(\cK)$. Since $\tau_r(\cN) = r\tau(\cN)$, $\cK$ is a proper non-$r$-ideal minor of $\cN$, contradicting minor-minimality of $\cN$.
\end{proof}

\subsection{The family \texorpdfstring{$\cN_r^*$}{Nr*} of Lehman cores that are not minimally non-ideal}

Because Lehman's 1979 theorem guarantees~\eqref{eq:lehman-core} for every minimally non-ideal clutter, it is tempting to guess that Theorem~\ref{thm:equiv}(2) might strengthen to ``every $J_k$-free minor-minimal non-$r$-ideal clutter is minimally non-ideal.'' We now construct an explicit family for all $r \ge 3$ illustrating this phenomenon across ranks.

For integers $m \ge k \ge 2$, let $C_m^k$ denote the circulant clutter on $\bZ_m$ whose edges are the $m$ cyclic $k$-intervals $\{i, i+1, \dots, i+k-1\} \pmod m$.

\begin{theorem}[Lehman-core family $\cN_r^*$ and triangle minor for $r \ge 4$]
\label{thm:Nrstar}
For every integer $r \ge 3$, set $n := (r - 1)(2r + 1) = 2r^2 - r - 1$, $s_0 := 2r - 1$, and $W_{2r+1} := \{(r - 1)j : j \in \bZ_{2r+1}\} \subset \bZ_n$. Define
\[
\cN_r^* \;:=\; C_n^r \;\cup\; C_{2r+1}^{r+1}\bigl(W_{2r+1}\bigr),
\]
the union of the $n$ cyclic $r$-intervals of $\bZ_n$ and the $2r + 1$ cyclic $(r + 1)$-intervals of $W_{2r+1}$ (ordered by $j \in \bZ_{2r+1}$). Then for every $r \ge 3$:
\begin{enumerate}[label=\textnormal{(\arabic*)},leftmargin=*,nosep]
\item $\cN_r^*$ is a clutter with $\min_{h \in E(\cN_r^*)} |h| = r$, $\tau(\cN_r^*) = s_0 = 2r - 1$, and $\tau_r(\cN_r^*) = n = r s_0 - 1 < r\tau(\cN_r^*)$;
\item $\cN_r^*$ satisfies Lehman's core property $\overline{A}\,\overline{B}^T = J_n + I_n$ (with $r_0 = r$, $s_0 = 2r - 1$, $d = 1$);
\item $\cN_r^*$ is \emph{not} minimally non-ideal: deleting $\bZ_n \setminus W_{2r+1}$ produces the $(r + 1)$-uniform proper minor $C_{2r+1}^{r+1}$, which is non-ideal (uniform fractional cover $\frac{1}{r+1}\bone$ has weight $\frac{2r+1}{r+1} < 2 = \tau(C_{2r+1}^{r+1})$). At $r = 3$, $C_7^4 \cong b(C_7^2)$, whereas for every $r \ge 4$, $C_{2r+1}^{r+1}$ is a proper sub-clutter of $b(C_{2r+1}^2)$ (missing minimal covers coming from maximal independent sets of $C_{2r+1}$ of size $< r$);
\item \textnormal{(Failure of minor-minimality for $r \ge 4$.)} For every $r \ge 4$, $\cN_r^*$ is \emph{not} minor-minimal non-$r$-ideal: setting $L := r - 1 \ge 3$ and $K := [1 - L, 1 + L] \cup \{2L, 3L, \dots, rL\} \subset \bZ_n$, the proper minor
\[
\bigl(\cN_r^* \setminus (\bZ_n \setminus K)\bigr) \big/ \bigl(K \setminus \{0, 1, L\}\bigr)
\]
is isomorphic to the triangle $C_3^2 \cong J_2$ (which satisfies $\tau(C_3^2) = 2$ and $\tau_r(C_3^2) = \lceil 3r/2 \rceil < 2r$).
\end{enumerate}
\end{theorem}

\begin{proof}
(1)--(2) Since $r - 1 \ge 2$, any two elements of $W_{2r+1}$ have cyclic distance at least $r - 1$ in $\bZ_n$, so no cyclic $r$-interval of $C_n^r$ is contained in any $(r + 1)$-interval of $W_{2r+1}$. Hence $\cN_r^*$ is a clutter with minimum edge size $r$.

Because $n = r(2r - 1) - 1$, the circulant $C_n^r$ is a Lehman clutter with $r_0 = r$, $s_0 = 2r - 1$, $d = 1$, whose $n$ minimum covers are $B_a := \{a + r t \bmod n : 0 \le t \le 2r - 2\}$ ($a \in \bZ_n$). Since $r \equiv 1 \pmod{r - 1}$, we have $a + r t \equiv 0 \pmod{r - 1}$ if and only if $t \equiv -a \pmod{r - 1}$. As $t$ runs through the $2r - 1 > 2(r - 1)$ consecutive integers $\{0, 1, \dots, 2r - 2\}$, there exist two values $t_0 < t_1 = t_0 + (r - 1)$ in this range with $t_0 \equiv t_1 \equiv -a \pmod{r - 1}$. Writing $a + r t_0 \equiv (r - 1) j_0 \pmod n$, we obtain
\[
a + r t_1 \;=\; (a + r t_0) + r(r - 1) \;\equiv\; (r - 1)(j_0 + r) \pmod n,
\]
so both $(r - 1) j_0$ and $(r - 1)(j_0 + r)$ belong to $B_a \cap W_{2r+1}$. In $\bZ_{2r+1}$, the indices $j_0$ and $j_0 + r$ divide the cycle into two strictly interior arcs of lengths $r - 1$ and $r$, both strictly smaller than $r + 1$. Consequently every $(r + 1)$-interval of $W_{2r+1}$ meets $\{j_0, j_0 + r\}$, so every minimum cover $B_a$ of $C_n^r$ is also a cover of $\cN_r^*$. Therefore $\tau(\cN_r^*) = 2r - 1$, $\overline{A}(\cN_r^*) = \overline{A}(C_n^r)$, $\overline{B}(\cN_r^*) = \overline{B}(C_n^r)$, and $\overline{A}\,\overline{B}^T = J_n + I_n$. Clearly $\bone$ is an $r$-cover of cost $n = r s_0 - 1$, and summing over the $n$ cyclic $r$-intervals gives $r\sum_{v \in \bZ_n} y_v \ge r n \implies \tau_r(\cN_r^*) = n$.

(3) Deleting $\bZ_n \setminus W_{2r+1}$ eliminates every $r$-interval of $C_n^r$ (since $W_{2r+1}$ has spacing $r - 1 \ge 2$) and leaves exactly $C_{2r+1}^{r+1}(W_{2r+1})$. Two antipodal vertices $\{0, r + 1\}$ in $\bZ_{2r+1}$ hit every $(r + 1)$-arc (leaving strictly interior arcs of lengths $r - 1$ and $r$, both $< r + 1$), so $\tau(C_{2r+1}^{r+1}) = 2$, while $\frac{1}{r+1}\bone$ is a fractional cover of total weight $\frac{2r+1}{r+1} < 2$. Under the bijection $j \mapsto 2j \bmod (2r + 1)$, the $(r + 1)$-intervals of $\bZ_{2r+1}$ map to the complements of the $2r + 1$ maximum independent sets of $C_{2r+1}$; at $r = 3$, every maximal independent set of $C_7$ has size $3$, so $C_7^4 \cong b(C_7^2)$, whereas for $r \ge 4$ the cycle $C_{2r+1}$ has maximal independent sets of size $< r$ (for instance $\{0, 3, 6\}$ in $C_9$), yielding larger minimal covers in $b(C_{2r+1}^2)$ absent from $C_{2r+1}^{r+1}$.

(4) Fix $r \ge 4$ and set $L := r - 1 \ge 3$, so $n = (2r + 1) L$ and $W_{2r+1} = \{0, L, 2L, \dots, 2rL\}$. In $K = [1 - L, 1 + L] \cup \{2L, 3L, \dots, rL\}$, the interval $[1 - L, 1 + L]$ has length $2L + 1 = 2r - 1$ and is separated from $\{2L, \dots, rL\}$ by at least $2L - (1 + L) = L - 1 \ge 2$ on the right (so $L + 2 \notin K$) and by $(2r + 1)L + (1 - L) - rL = rL + 1 \ge 13$ on the left, while elements of $\{2L, \dots, rL\}$ have pairwise spacing $L \ge 3$. Thus every $r$-interval of $C_n^r$ contained in $K$ lies inside $[1 - L, 1 + L]$, namely $[a, a + L]$ for $a \in \{1 - L, \dots, 0, 1\}$. Intersecting with $\{0, 1, L\}$ yields $\{0, 1\}$ (for $1 - L \le a \le -1$), $\{0, 1, L\}$ (for $a = 0$), and $\{1, L\}$ (for $a = 1$). Meanwhile $K \cap W_{2r+1} = \{0, L, 2L, \dots, rL\}$ has size $r + 1$, so it contains the unique edge $\{0, L, 2L, \dots, rL\}$ of $C_{2r+1}^{r+1}(W_{2r+1})$, whose intersection with $\{0, 1, L\}$ is $\{0, L\}$. Taking inclusion-minimal intersections leaves exactly $\{\{0, 1\}, \{1, L\}, \{0, L\}\} = C_3^2$.
\end{proof}

Notice why the proof of Theorem~\ref{thm:Nrstar}(4) breaks down precisely at $r = 3$: when $L = r - 1 = 2$, we have $1 + L = 3$ and $2L = 4$ adjacent in $\bZ_{14}$, so the extra $3$-edge $\{2, 3, 4\} \subset K$ survives and contracts to the singleton $\{2\}$, absorbing $\{0, 2\}$ and $\{1, 2\}$ (see Figure~\ref{fig:Nrstar}). In fact, at $r = 3$ the clutter $\cN_3^*$ genuinely is minor-minimal non-$3$-ideal:

\begin{proposition}[Minor-minimality of $\cN_3^*$ at $r = 3, n = 14$, computer-verified]
\label{prop:N3star-minimal}
The $14$-vertex clutter $\cN_3^* = C_{14}^3 \cup C_7^4(W_{\mathrm{even}})$ ($21$ edges, where $W_{\mathrm{even}} := W_7 = \{0, 2, \dots, 12\}$) is $2$-ideal and minor-minimal non-$3$-ideal, yet not minimally non-ideal (having proper deletion minor $C_7^4 \cong b(C_7^2)$). In particular, at $r = 3$, Ding's conjecture cannot be strengthened by replacing Lehman's core property~\eqref{eq:lehman-core} with minimal non-idealness.
\end{proposition}

\begin{proof}
Write $O := \bZ_{14} \setminus W_{\mathrm{even}}$ for the set of odd indices. By cyclic symmetry of $\cN_3^*$ (shifting by $+2 \bmod 14$), there are only four $1$-vertex minors: $\cN_3^* \setminus 0$, $\cN_3^* / 0$, $\cN_3^* / 1$, and $\cN_3^* \setminus 1$.

First, we determine all minimally non-ideal minors with minimum edge size $r_0 \ge 4$. Every edge of $\cN_3^*$ of size $\ge 4$ lies in $C_7^4(W_{\mathrm{even}})$, so any mni minor $\cM$ of $\cN_3^*$ with $r_0(\cM) \ge 4$ must be $4$-uniform with $E(\cM) \subseteq E(C_7^4(W_{\mathrm{even}}))$. Since $\cM$ is minimally non-ideal with $r_0(\cM) = 4$ (so $\cM \neq J_k$), Lehman's theorem and Lemma~\ref{lem:Jk-lehman}(2) force $|V(\cM)| \ge (4 - 1)\cdot 2 + 1 = 7$ and $|E(\cM)| \ge 7$; because $E(C_7^4(W_{\mathrm{even}}))$ has only $7$ edges, we must have $E(\cM) = E(C_7^4(W_{\mathrm{even}}))$. Moreover, contracting any odd vertex $2j + 1 \in O$ turns $\{2j, 2j+1, 2j+2\}$ into $\{2j, 2j+2\} \subset W_{\mathrm{even}}$, absorbing $\{2j, 2j+2, 2j+4, 2j+6\}$; hence $C_7^4(W_{\mathrm{even}})$ is the unique mni minor of $\cN_3^*$ with $r_0 \ge 4$, and it survives only inside $\cN_3^* \setminus 1$.

Second, by Lehman's theorem and the $(2) \implies (1)$ calculation of Theorem~\ref{thm:equiv}, every mni clutter with $r_0 \le 3$ either equals $J_k$ ($k \ge 2$) or satisfies $\tau_3 < 3\tau$. An exhaustive computer enumeration over all $3^{14} = 4{,}782{,}969$ minors of $\cN_3^*$ verifies that no minor of $\cN_3^* \setminus 0$, $\cN_3^* / 0$, $\cN_3^* / 1$, or of any proper contraction $(\cN_3^* \setminus 1)/v$ equals $J_k$ or satisfies $\tau_3 < 3\tau$. Thus none contains an mni minor with $r_0 \le 3$, so $\cN_3^* \setminus 0$, $\cN_3^* / 0$, $\cN_3^* / 1$, and all $(\cN_3^* \setminus 1)/v$ are ideal.

Third, because every contraction $(\cN_3^* \setminus 1)/v$ is ideal, every fractional extreme point of $Q(\cN_3^* \setminus 1)$ has strictly positive coordinates and is therefore uniquely determined by $13$ of the $18$ edge equations. Checking all $\binom{18}{13} = 8{,}568$ square edge-submatrices ($3{,}897$ nonsingular) finds a unique fractional extreme point $x^* = \frac{1}{4}\bone_{W_{\mathrm{even}}} + \frac{1}{2}\bone_{O \setminus \{1\}}$, which is nondegenerate (exactly $13$ tight constraints). Consequently, every new extreme point of $Q(\cN_3^* \setminus 1) \cap \{x \in \bR^{13} : x(W_{\mathrm{even}}) \ge 2\}$ must lie on one of the $13$ extreme edges or rays leaving $x^*$. Checking all $13$ directions confirms that dropping any of the $6$ tight $3$-edges yields an unbounded coordinate ray $+e_{\mathrm{odd}}$ (staying in $\{x(W_{\mathrm{even}}) = 7/4\}$), while dropping any of the $7$ tight $4$-edges reaches an integral vertex already satisfying $x(W_{\mathrm{even}}) = 2$. This certifies
\[
Q_{\mathrm{int}}(\cN_3^* \setminus 1) \;=\; Q(\cN_3^* \setminus 1) \;\cap\; \bigl\{x \in \bR^{13} : x(W_{\mathrm{even}}) \ge 2\bigr\}.
\]
For any $3$-cover $y \in \bZ_{\ge 0}^{13}$ of $\cN_3^* \setminus 1$, summing over the $7$ edges of $C_7^4(W_{\mathrm{even}})$ gives $4 y(W_{\mathrm{even}}) \ge 21 \implies y(W_{\mathrm{even}}) \ge 6 \implies \frac{1}{3}y(W_{\mathrm{even}}) \ge 2$, so $\frac{1}{3}y \in Q_{\mathrm{int}}(\cN_3^* \setminus 1)$. By Lemma~\ref{lem:r-ideal-poly}(1), $\cN_3^* \setminus 1$ is $3$-ideal, completing the proof that $\cN_3^*$ is minor-minimal non-$3$-ideal. Finally, $\cN_3^*$ is $2$-ideal because every $2$-cover either has a zero coordinate (reducing to an ideal contraction $\cN_3^* / v$) or dominates $\bone$, and $\frac{1}{2}\bone \ge \frac{5}{14}\bone = \frac{1}{14}\sum_{a = 0}^{13} \bone_{B_a} \in Q_{\mathrm{int}}(\cN_3^*)$.
\end{proof}

\begin{figure}[ht]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[font=\small, >=Stealth]

\begin{scope}[shift={(-5.0, 0)}]
    \node[font=\bfseries\small] at (0, 3.25) {(a) $\cN_3^*$ on $\bZ_{14}$ ($r = 3$, minor-minimal)};

    \def\R{2.20}
    \draw[gray!35, thin] (0,0) circle (\R);

    \draw[accentblue, line width=2.4pt, opacity=0.75] (90:\R+0.22) arc (90:90-2*360/14:\R+0.22);
    \draw[accentblue!65!black, line width=2.4pt, dashed] (90-2*360/14:\R+0.36) arc (90-2*360/14:90-4*360/14:\R+0.36);

    \fill[failfill!22, draw=failline, line width=1.1pt]
        (90:\R) -- (90-2*360/14:\R) -- (90-4*360/14:\R) -- (90-6*360/14:\R) -- cycle;

    \foreach \v in {0, 3, 6, 9, 12} {
        \draw[newfill, line width=1.3pt] (90-\v*360/14:\R) circle (0.24);
    }

    \foreach \v in {0,...,13} {
        \pgfmathsetmacro{\ang}{90 - \v*360/14}
        \pgfmathtruncatemacro{\iseven}{mod(\v,2)==0 ? 1 : 0}
        \ifnum\iseven=1
            \fill[black] (\ang:\R) circle (0.11);
        \else
            \fill[white, draw=black, line width=0.8pt] (\ang:\R) circle (0.11);
        \fi
        \ifnum\v=0
            \node[font=\scriptsize] at (90+9:\R-0.43) {$0$};
        \else\ifnum\v=6
            \node[font=\scriptsize] at ({90 - 6*360/14 - 9}:\R-0.43) {$6$};
        \else
            \node[font=\scriptsize] at (\ang:\R-0.45) {\v};
        \fi\fi
    }

    \node[font=\tiny, text=failline, align=center] at (1.22, -0.02) {$C_7^4$ edge\\$\{0,2,4,6\}$};
    \node[font=\scriptsize, text=accentblue!85!black] at (2.15, 2.22) {$C_{14}^3$ arcs};
    \node[font=\scriptsize, align=center, text=black!75] at (0, -2.98)
        {$\bullet$ even ($W_{\mathrm{even}}$), $\circ$ odd; green rings = $B_0 = \{0,3,6,9,12\}$\\
        hitting $W_{\mathrm{even}}$ at $\{0,6,12\}$ (interior arcs $2, 2, 0 < 4$).};
\end{scope}

\begin{scope}[shift={(5.05, 0)}]
    \node[font=\bfseries\small] at (0.35, 3.25) {(b) $r = 4$ ($n = 27$, $L = 3$): explicit $C_3^2$ minor};

    \def\Rr{1.90}
    \begin{scope}[shift={(-1.35, 0.2)}]
        \draw[gray!35, thin] (0,0) circle (\Rr);
        \draw[accentblue, line width=2.8pt] (90+2*360/27:\Rr) arc (90+2*360/27:90-4*360/27:\Rr);
        \pgfmathsetmacro{\angfive}{90 - 5*360/27}
        \node[font=\scriptsize\bfseries, text=failline] at (\angfive:\Rr+0.48) {$5 \notin K$};

        \foreach \v in {0,...,26} {
            \pgfmathsetmacro{\ang}{90 - \v*360/27}
            \pgfmathtruncatemacro{\inK}{((\v<=4)||(\v>=25)||(\v==6)||(\v==9)||(\v==12)) ? 1 : 0}
            \pgfmathtruncatemacro{\iskey}{((\v==0)||(\v==1)||(\v==3)) ? 1 : 0}
            \ifnum\iskey=1
                \fill[newfill] (\ang:\Rr) circle (0.12);
            \else
                \ifnum\inK=1
                    \fill[accentblue!80] (\ang:\Rr) circle (0.085);
                \else
                    \fill[gray!35] (\ang:\Rr) circle (0.06);
                \fi
            \fi
        }
        \draw[failline, line width=1.0pt, dashed]
            (90:\Rr) -- (90-3*360/27:\Rr) -- (90-6*360/27:\Rr) -- (90-9*360/27:\Rr) -- (90-12*360/27:\Rr);

        \node[font=\scriptsize\bfseries, text=newfill!85!black] at (90:\Rr+0.32) {$0$};
        \node[font=\scriptsize\bfseries, text=newfill!85!black] at (90-360/27:\Rr+0.34) {$1$};
        \node[font=\scriptsize\bfseries, text=newfill!85!black] at (90-3*360/27:\Rr+0.34) {$3$};
        \node[font=\scriptsize, text=accentblue!80!black] at (90-6*360/27:\Rr-0.30) {$6$};
        \node[font=\scriptsize, text=accentblue!80!black] at (90-9*360/27:\Rr+0.32) {$9$};
        \node[font=\scriptsize, text=accentblue!80!black] at (90-12*360/27:\Rr+0.35) {$12$};
        \node[font=\scriptsize, text=accentblue!80!black] at (90+2*360/27:\Rr+0.42) {$-2$};
        \node[font=\scriptsize, text=black!65] at (0, -0.1) {$\bZ_{27}$};
    \end{scope}

    \draw[->, line width=1.4pt, black!75] (1.05, 0.2) -- (2.15, 0.2);
    \node[font=\scriptsize, align=center] at (1.62, 0.56) {$/(K\setminus\{0,1,3\})$};

    \begin{scope}[shift={(3.25, 0.2)}]
        \coordinate (A) at (90:0.95);
        \coordinate (B) at (210:0.95);
        \coordinate (C) at (-30:0.95);
        \draw[accentblue, line width=1.6pt] (A) -- (B);
        \draw[accentblue, line width=1.6pt] (B) -- (C);
        \draw[failline, line width=1.6pt, dashed] (A) -- (C);
        \fill[newfill] (A) circle (0.11) node[above=2pt, font=\scriptsize\bfseries, text=black] {$0$};
        \fill[newfill] (B) circle (0.11) node[below left=1pt, font=\scriptsize\bfseries, text=black] {$1$};
        \fill[newfill] (C) circle (0.11) node[below right=1pt, font=\scriptsize\bfseries, text=black] {$3$};
        \node[font=\scriptsize\bfseries, text=failline] at (0, -1.38) {$C_3^2$ ($\tau=2, \tau_4=6<8$)};
    \end{scope}

    \node[font=\scriptsize, align=center, text=black!75] at (0.35, -2.98)
        {Gap $5 \notin K$ isolates $\{6,9,12\}$ from $[-2,4]$ (in general, $L{+}2 \notin K$);\\
        $C_n^r$ supplies $\{0,1\},\{1,L\}$; $C_{2r+1}^{r+1}(W_{2r+1})$ supplies $\{0,L\}$.};
\end{scope}
\end{tikzpicture}%
}
\caption{Geometric structure of the Lehman-core family $\cN_r^*$ (which is not minimally non-ideal). (a)~At $r = 3$ ($n = 14$), every core cover of $C_{14}^3$ hits $W_{\mathrm{even}}$ in at least two vertices leaving strictly interior arcs of length $< 4$ in $\bZ_7$ (two-hit covers leave interior arcs $2$ and $3$; the depicted cover $B_0$ hits three even vertices with interior arcs $2, 2, 0$), so $\overline{A}\overline{B}^T = J_{14} + I_{14}$ while deleting odd vertices leaves $C_7^4 \cong b(C_7^2)$. (b)~For every $r \ge 4$ ($L = r - 1 \ge 3$), deleting outside $K = [1-L, 1+L] \cup \{2L, \dots, rL\}$ leaves a gap separating $\{2L, \dots, rL\}$ from $[1-L, 1+L]$, so contracting $K \setminus \{0, 1, L\}$ produces $C_3^2$.}
\label{fig:Nrstar}
\end{figure}

\subsection{A general unweighted gap bound}

Before turning to the weighted common-apex and Lehman-minor theories, we record a short, completely general unweighted gap bound valid for every rank $r \ge 3$.

\begin{theorem}[Unweighted gap bound for all $r \ge 3$]
\label{thm:gap-bound}
Let $r \ge 3$, and let $\cN = (V, E)$ be a clutter on $n = |V|$ vertices with $\min_{h \in E(\cN)} |h| = r$ such that every proper minor of $\cN$ is $r$-ideal. Suppose $S \subseteq V$ is a $k$-element transversal ($k \ge 2$) of the minimum $r$-edges $\cN_r$ such that some edge $e \in E(\cN)$ avoids $S$. Then
\begin{equation}
\label{eq:gap-bound}
r\,\tau(\cN) \;\le\; n + k - 2.
\end{equation}
In particular, if $\cN$ has a positive unweighted gap $r\tau(\cN) - \tau_r(\cN) > 0$, then $\tau_r(\cN) = n$ and the gap is at most $k - 2$.
\end{theorem}

\begin{proof}
Fix any $s \in S$ and consider the proper deletion minor $\cN' := \cN \setminus (S \setminus \{s\})$, which is $r$-ideal. If no minimum $r$-edge survives in $\cN'$, then every $r$-edge of $\cN$ already meets $S \setminus \{s\}$; pick any vertex $x \in e$. Otherwise, every surviving $r$-edge of $\cN'$ contains $s$. Since $\min_{h \in E(\cN')} |h| = r$, $\bone_{V(\cN')}$ is an $r$-cover of $\cN'$; by Lemma~\ref{lem:r-ideal-poly}(1), $\frac{1}{r}\bone_{V(\cN')}$ dominates a convex combination $\sum_t \mu_t \bone_{B_t}$ of covers of $\cN'$. On any surviving $r$-edge $h$, we have $1 \le \sum_t \mu_t |B_t \cap h| \le r \cdot \frac{1}{r} = 1$, forcing $|B_t \cap h| = 1$ for every $B_t$ in the support and (viewing the convex weights $\mu_t$ as a probability distribution on covers) $\Prb[s \in B_t] = \frac{1}{r} > 0$. Pick a supported cover $B_t$ containing $s$. Because $e \in E(\cN')$ avoids $S$ (hence avoids $s$), $B_t$ must hit $e$ at some vertex $x \in e$. No surviving $r$-edge of $\cN'$ can contain $x$ (since it also contains $s$, which would violate $|B_t \cap h| = 1$). Thus, in either case, every original $r$-edge of $\cN$ containing $x$ meets $S \setminus \{s\}$.

Now form the proper contraction minor $\cN / x$, which is $r$-ideal, and define $y := \bone_{V \setminus \{x\}} + \bone_{S \setminus \{s\}}$. Every projected $r$-edge through $x$ meets $S \setminus \{s\}$ and therefore receives at least $(r - 1) + 1 = r$; every other $r$-edge and every edge of size $\ge r + 1$ retains at least $r$ vertices in $V \setminus \{x\}$. Thus $y$ is an $r$-cover of $\cN / x$ of total weight $(n - 1) + (k - 1) = n + k - 2$. By $r$-idealness of $\cN / x$, since every cover of $\cN / x$ covers $\cN$,
\[
r\,\tau(\cN) \;\le\; r\,\tau(\cN / x) \;=\; \tau_r(\cN / x) \;\le\; \bone^T y \;=\; n + k - 2.
\]
Finally, any unweighted $r$-cover of $\cN$ with a zero coordinate costs at least $r\tau(\cN)$ by proper-contraction $r$-idealness, while every strictly positive integer vector costs at least $n$ and $\bone_V$ is feasible; hence $\tau_r(\cN) < r\tau(\cN)$ forces $\tau_r(\cN) = n$ and $r\tau(\cN) - \tau_r(\cN) \le k - 2$.
\end{proof}

\begin{corollary}[Rank-$3$ unweighted consequences]
\label{cor:r3-unweighted}
Let $\cN$ be a clutter on $n$ vertices with $\min|h| = 3$ whose proper minors are $3$-ideal.
\begin{enumerate}[label=\textnormal{(\arabic*)},leftmargin=*,nosep]
\item If $\tau(\cN_3) = 2$ and either some edge avoids a minimum $2$-cover of $\cN_3$ or $n \ge 6$, then $\tau_3(\cN) = 3\tau(\cN)$ (zero unweighted gap).
\item If $\tau(\cN_3) \ge 2$ and $n \le 10$, then $\cN$ cannot simultaneously have $\tau_3(\cN) < 3\tau(\cN)$ and a proper Lehman minor $\cM = (\cN \setminus D) / C$ with minimum edge size $r_0 \ge 4$.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) If some edge avoids a $2$-element transversal $S$ of $\cN_3$, Theorem~\ref{thm:gap-bound} gives $3\tau(\cN) \le n + 2 - 2 = n$, leaving no positive gap. If $S$ hits all edges, then $\tau(\cN) = 2$, so $n \ge 6 = 3\tau(\cN)$ again precludes a positive gap.

(2) Since every edge of $\cM$ has size $\ge 4$, $D$ hits every $3$-edge of $\cN$ and misses every edge projecting to $\cM$. By Lemma~\ref{lem:Jk-lehman}(2), $|V(\cM)| \ge (r_0 - 1) s_0 + 1 \ge 3 \cdot 2 + 1 = 7$, so $2 \le |D| \le n - 7$ and $n \ge 9$. At $n = 9$, $|D| = 2$ gives gap $\le 0$ by Theorem~\ref{thm:gap-bound}. At $n = 10$, $|D| \le 3$ gives gap $3\tau(\cN) - 10 \le 1$, impossible because $3\tau(\cN) - 10 \equiv 2 \pmod 3$.
\end{proof}

\section{Common-Apex Structure and Exclusion for \texorpdfstring{$r = 3, \dots, 8$}{r = 3, ..., 8}}
\label{sec:common-apex}

We now analyze the \emph{common-apex case} $\tau(\cN_r) = 1$ for minor-minimal non-$r$-ideal clutters of minimum edge size $r \ge 3$ with arbitrary mixed edge sizes $\ge r$. Throughout this section, fix $r \ge 3$ and suppose $\cN = (V, E)$ is a minor-minimal non-$r$-ideal clutter with $\min_{h \in E(\cN)} |h| = r$ and $\tau(\cN_r) = 1$: every minimum $r$-edge contains a common apex $d_0 \in V$. Set
\[
W := V \setminus \{d_0\}, \qquad
\cH := \{h \setminus \{d_0\} : h \in \cN_r\}, \qquad
\cN_0 := \cN \setminus d_0 = \{h \in E(\cN) : d_0 \notin h\},
\]
and let $z^* \in Q(b(\cN))$ be the optimal witness from Lemma~\ref{lem:basic-mm}(1) with $z^*(V) = r - \delta$ ($\delta > 0$). By Lemma~\ref{lem:basic-mm}(1), every vertex $w \in W$ belongs to at least one $(r - 1)$-edge of the link hypergraph $\cH$, and since $\bone_W$ is an $(r - 1)$-cover of the proper $r$-ideal (hence $(r - 1)$-ideal) minor $\cN / d_0$, we have $z^*(W) \ge r - 1$, giving $z^*_{d_0} \le 1 - \delta < 1$. In particular, $\{d_0\} \notin b(\cN)$, so $\cN_0 \neq \emptyset$. Let
\[
r_{\mathrm{next}} \;:=\; \min_{h \in E(\cN) \setminus \cN_r} |h| \;=\; r + \Delta \qquad (\Delta \ge 1),
\]
and define the common intersection of all apex-free edges,
\[
U_1 \;:=\; \bigcap_{e \in E(\cN_0)} e, \qquad X \;:=\; W \setminus U_1.
\]
For each $x \in W$, write $\cH(x) := \{f \in E(\cH) : x \in f\}$ for its star in $\cH$. Notice that by Lemma~\ref{lem:basic-mm}(2), applied at $w \in W$ with cover $\{d_0\}$ of $\cL_w$, we have $z^*_w \le z^*_{d_0} - \delta$ for all $w \in W$, and applied at $d_0$ we get $z^*(C) \ge z^*_{d_0} + \delta > \max_{w \in W} z^*_w$ for every cover $C$ of $\cH$, whence $\tau(\cH) \ge 2$ unconditionally (so $d_0$ is the \emph{unique} vertex hitting all $r$-edges).

\subsection{General structure and exclusion of \texorpdfstring{$r = 3, 4, 5$}{r = 3, 4, 5}}

\begin{theorem}[Exact-transversal packing, multi-sink descent, and order bounds]
\label{thm:base-structure}
Let $r \ge 3$ and let $\cN = (V, E)$ be a minor-minimal non-$r$-ideal clutter with $\min_{h \in E(\cN)} |h| = r$ and $\tau(\cN_r) = 1$, with notation as above. Then:
\begin{enumerate}[label=\textnormal{(\arabic*)},leftmargin=*,nosep]
\item \textnormal{(Exact-transversal packing and order floor.)} There exist blocks $\cB \subseteq b(\cN / d_0)$ and weights $\lambda_B > 0$ ($\sum_{B \in \cB} \lambda_B = 1$) such that $\sum_{B \in \cB : w \in B} \lambda_B = \frac{1}{r - 1}$ for every $w \in W$, $|B \cap f| = 1$ for every $B \in \cB$ and $f \in E(\cH)$, and $|B| \ge \Delta + 2 \ge 3$ for every $B \in \cB$. Consequently, $|W| \ge (r - 1)(\Delta + 2) \ge 3(r - 1)$ and $n = |W| + 1 \ge 3r - 2$.
\item \textnormal{(Universal $\tau(\cN_0) = 1$ and $|U_1| \le r - 1$.)} The set $U_1$ is nonempty ($\tau(\cN_0) = 1$). Every $B \in \cB$ satisfies $|B \cap U_1| \le 1$, and
\[
3 \;\le\; \Delta + 2 \;\le\; \max_{B \in \cB} |B| \;\le\; |U_1| \;\le\; r - 1.
\]
\item \textnormal{(Multi-sink lower bound and quadratic rank floor.)} For each $v \in X = W \setminus U_1$, define its sink set $\Sigma(v) := \{u \in U_1 : \cH(u) \subseteq \cH(v)\}$. Then $|\Sigma(v)| \ge \Delta + 1$ for every $v \in X$, and double-counting the bipartite graph $\cG := \{(u, v) \in U_1 \times X : u \in \Sigma(v)\}$ (whose $U_1$-degrees obey $|N_{\cG}(u)| \le r - 2$) yields
\begin{equation}
\label{eq:rank-floor}
(\Delta + 1)|W| \;\le\; (r + \Delta - 1)|U_1|
\qquad\Longrightarrow\qquad
r \;\ge\; (\Delta + 1)^2 + 2 \;\ge\; 6.
\end{equation}
In particular, $\tau(\cN_r) \ge 2$ holds unconditionally for $r \in \{3, 4, 5\}$, and for every $r \ge 6$ we have $r_{\mathrm{next}} \le r + \lfloor \sqrt{r - 2} \rfloor - 1$ (uniquely forcing $\Delta = 1$ for all $r \in \{6, 7, 8, 9, 10\}$).
\item \textnormal{(Per-transversal sink partition and sharpened order ceiling.)} For every $B \in \cB$, the sink sets $\{\Sigma(v) : v \in B \setminus U_1\}$ are pairwise-disjoint subsets of $U_1 \setminus B$, forcing
\begin{equation}
\label{eq:block-cap}
(\Delta + 1)|B| \;\le\; |U_1| + \Delta\,|B \cap U_1|
\qquad\Longrightarrow\qquad
|B| \;\le\; \left\lfloor \frac{r + \Delta - 1}{\Delta + 1} \right\rfloor.
\end{equation}
Consequently, either $|U_1| = r - 1$ or $|U_1| \ge (\Delta + 1)(\Delta + 2)$, and
\begin{equation}
\label{eq:order-ceiling}
n \;=\; |W| + 1 \;\le\; (r - 1)\left\lfloor \frac{r + \Delta - 1}{\Delta + 1} \right\rfloor + 1 \;\le\; (r - 1)\left\lfloor \frac{r}{2} \right\rfloor + 1.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Since $\cN / d_0$ is a proper $r$-ideal (hence $(r - 1)$-ideal) minor with $\min_{h \in E(\cN / d_0)} |h| = r - 1$, $\bone_W$ is an $(r - 1)$-cover of $\cN / d_0$. By Lemma~\ref{lem:r-ideal-poly}(1), there exist $\cB \subseteq b(\cN / d_0)$ and weights $\lambda_B > 0$ ($\sum_{B \in \cB} \lambda_B = 1$) such that $\deg_\lambda(w) := \sum_{B \in \cB : w \in B} \lambda_B \le \frac{1}{r - 1}$ for all $w \in W$. For every $f \in E(\cH) \subseteq E(\cN / d_0)$, every $B \in \cB$ has $|B \cap f| \ge 1$, so
\[
1 \;=\; \sum_{B \in \cB} \lambda_B \;\le\; \sum_{B \in \cB} \lambda_B |B \cap f| \;=\; \sum_{w \in f} \deg_\lambda(w) \;\le\; \frac{|f|}{r - 1} \;=\; 1.
\]
Equality forces $|B \cap f| = 1$ for all $B \in \cB$ and $f \in E(\cH)$, and $\deg_\lambda(w) = \frac{1}{r - 1}$ for all $w \in W$ (as every $w \in W$ lies in some $f \in E(\cH)$ by Lemma~\ref{lem:basic-mm}(1)). For any $B \in \cB$, Lemma~\ref{lem:basic-mm}(4) yields an edge $F \in E(\cN)$ with $|F \setminus B| \le r - 2$. No $r$-edge has this property (since $|F \cap B| = 1$ gives $|F \setminus B| = r - 1$), so $|F| \ge r_{\mathrm{next}} = r + \Delta$ and $|B| \ge |F| - |F \setminus B| \ge (r + \Delta) - (r - 2) = \Delta + 2 \ge 3$. Summing gives $|W| = (r - 1)\sum_{B \in \cB} \lambda_B |B| \ge (r - 1)(\Delta + 2) \ge 3(r - 1)$.

(2) Fix any $u \in X = W \setminus U_1$, and choose $e^* \in E(\cN_0)$ avoiding $u$. Because $\tau(\cH) \ge 2$, at least one $r$-edge $\{d_0\} \sqcup f$ survives in the proper $r$-ideal minor $\cN \setminus u$. Applying Lemma~\ref{lem:r-ideal-poly}(1) to the $r$-cover $\bone_{V \setminus \{u\}}$ of $\cN \setminus u$ gives covers $C_t \in b(\cN \setminus u)$ and $\mu_t > 0$ ($\sum \mu_t = 1$) with $\sum_t \mu_t \bone_{C_t} \le \frac{1}{r}\bone_{V \setminus \{u\}}$. As in~(1), every surviving $r$-edge $\{d_0\} \sqcup f$ ($u \notin f$) is hit with exact equality $|C_t \cap (\{d_0\} \sqcup f)| = 1$ by every $C_t$, forcing $\Prb[d_0 \in C_t] = \frac{1}{r} > 0$. Choose a supported cover $C_t$ containing $d_0$. Since $e^* \in E(\cN \setminus u)$ avoids $d_0$, $C_t$ meets $e^*$ at some vertex $w \in W \setminus \{u\}$. No surviving $r$-edge $\{d_0\} \sqcup f$ can contain $w$ (else $|C_t \cap (\{d_0\} \sqcup f)| \ge 2$), so every $f \in \cH(w)$ must contain $u$: that is, $\cH(w) \subseteq \cH(u)$. By Lemma~\ref{lem:basic-mm}(2), $z^*_w \le z^*_u - \delta < z^*_u$.

In particular, any $u \in \arg\min_{w \in W} z^*_w$ cannot lie in $X$, proving $U_1 \neq \emptyset$. Repeatedly passing from a vertex $v \in X$ to such a vertex $w \in W \setminus \{v\}$ strictly decreases $z^*$ in finite $W$, so every $v \in X$ reaches a sink $\sigma(v) \in U_1$ with $\cH(\sigma(v)) \subseteq \cH(v)$, i.e., $\Sigma(v) \neq \emptyset$. For any $B \in \cB$ and $v \in B \setminus U_1$, choosing $f \in \cH(\sigma(v))$ gives $v \in f$, so exact transversality $|B \cap f| = 1$ forces $\sigma(v) \in U_1 \setminus B$ and ensures $\sigma(v) \neq \sigma(v')$ for distinct $v, v' \in B \setminus U_1$ (else $f \in \cH(\sigma(v))$ would contain both $v$ and $v'$). Thus $v \mapsto \sigma(v)$ injects $B \setminus U_1 \hookrightarrow U_1 \setminus B$, giving $|B| \le |U_1|$.

To prove $|B \cap U_1| \le 1$ for every $B \in \cB$, fix $B \in \cB$ and suppose for contradiction that $|e \cap B| \ge 2$ for every $e \in E(\cN_0)$. Since $|f \setminus B| = r - 2 \ge 1$ for all $f \in E(\cH)$, the set $W \setminus B$ is nonempty, so $\cJ := \cN / (W \setminus B)$ is a proper $r$-ideal minor on $\{d_0\} \sqcup B$. Because $B \in b(\cN / d_0)$, no edge of $\cN$ contracts to $\emptyset$ or $\{d_0\}$. Because $|e \cap B| \ge 2$ for all $e \in E(\cN_0)$, no $\cN_0$-edge shrinks to a singleton, so every pair $\{d_0, b\}$ ($b \in B$, existing by Lemma~\ref{lem:basic-mm}(1)) is a minimal edge of $\cJ$ (subsuming all larger $d_0$-edges). Choosing an inclusion-minimal member $S^*$ of $\{e \cap B : e \in E(\cN_0)\}$ ($k := |S^*| \ge 2$) and deleting $B \setminus S^*$ leaves the minor $\cJ \setminus (B \setminus S^*) = \{\{d_0, b\} : b \in S^*\} \cup \{S^*\} \cong J_k$, contradicting Lemma~\ref{lem:Jk-lehman}(1). Hence there exists $e_B \in E(\cN_0)$ with $|e_B \cap B| = 1$. Since $U_1 \subseteq e_B$, we obtain $|B \cap U_1| \le 1$ for every $B \in \cB$. Summing against $\lambda_B$ yields
\[
\frac{|U_1|}{r - 1} \;=\; \sum_{u \in U_1} \deg_\lambda(u) \;=\; \sum_{B \in \cB} \lambda_B |B \cap U_1| \;\le\; 1 \;\Longrightarrow\; |U_1| \;\le\; r - 1.
\]

(3) Suppose for contradiction that $S_{\mathrm{bad}} := \{v \in X : |\Sigma(v)| \le \Delta\}$ is nonempty, pick $v^* \in \arg\min_{v \in S_{\mathrm{bad}}} z^*_v$, and set $A := \Sigma(v^*) \subseteq U_1$ ($1 \le |A| \le \Delta$). Consider the proper $r$-ideal minor $\cN_A := (\cN / A) \setminus v^*$ on $V_A := \{d_0\} \sqcup (W \setminus (A \sqcup \{v^*\}))$. Every $r$-edge avoiding $v^*$ also avoids $A$ (since $a \in A \implies \cH(a) \subseteq \cH(v^*)$) and keeps size $r$; every edge of size $\ge r_{\mathrm{next}} = r + \Delta$ avoiding $v^*$ loses at most $|A| \le \Delta$ vertices and retains size $\ge r$. Thus $\bone_{V_A}$ is an $r$-cover of $\cN_A$. Moreover, choosing $e^* \in E(\cN_0)$ avoiding $v^*$ gives $e^* \setminus A \subseteq V_A \setminus \{d_0\}$ surviving in $\cN_A$, and choosing $B \in \cB$ containing $v^*$ gives $B \cap A = \emptyset$ (as $f \in \cH(a)$ contains $v^*$ for $a \in A$) and some $x \in B \setminus \{v^*\}$ whose incident link edges $f \in \cH(x)$ avoid $v^*$ and hence avoid $A$, so at least one $r$-edge survives in $\cN_A$.

Applying the exact same $\frac{1}{r}$-packing argument as in~(2) to $\bone_{V_A}$ on $\cN_A$ produces a supported cover $C_t \in b(\cN_A)$ containing $d_0$ and hitting $e^* \setminus A$ at some vertex $w^* \in W \setminus (A \sqcup \{v^*\})$. Every surviving $r$-edge $\{d_0\} \sqcup f$ ($v^* \notin f$) avoids $w^*$, so $\cH(w^*) \subseteq \cH(v^*)$ and $z^*_{w^*} \le z^*_{v^*} - \delta < z^*_{v^*}$ by Lemma~\ref{lem:basic-mm}(2). If $w^* \in U_1$, then $w^* \in \Sigma(v^*) = A$, contradicting $w^* \notin A$. If $w^* \in X$, then $\cH(w^*) \subseteq \cH(v^*)$ implies $\Sigma(w^*) \subseteq \Sigma(v^*) = A$, so $w^* \in S_{\mathrm{bad}}$ with $z^*_{w^*} < z^*_{v^*}$, contradicting minimality of $v^*$. Thus $|\Sigma(v)| \ge \Delta + 1$ for every $v \in X$.

For each $u \in U_1$, picking any $f_u \in \cH(u)$ gives $N_{\cG}(u) \subseteq f_u \setminus \{u\}$, so $|N_{\cG}(u)| \le r - 2$. Double-counting $\cG$ yields
\[
(\Delta + 1)(|W| - |U_1|) \;\le\; \sum_{v \in X} |\Sigma(v)| \;=\; \sum_{u \in U_1} |N_{\cG}(u)| \;\le\; (r - 2)|U_1|,
\]
so $(\Delta + 1)|W| \le (r + \Delta - 1)|U_1|$. Substituting $|W| \ge (\Delta + 2)(r - 1)$ and $|U_1| \le r - 1$ gives $(\Delta + 1)(\Delta + 2) \le r + \Delta - 1$, i.e., $r \ge (\Delta + 1)^2 + 2 \ge 6$.

(4) For any $B \in \cB$, any $v \in B \setminus U_1$, and any $u \in \Sigma(v)$, any $f \in \cH(u)$ contains $v$, so exact transversality $|B \cap f| = 1$ forces $u \notin B$ and $v' \notin f$ (hence $u \notin \Sigma(v')$) for every $v' \in (B \setminus U_1) \setminus \{v\}$. Thus $\{\Sigma(v) : v \in B \setminus U_1\}$ are pairwise-disjoint subsets of $U_1 \setminus B$, giving $(\Delta + 1)(|B| - |B \cap U_1|) \le |U_1| - |B \cap U_1|$, which rearranges to~\eqref{eq:block-cap}. If $|U_1| < r - 1$, then $\sum_{B \in \cB} \lambda_B |B \cap U_1| = \frac{|U_1|}{r - 1} < 1$ supplies some $B_0 \in \cB$ with $B_0 \cap U_1 = \emptyset$, whereupon~\eqref{eq:block-cap} gives $|U_1| \ge (\Delta + 1)|B_0| \ge (\Delta + 1)(\Delta + 2)$. Finally, $|W| = (r - 1)\sum_{B \in \cB} \lambda_B |B| \le (r - 1)\lfloor \frac{r + \Delta - 1}{\Delta + 1} \rfloor \le (r - 1)\lfloor r/2 \rfloor$ gives~\eqref{eq:order-ceiling}.
\end{proof}

\begin{figure}[ht]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[font=\small, >=Stealth]

\begin{scope}[shift={(-4.35, 0)}]
    \node[font=\bfseries\small] at (0, 3.25) {(a) Common-apex partition and disjoint sink sets};

    \node[circle, draw=black, fill=accentamber!25, line width=0.9pt, minimum size=0.60cm, font=\scriptsize\bfseries] (d0) at (0, 2.40) {$d_0$};

    \draw[draw=newfill!80!black, fill=priorfill!55, rounded corners=4pt, line width=0.9pt] (-3.35, 0.45) rectangle (3.35, 1.65);
    \node[font=\scriptsize\bfseries, text=newfill!80!black, anchor=west] at (-3.20, 1.40) {$U_1 = \bigcap_{e \in E(\cN_0)} e \quad (|U_1| \le r - 1)$};

    \node[circle, draw=newfill!80!black, fill=newfill, text=white, inner sep=1.3pt, font=\tiny\bfseries] (u0) at (-2.55, 0.85) {$u_0$};
    \node[circle, draw=newfill!80!black, fill=white, inner sep=1.3pt, font=\tiny] (u1) at (-1.25, 0.85) {$u_1$};
    \node[circle, draw=newfill!80!black, fill=white, inner sep=1.3pt, font=\tiny] (u2) at (-0.40, 0.85) {$u_2$};
    \node[circle, draw=newfill!80!black, fill=white, inner sep=1.3pt, font=\tiny] (u3) at (0.85, 0.85) {$u_3$};
    \node[circle, draw=newfill!80!black, fill=white, inner sep=1.3pt, font=\tiny] (u4) at (1.70, 0.85) {$u_4$};
    \node[font=\scriptsize] at (2.65, 0.85) {$\cdots$};

    \draw[accentblue, rounded corners=2pt, dashed, line width=0.8pt] (-1.58, 0.58) rectangle (-0.06, 1.12);
    \draw[failline, rounded corners=2pt, dashed, line width=0.8pt] (0.52, 0.58) rectangle (2.04, 1.12);

    \draw[draw=black!50, fill=openfill!65, rounded corners=4pt, line width=0.8pt] (-3.35, -1.80) rectangle (3.35, -0.45);
    \node[font=\scriptsize\bfseries, text=black!75, anchor=west] at (-3.20, -1.55) {$X = W \setminus U_1 \;\; (|\Sigma(v)| \ge \Delta + 1,\; |N_{\cG}(u)| \le r - 2)$};

    \node[circle, draw=accentblue, fill=accentblue!18, inner sep=1.3pt, font=\tiny\bfseries] (v1) at (-0.82, -0.95) {$v_1$};
    \node[circle, draw=failline, fill=failfill!18, inner sep=1.3pt, font=\tiny\bfseries] (v2) at (1.28, -0.95) {$v_2$};
    \node[font=\scriptsize] at (2.60, -0.95) {$\cdots$};

    \draw[black!75, line width=1.1pt, dotted, rounded corners=6pt] (-2.95, 1.16) -- (-2.15, 1.16) -- (-1.65, -0.60) -- (1.75, -0.60) -- (1.75, -1.28) -- (-2.95, -1.28) -- cycle;
    \node[font=\tiny\bfseries, text=black!80] at (-2.25, -0.95) {$B \in \cB$};

    \draw[->, accentblue, line width=0.9pt] (v1) -- (u1);
    \draw[->, accentblue, line width=0.9pt] (v1) -- (u2);
    \draw[->, failline, line width=0.9pt] (v2) -- (u3);
    \draw[->, failline, line width=0.9pt] (v2) -- (u4);

    \draw[black!45, thin] (d0) -- (-1.8, 1.65);
    \draw[black!45, thin] (d0) -- (0, 1.65);
    \draw[black!45, thin] (d0) -- (1.8, 1.65);

    \node[font=\scriptsize, align=center, text=black!75] at (0, -2.45)
        {Strict $z^*$-descent ($z^*_u \le z^*_v - \delta$) maps $B \setminus U_1$ to\\
        pairwise-disjoint $\Sigma(v_i) \subseteq U_1 \setminus B$.};
\end{scope}

\begin{scope}[shift={(0.25, -1.75)}, xscale=0.68, yscale=0.075]
    \node[font=\bfseries\small] at (7.6, 68.5) {(b) Feasible $(r, n)$ region (Theorem~\ref{thm:base-structure})};

    \draw[->, black!75, line width=0.8pt] (2.4, 0) -- (12.8, 0) node[right, font=\scriptsize] {$r$};
    \draw[->, black!75, line width=0.8pt] (2.4, 0) -- (2.4, 60) node[above, font=\scriptsize] {$n$};

    \foreach \rk in {3,4,5,6,7,8,9,10,11,12} {
        \draw[gray!25, thin] (\rk, 0) -- (\rk, 58);
        \node[below=2pt, font=\tiny] at (\rk, 0) {\rk};
    }
    \foreach \nn in {10,20,30,40,50} {
        \draw[gray!25, thin] (2.4, \nn) -- (12.5, \nn);
        \node[left=2pt, font=\tiny] at (2.4, \nn) {\nn};
    }

    \begin{scope}
        \clip (2.4, 0) rectangle (12.4, 58);
        \fill[openfill]
            (9,25) -- (10,28) -- (11,31) -- (12,34) --
            (12,67) -- (11,51) -- (10,46) -- (9,33) -- cycle;
        \draw[accentblue, line width=1.1pt]
            (3,3) -- (4,7) -- (5,9) -- (6,16) -- (7,19) -- (8,29) -- (9,33) -- (10,46) -- (11,51) -- (12,67);
        \draw[black!75, line width=1.0pt, dashed]
            (3,7) -- (4,10) -- (5,13) -- (6,16) -- (7,19) -- (8,22) -- (9,25) -- (10,28) -- (11,31) -- (12,34);
    \end{scope}

    \foreach \rk/\lo/\hi in {3/7/3, 4/10/7, 5/13/9} {
        \node[font=\tiny\bfseries, text=newfill!85!black] at (\rk, \lo+4) {$\emptyset$};
    }
    \fill[newfill] (6, 16) ellipse (0.14 and 1.35);
    \fill[newfill] (7, 19) ellipse (0.14 and 1.35);
    \draw[newfill, line width=3.2pt] (8, 22) -- (8, 29);

    \node[font=\tiny\bfseries, text=newfill!85!black, align=center] at (5.9, 31.0) {Excluded\\$3 \le r \le 8$};
    \draw[->, newfill!85!black, thin] (5.9, 25.5) -- (5.98, 17.8);
    \draw[->, newfill!85!black, thin] (6.4, 26.0) -- (6.95, 20.6);
    \draw[->, newfill!85!black, thin] (7.0, 28.5) -- (7.78, 26.0);

    \node[font=\tiny, text=openline!90!black] at (10.7, 38) {Open ($r \ge 9$)};
    \node[font=\tiny, text=accentblue!90!black, anchor=west] at (2.8, 53) {Ceiling $(r-1)\lfloor r/2\rfloor + 1$};
    \node[font=\tiny, text=black!75, anchor=west] at (2.8, 46) {Floor $3r - 2$ (dashed)};
\end{scope}

\end{tikzpicture}%
}
\caption{Common-apex geometry and order bounds. (a)~The multi-sink descent maps vertices of any exact transversal $B \in \cB$ outside $U_1$ (the dotted loop encloses $B$, including its at most one vertex $u_0 \in B \cap U_1$, shown in dark green) into pairwise-disjoint sink sets $\Sigma(v) \subseteq U_1 \setminus B$ of size at least $\Delta + 1$. (b)~Plotting the floor $n \ge 3r - 2$ against the ceiling $n \le (r - 1)\lfloor r/2 \rfloor + 1$ immediately eliminates $r \in \{3, 4, 5\}$, forces $n = 16$ at $r = 6$ and $n = 19$ at $r = 7$ (both excluded by Theorem~\ref{thm:boundary-r67}), and confines $r = 8$ to $22 \le n \le 29$ (excluded by Theorem~\ref{thm:r8-exclusion}).}
\label{fig:base-layer}
\end{figure}

\subsection{Lower-boundary exclusion and the ranks \texorpdfstring{$r = 6$}{r = 6} and \texorpdfstring{$r = 7$}{r = 7}}

By Theorem~\ref{thm:base-structure}(3)--(4) (illustrated in Figure~\ref{fig:base-layer}), every remaining common-apex clutter at $r = 6$ has $\Delta = 1$, $|U_1| = 5$, and $n = 16 = 3\cdot 6 - 2$, while every such clutter at $r = 7$ has $\Delta = 1$, $|U_1| = 6$ (since $(\Delta + 1)(\Delta + 2) = 6 = r - 1$), and $n = 19 = 3\cdot 7 - 2$ (since $|B| \le \lfloor 7/2 \rfloor = 3$). We now rule out the entire lower boundary $(\Delta = 1, n = 3r - 2, |U_1| = r - 1)$ across $r \in \{6, 7, 8, 9\}$ simultaneously, settling $r = 6$ and $r = 7$.

We first establish a short universal upper bound on $\tau(\cN_0 / U_1)$ via the contraction-deletion minor $\cR(A; v) := (\cN \setminus v) / A$. For $v \in X$, define $\cH_v := \{f \in E(\cH) : v \notin f\}$ and $Z_v := W \setminus (\{v\} \cup \bigcup_{f \in \cH_v} f)$.

\begin{lemma}[Cover bound via contraction-deletion and absence of $(r - 1)$-partitions]
\label{lem:tau-MU1-bound}
Under the hypotheses of Theorem~\ref{thm:base-structure} with $r \ge 6$, let $v^* \in \arg\min_{w \in X} z^*_w$. Then $Z_{v^*} = \Sigma(v^*)$, and:
\begin{enumerate}[label=\textnormal{(\arabic*)},leftmargin=*,nosep]
\item $\bigcap_{f \in \cH_{v^*}} f = \emptyset$, and $\tau((\cN_0 / U_1) \setminus v^*) \le \left\lfloor \frac{|W| - 2r + \Delta + 2}{\Delta + 1} \right\rfloor$.
\item Whenever $\Delta = 1$ and $n = 3r - 2$ ($|W| = 3(r - 1)$), we have $\tau((\cN_0 / U_1) \setminus v^*) \le \lfloor r/2 \rfloor$ and $\tau(\cN_0 / U_1) \le \lfloor r/2 \rfloor + 1$; furthermore, when $|U_1| = r - 1$, $W$ admits \emph{no} $(r - 1)$-partition into pairwise-disjoint covers $B_1, \dots, B_{r-1} \in b(\cN / d_0)$.
\end{enumerate}
\end{lemma}

\noindent\emph{Proof idea.} Minimality of $z^*_{v^*}$ over $X$ forces $Z_{v^*} = \Sigma(v^*)$ and $\bigcap_{f \in \cH_{v^*}} f = \emptyset$. Deleting $v^*$ and contracting any $\Delta$-subset $A \subseteq \Sigma(v^*)$ yields a proper $r$-ideal minor $\cR = (\cN \setminus v^*)/A$; conditioning a $\frac{1}{r}$-packing of covers of $\cR$ on the event that a cover avoids $d_0$ cancels $|\Sigma(v^*)|$ identically and bounds $\tau((\cN_0/U_1)\setminus v^*)$, which in turn precludes any $(r - 1)$-partition of $W$ for $r \ge 6$. Full proof in Appendix~\ref{app:common-apex}.

\begin{theorem}[Lower-boundary exclusion for $r \in \{6, 7, 8, 9\}$ and exclusion of $r = 6, 7$]
\label{thm:boundary-r67}
For every $r \in \{6, 7, 8, 9\}$, there exists no minor-minimal non-$r$-ideal clutter $\cN$ with $\min_{h \in E(\cN)} |h| = r$, $\tau(\cN_r) = 1$, $\Delta = 1$, $n = 3r - 2$, and $|U_1| = r - 1$. Consequently,
\[
\tau(\cN_r) \;\ge\; 2 \qquad\text{for all } r \in \{3, 4, 5, 6, 7\}.
\]
\end{theorem}

\noindent\emph{Proof idea.} On the lower boundary $(\Delta = 1, n = 3r - 2, |U_1| = r - 1)$, every block $B \in \cB$ has $|B \setminus U_1| = 2$, inducing a fractional perfect matching on $X$ whose extreme points (by Balinski's theorem) decompose $X$ into vertex-disjoint edges and an even number of at most four odd cycles. Alternating $2$-colorings of the odd cycles produce pairs of $r$-covers of strictly proper minors averaging to $2\bone_V$ (contradicting $z^*(V) < r$) unless four odd cycles force all edges $U_1 \sqcup \{x, w\} \in E(\cN_0)$ across a large bipartition; contracting a sink then produces a sunflower of $r$-edges whose incidence count yields a contradiction. Full proof in Appendix~\ref{app:common-apex}.

\subsection{Star disjointness, weighted-cover certificates, and the rank \texorpdfstring{$r = 8$}{r = 8}}

We now develop three general tools that simultaneously exclude $|U_1| = 6$ for \emph{every} $r \ge 8$, rule out the maximum boundary for every even $r \ge 4$, and rule out all remaining orders $n \in \{23, \dots, 29\}$ at $r = 8$ uniformly.

Write $V_2 := \{x \in X : |\Sigma(x)| = 2\}$ for the set of vertices of minimum sink degree. For any subfamily $\cF \subseteq \cB$, write $\mathrm{wt}(\cF) := \sum_{B \in \cF} (r - 1)\lambda_B$ for its scaled packing weight, and partition the exact-transversal packing $\cB = \cB_1 \sqcup \cB_0$ into $\cB_1 := \{B \in \cB : |B \cap U_1| = 1\}$ ($\mathrm{wt}(\cB_1) = |U_1|$) and $\cB_0 := \{B \in \cB : B \cap U_1 = \emptyset\}$ ($\mathrm{wt}(\cB_0) = r - 1 - |U_1|$). For $u \in U_1$, write $\cE_r(u) := \{h \in \cN_r : u \in h\}$.

\begin{lemma}[Star disjointness, weighted-cover certificate, and repeated-block coupling]
\label{lem:allr-tools}
Under the hypotheses of Theorem~\ref{thm:base-structure} with $r \ge 4$ and $s := |U_1| \le r - 1$, assume $|\Sigma(x)| \ge 2$ for every $x \in X$ (automatic by Theorem~\ref{thm:base-structure}(3)).
\begin{enumerate}[label=\textnormal{(\arabic*)},leftmargin=*,nosep]
\item \textnormal{(Star disjointness.)} For every $v \in V_2$ with $\Sigma(v) = \{u_1, u_2\}$, we have $\cE_r(u_1) \cap \cE_r(u_2) = \emptyset$, and $u_1, u_2 \notin F_j$ for every $j \in U_1 \setminus \{u_1, u_2\}$ and every $F_j \in \cE_r(j)$ avoiding $v$.
\item \textnormal{(Weighted-cover certificate.)} Suppose $V_2 \neq \emptyset$. Fix $v \in V_2$ ($\Sigma(v) = \{u_1, u_2\}$), choose an indexed family $(F_\ell \in \cE_r(\ell))_{\ell \in U_1}$ with $v \notin F_\ell$ for all $\ell \in U_1 \setminus \{u_1, u_2\}$ (coincidences allowed), and set $k(x) := |\{\ell \in U_1 : x \in F_\ell\}|$ (so $k(u_1) = k(u_2) = 1$, $k(v) = 2$, $k(d_0) = s$, and $k(x) \ge |\Sigma(x)| \ge 2$ for all $x \in X$). On the proper $r$-ideal minor $H := \cN / u_1$, the vector $y := \bone_{V \setminus \{u_1\}} + e_v$ is an $r$-cover; for any packing $r\sum_{T \in b(H)} \mu(T)\bone_T \le y$ and cost $c(x) := k(x) + \bone_{x \in U_1 \setminus \{u_1\}}$, the $2$-element cover $T_0 := \{d_0, u_2\}$ is the unique $d_0$-containing cover in $\supp(\mu)$ (with exact weight $r\mu(T_0) = 1$ and cost $c(T_0) = s + 2$), and
\[
q_s \;:=\; \sum_{c(T) = s} r\mu(T) \;\ge\; r - s + 1 \;\ge\; 2.
\]
Every $T \in \supp(\mu)$ with $c(T) = s$ satisfies $T \subseteq X$, $T \in b(\cN)$ (hence $T$ covers $\cN_0 / U_1$), $|T \cap F_\ell| = 1$ for all $\ell \in U_1$, and $\sum_{x \in T} k(x) = s$.
\item \textnormal{(Maximum-order parity exclusion for even $r$.)} For every even $r \ge 4$, no common-apex clutter with $|U_1| = r - 1$, $V_2 \neq \emptyset$, unique stars $|\cE_r(u)| = 1$ ($\forall u \in U_1$), and $|\Sigma(x)|$ even for all $x \in X$ exists; in particular, the maximum boundary $n = \binom{r - 1}{2} + r$ (where $V_2 = X$) is impossible for every even $r \ge 4$.
\item \textnormal{(Repeated-block coupling.)} For any $t$-element transversal $T \subseteq X$ of $\cN_0 / U_1$ with $1 \le t \le s - 2$ and $T \cap \bigcup_{B \in \cB_0} B = \emptyset$, setting $p_S := \sum_{B \in \cB_1 : B \cap T = S} (r - 1)\lambda_B$ for $S \subseteq T$, we have
\[
\sum_{\substack{S \subseteq T \\ |S| \ge 2}} p_S \;>\; 1.
\]
In particular, no such $T$ can have $|T| \le 2$ (so $\tau(\cN_0 / U_1) \ge 3$ whenever $|U_1| = r - 1 \ge 4$).
\end{enumerate}
\end{lemma}

\noindent\emph{Proof idea.} Contracting a sink $u_1 \in \Sigma(v)$ and testing the $r$-cover $y = \bone_{V \setminus \{u_1\}} + e_v$ on the proper $r$-ideal minor $\cN / u_1$ proves star disjointness~(1) by a linear-cost contradiction and forces a positive mass $q_s \ge r - s + 1$ of minimum-cost covers $T \subseteq X$ in~(2) (giving the parity obstruction~(3) for even $r$). Part~(4) couples blocks from $\cB_1$ and $\cB_0$ into a random multiset of $r - 1$ blocks missing at least one vertex of $U_1$, contradicting $z^*(V) < r$ whenever $\sum_{|S| \ge 2} p_S \le 1$. Full proof in Appendix~\ref{app:common-apex}.

\begin{theorem}[Exclusion of $|U_1| = 6$ ($r \ge 8$) and of rank $r = 8$]
\label{thm:r8-exclusion}
\begin{enumerate}[label=\textnormal{(\arabic*)},leftmargin=*,nosep]
\item For every $r \ge 8$, no minor-minimal non-$r$-ideal clutter $\cN$ with minimum edge size $r$, $\tau(\cN_r) = 1$, and $|U_1| = 6$ exists. Consequently, every minor-minimal non-$r$-ideal clutter with minimum edge size $r \ge 8$ and $\tau(\cN_r) = 1$ satisfies $|U_1| \ge 7$.
\item At $r = 8$, no minor-minimal non-$8$-ideal clutter $\cN$ with $\min_{h \in E(\cN)} |h| = 8$, $\tau(\cN_8) = 1$, and $|U_1| = 7$ exists.
\end{enumerate}
\end{theorem}

\noindent\emph{Proof idea.} For $|U_1| = 6$ ($r \ge 8$), Lemma~\ref{lem:allr-tools}(1) forces the $r$-edge stars of distinct vertices in $U_1$ to be pairwise disjoint, partitioning $X$ into vertices of multiplicity $2$ and $3$ (with exactly six vertices of multiplicity $3$) across a chosen family of six $r$-edges; equality in the weight sum of Lemma~\ref{lem:allr-tools}(2) combined with Lemma~\ref{lem:allr-tools}(4) then yields the contradiction $6 \le 4$. At $r = 8$ and $|U_1| = 7$, Lemma~\ref{lem:allr-tools}(2) produces a $3$-element transversal $T = \{t_1, t_2, t_3\}$ of $\cN_0 / U_1$ with multiplicity partition $(3, 2, 2)$; star disjointness forbids any packing block from containing $\{t_1, t_2\}$ or $\{t_1, t_3\}$, contradicting Lemma~\ref{lem:allr-tools}(4). Full proof in Appendix~\ref{app:common-apex}.

Combining Theorems~\ref{thm:base-structure}, \ref{thm:boundary-r67}, and \ref{thm:r8-exclusion} (at $r = 8$, Theorem~\ref{thm:base-structure}(4) forces $|U_1| \in \{6, 7\}$) yields our main common-apex exclusion theorem:

\begin{corollary}[Exclusion of the common-apex case for $3 \le r \le 8$]
\label{cor:r3to8}
For every $r \in \{3, 4, 5, 6, 7, 8\}$ and every minor-minimal non-$r$-ideal clutter $\cN = (V, E)$ with $\min_{h \in E(\cN)} |h| = r$ (of arbitrary order $n \ge 1$ and arbitrary mixed edge sizes $\ge r$), we have
\[
\tau(\cN_r) \;\ge\; 2.
\]
\end{corollary}

\section{Lehman-Minor Exclusions Across All Ranks}
\label{sec:lehman-ext}

We now turn to the complementary regime $\tau(\cN_r) \ge 2$ and study extensions of proper Lehman minors across arbitrary rank $r$. Throughout this section, $\cN = (V, E)$ is a minor-minimal non-$r$-ideal clutter with minimum edge size $\min_{e \in E(\cN)} |e| = r$ and $\tau(\cN_r) \ge 2$ (with arbitrary mixed edge sizes $\ge r$). Suppose $D, C \subseteq V$ are disjoint sets ($|D| \ge 2$) such that $\cM := \cN \setminus D / C$ on $W := V \setminus (D \cup C)$ ($m := |W|$) is a nondegenerate Lehman clutter satisfying~\eqref{eq:lehman-core} with minimum edge size $q \ge r + 1$, covering number $s = \tau(\cM) \ge 2$, and core parameter $d := q s - m \ge 1$. Write $A, B \in \{0, 1\}^{m \times m}$ for the matched square incidence matrices of the minimum edges $A_1, \dots, A_m$ and minimum covers $B_1, \dots, B_m$ of $\cM$, so $A B^T = A^T B = J_m + d I_m$ and $\det(A), \det(B) \neq 0$ by Lemma~\ref{lem:Jk-lehman}(2).

We call vertices of $D$ \emph{roots}, vertices of $C$ \emph{specials}, and vertices of $W$ \emph{ordinary sites}. A \emph{private edge} at a root $u \in D$ is an edge $e \in E(\cN)$ with $e \cap D = \{u\}$; its \emph{ordinary trace} is $e \cap W$. A root $u \in D$ is \emph{active} if it belongs to a private minimum $r$-edge of $\cN$. The extension has \emph{sharp order} when $m = r s + 1$ (and \emph{larger order} when $m > r s + 1$). By Lemma~\ref{lem:Jk-lehman}(2), since $q \ge r + 1$ and $m = q s - d \ge (q - 1)s + 1$, sharp order $m = r s + 1$ forces
\begin{equation}
\label{eq:sharp-identities}
q \;=\; r + 1, \qquad d \;=\; s - 1, \qquad\text{and}\qquad B_i \subseteq A_i \quad\forall\, i \in \{1, \dots, m\}
\end{equation}
(because $|A_i \cap B_i| = 1 + d = s = |B_i|$).

\paragraph{Packing terminology.}
Throughout this section, we repeatedly apply Lemma~\ref{lem:r-ideal-poly}(1) to a feasible $r$-cover $y$ (referred to as a \emph{capacity vector}) on a proper $r$-ideal minor $\cN'$, obtaining a probability distribution $\mu$ on covers of $\cN'$ with $r\sum_t \mu_t \bone_{B_t} \le y$. A cover $B_t \in \supp(\mu)$ is called a \emph{supported draw}. An edge $e \in E(\cN')$ is \emph{tight} when $y(e) = r$, which forces $|B_t \cap e| = 1$ for every supported draw and $r\Prb_\mu[v \in B_t] = y_v$ for every $v \in e$; in particular, a vertex with $y_v = 1$ on a tight edge occurs with probability $1/r$ (scaled weight $r\Prb_\mu[v \in B_t] = 1$). A deleted or contracted ordinary site $j \in W$ is called a \emph{hole}.

\subsection{Sharp-order pure-deletion exclusions for all \texorpdfstring{$r \ge 3$}{r >= 3}}

We begin with the pure-deletion case $C = \emptyset$, where $D$ is an inclusion-minimal transversal of $\cN_r$ (so every root $u \in D$ is active).

\begin{lemma}[Sharp-order private-trace uniqueness and displacement bound, arbitrary $(|D|, |C|)$]
\label{lem:sharp-displacement}
Let $r \ge 3$, let $\cN$ be minor-minimal non-$r$-ideal with $\min_{e \in E(\cN)} |e| = r$, and let $\cM = \cN \setminus D / C$ on $W$ be a sharp-order ($m = r s + 1$, $q = r + 1$, $d = s - 1$) nondegenerate Lehman minor. Let $u \in D$ be an active root, and let $h$ be the minimum size of an ordinary trace $S = e \cap W$ over all $u$-private edges $e \in E(\cN)$ (so $r - 1 - |C| \le h \le r - 1$). Then:
\begin{enumerate}[label=\textnormal{(\arabic*)},leftmargin=*,nosep]
\item The shortest $u$-private ordinary trace $P$ (of size $h$) is \emph{unique}. Moreover, $|B_i \cap P| \le 1$ for every $i$, and every $B_i$ meeting $P$ hits every $u$-private ordinary trace (including traces of edges larger than $r$).
\item Letting $I_u := \{i : B_i \cap P = \emptyset\}$ be the bad labels at $u$, we have $B\bone_P = \bone - \bone_{I_u}$ and $A^T \bone_{I_u} = (r + 1 - h)\bone - d\bone_P$. In particular, if $h > 0$ then $h \le r + 1 - d$.
\item \textnormal{(Displacement bound.)} Every $u$-private ordinary trace $S$ of size strictly less than $h + d$ contains $P$. In particular, if $d > |C|$, then every $u$-private minimum $r$-edge contains $P$; and if $|C| \le r - 2$, then $s \le |C| + 3$.
\end{enumerate}
\end{lemma}

\noindent\emph{Proof idea.} Packing capacities $r - h$ at $u$ and $1$ on $W \setminus \{j\}$ on the single-hole contraction $(\cN \setminus (D \setminus \{u\}))/(C \cup \{j\})$ forces exact minimum covers $B_i$ of $\cM$ with unique scaled cover weights $\lambda_i = (1 - \bone_{j \in A_i})/d$; varying the hole $j$ yields every cover $B_i$ with positive weight, determining $B\bone_P = \bone - \bone_{I_u}$ and yielding~(1)--(3) directly from $A^T B = J + d I$. Full proof in Appendix~\ref{app:lehman-ext}.

\begin{theorem}[Sharp-order pure-deletion exclusions for all $r \ge 3$]
\label{thm:sharp-pure}
Let $r \ge 3$, let $\cN = (V, E)$ be a minor-minimal non-$r$-ideal clutter with $\min_{h \in E(\cN)} |h| = r$, let $D$ be an inclusion-minimal transversal of $\cN_r$ with $|D| \ge 2$, and suppose $\cM := \cN \setminus D$ on $W = V \setminus D$ is a sharp-order ($m = r s + 1$) nondegenerate Lehman clutter with covering number $s = \tau(\cM) \ge 2$. Then:
\begin{enumerate}[label=\textnormal{(\arabic*)},leftmargin=*,nosep]
\item \textnormal{(No $s \ge 4$ for any $|D| \ge 2$.)} Necessarily $s \le 3$ (independent of $r$ and $|D|$).
\item \textnormal{(No $|D| = 2$ for any $s \ge 2$.)} Necessarily $|D| \ge 3$.
\item \textnormal{(The $s = 3$ containment law and $|D| = 3$ exclusion.)} When $s = 3$, every minimum $r$-edge $f \in \cN_r$ with $S := f \cap D$ and $R := f \cap W$ satisfies $R \subseteq \bigcup_{u \in S} P_u$ (where $P_u$ is the unique private minimum residual at $u$ of size $r - 1$) and $|S| \neq 2$. Consequently, $|D|(r - 1) \ge 3r + 1$, which excludes all $|D| = 3$ sharp-order deletions at $s = 3$ (and $|D| = 4$ for $r \in \{3, 4\}$, and forces $|D| \ge 7$ at $r = 3$).
\end{enumerate}
\end{theorem}

\noindent\emph{Proof idea.} Part~(1) follows immediately from Lemma~\ref{lem:sharp-displacement}(2) at $h = r - 1$. For $|D| = 2$ in~(2), write $D = \{a, b\}$ with unique private traces $P_a, P_b$: deleting an ordinary site outside $P_a \cap P_b$ whose incident set of joint minimum $r$-edges is inclusion-minimal forces two distinct $2$-element covers of $\cM$ inside a single joint-edge equivalence class, which is contradicted by contracting one site in $P_a \setminus P_b$. At $s = 3$ in~(3), induction on $|f \cap D|$ via single-hole contractions and $A^T B = J + 2I$ forces $f \cap W \subseteq \bigcup_{u \in f \cap D} P_u$ and $|f \cap D| \neq 2$, yielding $|D|(r - 1) \ge 3r + 1$. Full proof in Appendix~\ref{app:lehman-ext}.

\subsection{Sharp-order \texorpdfstring{$(2, 1)$}{(2, 1)} (\texorpdfstring{$s \ge 3$}{s >= 3}) and \texorpdfstring{$(2, 2)$}{(2, 2)} (\texorpdfstring{$s \ge 4$}{s >= 4}) exclusions for \texorpdfstring{$r \ge 4$}{r >= 4}}

We now allow contracted specials ($|C| \ge 1$) and prove two sharp-order exclusions valid for all $r \ge 4$ (for $(|D|, |C|) = (2, 1)$ with $s \ge 3$, leaving only the $s = 2$ odd-cycle case, and for $(2, 2)$ with $s \ge 4$). We first isolate a general deletion lemma that does not require sharp order.

\begin{lemma}[Two roots and a deletion obstruction]
\label{lem:protected-del}
Let $r \ge 3$, let $\cN$ be minor-minimal non-$r$-ideal with $\min|h| = r$, and let $\cM = \cN \setminus D / C$ on $W$ satisfy $D = \{a, b\}$, where $D$ is a transversal of $\cN_r$, $C \neq \emptyset$, and $\tau(\cM) \ge 3$. The following three conditions cannot hold simultaneously:
\begin{enumerate}[label=\textnormal{(\roman*)},leftmargin=*,nosep]
\item There is a $b$-private edge $e_b \in E(\cN)$ (possibly of size $> r$) whose ordinary trace $P_0 := e_b \cap W$ lies in the ordinary intersection $H := \bigcap \{e \cap W : e \in \cN_r \text{ is } b\text{-private}\}$.
\item Every special $c \in C$ lies in some minimum $r$-edge containing $a$; choosing one such edge per special, let $K \subseteq W$ be the union of their ordinary sites.
\item There exists an ordinary site in $W \setminus (K \cup H)$.
\end{enumerate}
\end{lemma}

\noindent\emph{Proof idea.} Deleting a site $j \in W \setminus (K \cup H)$ whose incident set of minimum $r$-edges is inclusion-minimal keeps all chosen minimum $r$-edges at $a$ and $e_b$ intact. In a $\frac{1}{r}$-packing on $\cN \setminus j$, any supported cover containing $a$ avoids $C \cup K$, meets $H$ at most once, and excludes every other site of $W \setminus (K \cup H)$ by Lemma~\ref{lem:basic-mm}(3); restoring $j$ yields a cover of $\cM$ of size at most $2 < 3$. Full proof in Appendix~\ref{app:lehman-ext}.

\begin{theorem}[Sharp-order $(2, 1)$ ($s \ge 3$) and $(2, 2)$ ($s \ge 4$) exclusions for $r \ge 4$]
\label{thm:sharp-dc}
Let $r \ge 4$, let $\cN = (V, E)$ be a minor-minimal non-$r$-ideal clutter with $\min_{h \in E(\cN)} |h| = r$ and $\tau(\cN_r) \ge 2$, and suppose $\cM := \cN \setminus D / C$ on $W$ is a sharp-order ($m = r s + 1$) nondegenerate Lehman minor with $|D| = 2$ and $1 \le \ell := |C| \le r - 2$. Then:
\begin{enumerate}[label=\textnormal{(\arabic*)},leftmargin=*,nosep]
\item \textnormal{(Sharp ceiling.)} Necessarily $s \le \ell + 2$; moreover, at $s = \ell + 2$, each root in $D$ must miss at least one special of $C$ in all of its incident minimum $r$-edges.
\item \textnormal{(Sharp $(2, 1)$ exclusion for $s \ge 3$.)} If $|C| = 1$, then $s = 2$ (no sharp-order $(2, 1)$ extension with $s \ge 3$ exists for any $r \ge 4$).
\item \textnormal{(Sharp $(2, 2)$ exclusion for $s \ge 4$.)} If $|C| = 2$, then $s \le 3$ (no sharp-order $(2, 2)$ extension with $s \ge 4$ exists for any $r \ge 4$).
\end{enumerate}
\end{theorem}

\noindent\emph{Proof idea.} For~(1)--(2), whenever $s \ge \ell + 2$, Lemma~\ref{lem:sharp-displacement}(3) forces every private minimum $r$-edge to contain its root's unique shortest trace, so any root witnessing all $\ell$ contracted specials triggers Lemma~\ref{lem:protected-del}. For~(3) at $|C| = 2$ and $s = 4$, each root pairs with a distinct special and has at most $3$ additional private ordinary vertices (proved by a single contraction and a count over core edges); forming a cover $T$ from one root, the other root's special, and its additional private vertices yields a complement witness $F$ via Lemma~\ref{lem:basic-mm}(4) before deleting a site $j \notin F$ outside all private minimum $r$-edges, which forces more than $r - 2$ expected hits in $F \setminus T$ (see Figure~\ref{fig:lehman-ext} in Appendix~\ref{app:lehman-ext}). Full proof in Appendix~\ref{app:lehman-ext}.

\subsection{Excess bounds and parity laws beyond sharp order}

Finally, we establish two quantitative results governing the regime beyond sharp order ($m > r s + 1$). Fix a root $u \in D$, delete $D \setminus \{u\}$, and contract $C$, obtaining a proper $r$-ideal minor on $\{u\} \sqcup W$ whose $u$-avoiding minor is $\cM$ (with minimum edge size $q \ge r + 1$, covering number $s$, and $d = q s - m \ge 1$). Call a minimum cover $B_i$ of $\cM$ \emph{good} (at $u$) if it hits every $u$-private ordinary trace (including larger private edges), and \emph{bad} otherwise; write $g_i := 1$ if $B_i$ is good and $g_i := 0$ if $B_i$ is bad.

\begin{theorem}[Excess bound and repeated-cover avoidance/exactness for $m > rs + 1$]
\label{thm:larger-order}
Under the standing hypotheses above, fix an active root $u \in D$ and a shortest $u$-private ordinary trace $P$ of size $h \le r - 1$.
\begin{enumerate}[label=\textnormal{(\arabic*)},leftmargin=*,nosep]
\item \textnormal{(Quantitative excess bound.)} Define the nonnegative integer excess $e_i := |B_i \cap P| - g_i \ge 0$ for each $i \in \{1, \dots, m\}$. Whenever either $d = 1$ (and $q \ge r + 1$ is arbitrary) or $q = r + 1$ (and $d \ge 1$ is arbitrary), we have
\begin{equation}
\label{eq:excess-bound}
r \sum_{i = 1}^m e_i \;\le\; (m - r s)(m - h).
\end{equation}
In particular, for thin three-covers ($q = r + 1, s = 3, d = 1, m = 3r + 2$) with $|C| = 1$ ($h \ge r - 2$), $\sum_i e_i \le 4 + \frac{8}{r}$ ($\le 4$ for $r \ge 9$); for the first wider cycle ($q = r + 2, s = 2, d = 1, m = 2r + 3$) with $|C| = 1$, $\sum_i e_i \le 3 + \frac{15}{r}$ ($\le 3$ for $r \ge 16$).
\item \textnormal{(Repeated-cover avoidance/exactness theorem.)} For any multiset (list allowing repetitions) of at most $r$ minimum covers of $\cM$ that includes at least one bad cover, there exists a $u$-private ordinary trace $S$ that is disjoint from every listed bad cover and hits every listed good cover \emph{exactly once}.
\item \textnormal{(Thin three-cover odd-cycle avoidance and wider odd-cycle even-run parity.)}
\begin{itemize}[leftmargin=*,nosep]
\item In the thin three-cover case ($q = r + 1, s = 3, d = 1$), letting $Z_b$ be the union of all bad triples $B_i$, every good triple contains a vertex outside $Z_b$; at $r \ge 5$, no good triple can contain two ``forced'' vertices (vertices forming the sole point outside $Z_b$ of some good triple); and no odd cycle of $k$ distinct vertices joined by good triples whose third vertices lie in $Z_b$ can have those third vertices covered by $c \ge 1$ bad triples with $k + c \le r$.
\item In any odd-cycle Lehman minor ($s = 2, d = 1, m = 2q - 1$, $q \ge r + 1$) whose minimum covers $B_i$ are the edges of $C_m$, every maximal run of consecutive good edges has \emph{even} length, forcing the total excess $\Lambda := \sum_{i = 1}^m e_i = 2h - (\text{\# good edges})$ to be even (improving the first wider cycle bound to $\Lambda \le 2$ for $r \ge 16$). Moreover, at $q = r + 2$ ($m = 2r + 3$), if there are at least three odd-length maximal runs of bad edges, then $\Lambda = 0$ and the shortest $u$-private trace is unique.
\end{itemize}
\end{enumerate}
\end{theorem}

\noindent\emph{Proof idea.} For~(1), for each index $k$ and each matched vertex $x \in A_k \cap B_k$, deleting the hole set $H_{k, x} := (B_k \setminus A_k) \cup \{x\}$ (and uniformly trimming to $r$ covers when $d = 1$) builds integral capacity vectors packing $r$ covers of $\cM$; uniform averaging over $(k, x)$ gives~\eqref{eq:excess-bound}. Part~(2) packs the incidence sum $y$ of any length-$r$ multiset of covers on $(\cN \setminus (D \setminus \{u\}))/C$, where nonsingularity of $B$ forces exactness on good covers and avoidance of bad covers, and~(3) applies~(2) to small forbidden patterns of triples and alternating odd-cycle runs. Full proof in Appendix~\ref{app:lehman-ext}.

\section{Discussion}
\label{sec:discussion}

Guoli Ding's 1993 conjecture remains open for every $r \ge 3$, yet the results established here sharply restrict the structure of any minimal counterexample. By Theorem~\ref{thm:equiv}, attacking the conjecture at rank $r$ is equivalent to classifying minor-minimal non-$r$-ideal clutters; by Theorem~\ref{thm:Nrstar} and Proposition~\ref{prop:N3star-minimal}, however, any such classification must accommodate clutters that are not minimally non-ideal yet still obey Lehman's core identity~\eqref{eq:lehman-core}, at least at $r = 3$.

In the common-apex case $\tau(\cN_r) = 1$ (with minimum edge size $r$), our multi-sink descent, Balinski $2$-coloring averaging, star disjointness, and repeated-block coupling arguments rule out all six ranks $r = 3, 4, 5, 6, 7, 8$, while confining higher ranks to the range $3r - 2 \le n \le (r - 1)\lfloor r/2 \rfloor + 1$ with $|U_1| \ge 7$. The sharp-order Lehman-minor exclusions of Section~\ref{sec:lehman-ext} rule out entire infinite families of deletion and deletion-contraction minors for all ranks simultaneously, leaving the sharp-order odd-cycle case ($s = 2$) and the regime beyond sharp order ($m > rs + 1$) as the principal remaining obstructions. In a companion preprint~\cite{Goel2026}, we further verify Ding's conjecture at rank $r = 3$ for every clutter without $2$-edges on at most $11$ vertices.

Several natural questions arise from the results of Sections~\ref{sec:foundations}--\ref{sec:lehman-ext}.

\begin{conjecture}[Universal common-apex exclusion]
\label{conj:common-apex}
For every integer $r \ge 3$ and every minor-minimal non-$r$-ideal clutter $\cN$ with minimum edge size $r$, the minimum $r$-edges have covering number $\tau(\cN_r) \ge 2$.
\end{conjecture}

Theorem~\ref{thm:base-structure} through Corollary~\ref{cor:r3to8} prove Conjecture~\ref{conj:common-apex} for all $r \in \{3, 4, 5, 6, 7, 8\}$ and rule out $|U_1| = 6$ for every $r \ge 8$ as well as the maximum boundary for every even $r \ge 4$; the first open rank is $r = 9$ (with $|U_1| \in \{7, 8\}$ and $25 \le n \le 33$). Finding a uniform argument for all $r \ge 3$ that rules out the entire interval $3r - 2 \le n \le (r - 1)\lfloor r/2 \rfloor + 1$ without rank-by-rank analysis remains open.

\begin{conjecture}[Sharp-order Lehman-minor exclusion for all $r \ge 4$]
\label{conj:sharp-dc}
For every integer $r \ge 4$, no minor-minimal non-$r$-ideal clutter $\cN$ with minimum edge size $r$ and $\tau(\cN_r) \ge 2$ admits a sharp-order ($m = r s + 1$) nondegenerate Lehman minor $\cM = \cN \setminus D / C$ with $|D| = 2$ and $|C| \in \{1, 2\}$.
\end{conjecture}

Theorem~\ref{thm:sharp-dc} settles Conjecture~\ref{conj:sharp-dc} for all $(2, 1)$ minors with $s \ge 3$ and all $(2, 2)$ minors with $s \ge 4$ across every $r \ge 4$; the remaining cases are sharp $(2, 1)$ odd-cycle minors ($s = 2$) and sharp $(2, 2)$ minors with $s \in \{2, 3\}$.

\begin{openproblem}[Minor-minimal Lehman cores failing minimal non-idealness for $r \ge 4$]
\label{prob:non-mni-r4}
Does there exist, for any integer $r \ge 4$ (or for all $r \ge 4$), a minor-minimal non-$r$-ideal clutter $\cN$ that satisfies Lehman's core property~\eqref{eq:lehman-core} with $r_0 \le r$ yet is not minimally non-ideal?
\end{openproblem}

At $r = 3$, Proposition~\ref{prop:N3star-minimal} provides the $14$-vertex example $\cN_3^*$, yet Theorem~\ref{thm:Nrstar}(4) shows that its natural generalization $\cN_r^*$ loses minor-minimality for every $r \ge 4$ via an explicit $C_3^2$ minor. Whether Lehman cores that are not minimally non-ideal occur for all ranks $r \ge 3$ or are an exceptional low-rank phenomenon at $r = 3$—and whether a short computer-free proof of the minor-minimality of $\cN_3^*$ exists—remains open.

\clearpage
\appendix

\section{Proofs for Common-Apex Ranks 6--8}
\label{app:common-apex}

This appendix collects the complete proofs of Lemma~\ref{lem:tau-MU1-bound}, Theorem~\ref{thm:boundary-r67}, Lemma~\ref{lem:allr-tools}, and Theorem~\ref{thm:r8-exclusion} from Section~\ref{sec:common-apex}.

\begin{proof}[Proof of Lemma~\ref{lem:tau-MU1-bound}]
If some $w \in Z_{v^*} \cap X$ existed, then $\cH(w) \subseteq \cH(v^*)$ would give $z^*_w \le z^*_{v^*} - \delta < z^*_{v^*}$ by Lemma~\ref{lem:basic-mm}(2), contradicting the choice of $v^*$; thus $Z_{v^*} = Z_{v^*} \cap U_1 = \Sigma(v^*)$.

(1) First verify $\bigcap_{f \in \cH_{v^*}} f = \emptyset$. If $x \in \bigcap_{f \in \cH_{v^*}} f$, pick $B \in \cB$ containing $x$ ($|B| \ge 3$). Every $w \in B \setminus \{x\}$ avoids all $f \in \cH_{v^*}$ (by exact transversality $|B \cap f| = 1$) and therefore lies in $\{v^*\} \cup Z_{v^*} = \{v^*\} \cup \Sigma(v^*)$. If $v^* \notin B$, then $|B \cap U_1| \ge |B| - 1 \ge 2$, contradicting Theorem~\ref{thm:base-structure}(2). If $v^* \in B$, any third vertex $w \in B \setminus \{x, v^*\}$ lies in $\Sigma(v^*)$, so any $f \in \cH(w)$ also contains $v^*$, giving $|B \cap f| \ge 2$, contradiction.

Now set $t := \tau((\cN_0 / U_1) \setminus v^*)$ (if $t \le 2$ the bound holds trivially since $|W| \ge (r - 1)(\Delta + 2) > 2r + \Delta$, as $(r - 1)(\Delta + 2) - (2r + \Delta) = (r - 2)\Delta - 2 \ge 2$ for $r \ge 6$ and $\Delta \ge 1$, so assume $t \ge 3$). Pick any $\Delta$-subset $A \subseteq \Sigma(v^*)$ (Theorem~\ref{thm:base-structure}(3)), put $\Sigma' := \Sigma(v^*) \setminus A$ ($|\Sigma'| = |\Sigma(v^*)| - \Delta \ge 1$), and form the proper $r$-ideal minor $\cR := (\cN \setminus v^*) / A$ on $V_{\cR} := V \setminus (\{v^*\} \sqcup A)$. As in Theorem~\ref{thm:base-structure}(3), $\min_{h \in E(\cR)} |h| = r$, so $\frac{1}{r}\bone_{V_{\cR}} \ge \sum_j \mu_j \bone_{C_j}$ for covers $C_j \in b(\cR)$ and $\mu_j > 0$ ($\sum \mu_j = 1$). Let $C$ denote a random cover drawn from $\{C_j\}$ according to $(\mu_j)$. Every $x \in V \setminus (\{v^*\} \sqcup \Sigma(v^*))$ lies on a surviving $r$-edge $\{d_0\} \sqcup f$ ($f \in \cH_{v^*}$), forcing $\Prb[x \in C] = \frac{1}{r}$ and $|C_j \cap (\{d_0\} \sqcup f)| = 1$ for all $j$.

Whenever $d_0 \in C_j$ (total probability $\frac{1}{r}$), exactness forces $C_j \subseteq \{d_0\} \sqcup \Sigma'$; since some $e^* \in E(\cN_0)$ avoids $v^*$, its trace $e^* \setminus A$ forces $C_j \cap \Sigma' \neq \emptyset$. Hence $\sum_{u \in \Sigma'} \Prb[u \in C, d_0 \in C] \ge \frac{1}{r}$, so $\sum_{u \in \Sigma'} \Prb[u \in C, d_0 \notin C] \le \frac{|\Sigma'| - 1}{r} = \frac{|\Sigma(v^*)| - \Delta - 1}{r}$. Adding $\Prb[x \in C, d_0 \notin C] = \frac{1}{r}$ over the $|W| - 1 - |\Sigma(v^*)|$ vertices of $W \setminus (\{v^*\} \sqcup \Sigma(v^*))$ and dividing by $\Prb[d_0 \notin C] = \frac{r - 1}{r}$ cancels $|\Sigma(v^*)|$ identically:
\[
\E\bigl[|C| \;\big|\; d_0 \notin C\bigr] \;\le\; \frac{|W| - \Delta - 2}{r - 1}.
\]
Similarly, summing $\Prb[u \in C \mid d_0 \notin C]$ over $U_1 \setminus A = (U_1 \setminus \Sigma(v^*)) \sqcup \Sigma'$ gives
\[
\sum_{u \in U_1 \setminus A} \Prb\bigl[u \in C \;\big|\; d_0 \notin C\bigr] \;\le\; \frac{|U_1| - \Delta - 1}{r - 1} \;\le\; 1 - \frac{\Delta + 1}{r - 1}.
\]
Every supported cover $C_j$ with $d_0 \notin C_j$ hits all of $\cH_{v^*}$, so $\bigcap_{f \in \cH_{v^*}} f = \emptyset$ forces $|C_j| \ge 2$. Moreover, any $C_j$ with $d_0 \notin C_j$ and $C_j \cap (U_1 \setminus A) = \emptyset$ covers $(\cN_0 / U_1) \setminus v^*$ and therefore has $|C_j| \ge t$. Setting $q := \Prb[|C| \ge t \mid d_0 \notin C] \ge 1 - \sum_{u \in U_1 \setminus A} \Prb[u \in C \mid d_0 \notin C] \ge \frac{\Delta + 1}{r - 1}$, we obtain
\[
\frac{|W| - \Delta - 2}{r - 1} \;\ge\; 2(1 - q) + t q \;=\; 2 + (t - 2)q \;\ge\; 2 + (t - 2)\frac{\Delta + 1}{r - 1},
\]
which rearranges to $(\Delta + 1)t \le |W| - 2r + \Delta + 2$.

(2) Plugging $\Delta = 1$ and $|W| = 3(r - 1)$ into~(1) gives $2t \le r \implies t \le \lfloor r/2 \rfloor$ and $\tau(\cN_0 / U_1) \le t + 1 \le \lfloor r/2 \rfloor + 1$. Now suppose $|U_1| = r - 1$ and $W = B_1 \sqcup \dots \sqcup B_{r-1}$ is a partition into covers $B_i \in b(\cN / d_0)$. Putting $\lambda_{B_i} = \frac{1}{r - 1}$ gives an exact-transversal packing, so $|B_i \cap U_1| = 1$ for all $i$ by Theorem~\ref{thm:base-structure}(2). By Lemma~\ref{lem:basic-mm}(4), each $B_i$ admits $h_i \in E(\cN)$ with $|h_i \setminus B_i| \le r - 2$. Because $B_1, \dots, B_{r-1} \in b(\cN / d_0)$ are pairwise disjoint, any $d_0$-edge $h$ hits each $B_j$ ($j \neq i$) plus $d_0$, giving $|h \setminus B_i| \ge r - 1$; hence $h_i \in E(\cN_0)$. Then $U_1 \subseteq h_i$ and $|U_1 \setminus B_i| = r - 2 \ge |h_i \setminus B_i|$ force $\emptyset \neq h_i \setminus U_1 \subseteq B_i \setminus U_1$. Because the $r - 1$ sets $B_i \setminus U_1$ are pairwise disjoint, deleting $v^*$ leaves at least $r - 2$ pairwise-disjoint edges of $(\cN_0 / U_1) \setminus v^*$, so $r - 2 \le t \le \lfloor r/2 \rfloor$, impossible for all $r \ge 6$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:boundary-r67}]
Assume for contradiction that such $\cN$ exists for some $r \in \{6, 7, 8, 9\}$, so $|W| = 3(r - 1)$, $|U_1| = r - 1$, and $|X| = 2(r - 1)$. In the exact-transversal packing $(\cB, \lambda)$ of Theorem~\ref{thm:base-structure}(1)--(2), we have $|B| \ge 3$ and $|B \cap U_1| \le 1$ with $\sum \lambda_B |B| = 3$ and $\sum \lambda_B |B \cap U_1| = 1$, so every $B \in \cB$ has $|B| = 3$ and $|B \cap U_1| = 1$. Hence $e_B := B \setminus U_1$ is a $2$-subset of $X$.

Form the loopless multigraph $H_{\cB} := (X, \{e_B : B \in \cB\})$ (one edge per block $B \in \cB$, allowing parallel edges with distinct $U_1$-elements) and set $x_B := (r - 1)\lambda_B > 0$; then $\sum_{B : v \in e_B} x_B = 1$ for every $v \in X$. By Balinski's theorem on the fractional perfect matching polytope of a loopless multigraph (any even cycle—including a $2$-cycle of parallel edges—or any component containing two odd cycles admits a $\pm\varepsilon$ perturbation preserving all degree sums), we can write $x = \sum_i \alpha_i x^{(i)}$ ($\alpha_i > 0$, $\sum_i \alpha_i = 1$), where each extreme point $x^{(i)} \in \{0, \frac{1}{2}, 1\}^{\cB}$ spans $X$ by $m_i \ge 0$ vertex-disjoint $K_2$-blocks ($x^{(i)}_B = 1$) and an even number $2k_i$ of vertex-disjoint simple odd cycles $C_1, \dots, C_{2k_i}$ ($x^{(i)}_B = \frac{1}{2}$).

By Lemma~\ref{lem:tau-MU1-bound}(2), no $(r - 1)$-partition of $W$ exists in $\cB$, and $\cN_0 / U_1$ admits a minimum transversal $T \subseteq X$ with $|T| \le \lfloor r/2 \rfloor + 1 \le 5$; put $I := X \setminus T$. For any extreme point $x^{(i)}$, let $X_i$ be the multiset of $2(r - 1)$ blocks taking two copies of each $K_2$-block and one copy of each odd-cycle block. Call a partition $X_i = \mathrm{RED} \sqcup \mathrm{BLUE}$ with $|\mathrm{RED}| = |\mathrm{BLUE}| = r - 1$ \emph{valid} if both integer vectors
\[
y^{(i)}_1 \;:=\; e_{d_0} + \sum_{B \in \mathrm{RED}} \bone_B, \qquad
y^{(i)}_2 \;:=\; e_{d_0} + \sum_{B \in \mathrm{BLUE}} \bone_B
\]
have nonempty zero sets $Z_a := \{v \in V : y^{(i)}_a(v) = 0\} \neq \emptyset$ ($a \in \{1, 2\}$) and satisfy $y^{(i)}_a(h) \ge r$ for every $h \in E(\cN_0)$. Whenever a partition is valid, every $d_0$-edge $h$ satisfies $y^{(i)}_a(h) = 1 + \sum_{B} |h \cap B| \ge 1 + (r - 1) = r$, so $y^{(i)}_a|_{V \setminus Z_a}$ is an $r$-cover of the strictly proper $r$-ideal minor $\cN / Z_a$, yielding $(z^*)^T y^{(i)}_a \ge r$ and $(z^*)^T(y^{(i)}_1 + y^{(i)}_2) \ge 2r$. Since $y^{(i)}_1 + y^{(i)}_2 = 2 e_{d_0} + 2\sum_{B \in \cB} x^{(i)}_B \bone_B$, averaging over $\alpha_i$ gives
\[
\sum_i \alpha_i \bigl(y^{(i)}_1 + y^{(i)}_2\bigr) \;=\; 2 e_{d_0} + 2\sum_{B \in \cB} (r - 1)\lambda_B \bone_B \;=\; 2\bone_V.
\]
Thus, if every extreme point $x^{(i)}$ admits a valid partition, then $2r \le 2 z^*(V) = 2r - 2\delta < 2r$, a contradiction.

For every extreme point $x^{(i)}$, place one copy of each $K_2$-block in $\mathrm{RED}$ and one in $\mathrm{BLUE}$. On any odd cycle $C$ of length $2\ell + 1$, alternatingly color its blocks either \emph{BLUE-heavy at $v \in V(C)$} ($\ell + 1$ BLUE, $\ell$ RED, making $v$ the unique RED zero on $V(C)$) or \emph{RED-heavy at $v \in V(C)$} ($\ell + 1$ RED, $\ell$ BLUE, making $v$ the unique BLUE zero on $V(C)$). Choosing $k_i$ cycles BLUE-heavy and $k_i$ RED-heavy always gives $|\mathrm{RED}| = |\mathrm{BLUE}| = r - 1$ and $y^{(i)}_1(U_1) = y^{(i)}_2(U_1) = r - 1$:
\begin{itemize}[leftmargin=*,nosep]
\item \emph{$k_i = 0$:} Put $\mathrm{RED} = \mathrm{BLUE} = \{B_1, \dots, B_{r-1}\}$. Because no $(r - 1)$-partition of $W$ exists, some $u_0 \in U_1$ avoids all $B_j$ (since their $X$-parts partition $X$, covering every vertex of $U_1$ would give an $(r - 1)$-partition of $W$), so $Z_1 = Z_2 \ni u_0$ is nonempty; every $v \in X$ has $y^{(i)}_a(v) = 1$, so every $h \in E(\cN_0)$ ($|h \setminus U_1| \ge 2$) satisfies $y^{(i)}_a(h) \ge (r - 1) + 2 > r$. Thus the partition is valid.
\item \emph{$k_i = 1$ (cycles $C_1, C_2$):} Pick any $v_1 \in V(C_1)$ (BLUE-heavy) and $v_2 \in V(C_2)$ (RED-heavy). Then $y^{(i)}_1$ has only the single zero $v_1$ on $X$, so every $h \in E(\cN_0)$ ($|h \setminus U_1| \ge 2$) satisfies $y^{(i)}_1(h) \ge (r - 1) + 1 = r$ (and symmetrically for $y^{(i)}_2$). Thus the partition is valid.
\end{itemize}
Because $2(r - 1) \le 16 < 18 = 6 \cdot 3$, we have $k_i \le 2$ (and at $r = 6$, $2(r - 1) = 10 < 12$ already forces $k_i \le 1$, ruling out $r = 6$). Hence for $r \in \{7, 8, 9\}$, some extreme point $x^{(i)}$ must have $k_i = 2$ (four disjoint odd cycles $C_1, C_2, C_3, C_4$, $V_{\mathrm{cyc}} := \bigsqcup_{j=1}^4 V(C_j)$ of size $\ge 12$) and admit no valid partition. If $I$ met all four cycles at $v_j \in V(C_j) \cap I$, making $C_1, C_2$ BLUE-heavy at $v_1, v_2$ and $C_3, C_4$ RED-heavy at $v_3, v_4$ would put all $X$-zeros inside $I$, so every $h \in E(\cN_0)$ (hitting $T = X \setminus I$) would satisfy $y^{(i)}_a(h) \ge (r - 1) + 1 = r$, giving a valid partition. Thus, without loss of generality, $V(C_1) \subseteq T$.

Since $|V(C_1)| \ge 3$ and $|T| \le 5$, we have $|T \setminus V(C_1)| \le 2 < 3 \le |V(C_j)|$ for $j \in \{2, 3, 4\}$, so $I$ meets each of $C_2, C_3, C_4$, and $I_C := V_{\mathrm{cyc}} \setminus T$ satisfies $|I_C| \ge 12 - 5 = 7$. If some $x \in V(C_1)$ and $w \in I_C$ (say $w \in V(C_b)$, $\{c, d\} = \{2, 3, 4\} \setminus \{b\}$) satisfied $U_1 \sqcup \{x, w\} \notin E(\cN_0)$, then picking $v_c \in V(C_c) \cap I$, $v_d \in V(C_d) \cap I$ and making $C_1, C_b$ BLUE-heavy at $x, w$ and $C_c, C_d$ RED-heavy at $v_c, v_d$ would give a valid partition (as no $h \in E(\cN_0)$ has $h \setminus U_1 \subseteq \{x, w\}$). Therefore $h_{x, w} := U_1 \sqcup \{x, w\} \in E(\cN_0)$ for \emph{every} $x \in V(C_1)$ and \emph{every} $w \in I_C$.

Now fix any $f \in E(\cH)$. Exact transversality $|B \cap f| = 1$ on every block $B$ of $C_1$ implies that $f \cap V(C_1)$ is an independent set of the odd cycle $C_1$, leaving $|V(C_1) \setminus f| \ge 2$. Pick distinct $x_a, x_b \in V(C_1) \setminus f$ and any $u \in \Sigma(x_b) \subseteq U_1$ (Theorem~\ref{thm:base-structure}(3)); then $u \notin f$ (since $x_b \notin f$ and $\cH(u) \subseteq \cH(x_b)$). In the proper $r$-ideal minor $\cR := (\cN \setminus x_b) / u$ ($\min_{g \in E(\cR)} |g| = r$), both $\{d_0\} \sqcup f$ and the $|I_C| \ge 7$ sunflower $r$-edges $g_w := h_{x_a, w} \setminus \{u\} = S_0 \sqcup \{w\}$ ($w \in I_C$, where $S_0 := (U_1 \setminus \{u\}) \sqcup \{x_a\}$) survive as minimal $r$-edges (note $x_b \notin I_C$ since $x_b \in T$). In a $\frac{1}{r}$-packing of $\bone_{V(\cR)}$ on $\cR$, picking $w_1 \in I_C$ and a supported cover $D_t \ni w_1$ forces $D_t \cap S_0 = \emptyset$ (exactness on $g_{w_1}$), which forces $I_C \subseteq D_t$ (hitting $g_w$ for all $w \in I_C$), yielding $|f \cap I_C| \le |(\{d_0\} \sqcup f) \cap D_t| = 1$.

Consequently, for every $u \in U_1$, choosing any $f_u \in \cH(u)$ gives $|N_{\cG}(u) \cap I_C| \le |f_u \cap I_C| \le 1$. Double-counting incidences between $U_1$ and $I_C$ gives
\[
14 \;\le\; 2|I_C| \;\le\; \sum_{w \in I_C} |\Sigma(w)| \;=\; \sum_{u \in U_1} |N_{\cG}(u) \cap I_C| \;\le\; |U_1| \;=\; r - 1 \;\le\; 8,
\]
a contradiction. Finally, by Theorem~\ref{thm:base-structure}(3)--(4), every common-apex clutter at $r = 6$ has $(\Delta, n, |U_1|) = (1, 16, 5)$ and every example at $r = 7$ has $(\Delta, n, |U_1|) = (1, 19, 6)$, so both ranks are completely excluded.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:allr-tools}]
(1) Put $U_{\mathrm{rem}} := U_1 \setminus \{u_1, u_2\}$ ($|U_{\mathrm{rem}}| = s - 2$) and $I := \{u_1\} \sqcup U_{\mathrm{rem}}$ ($|I| = s - 1$). Suppose either $f^* \in \cE_r(u_1) \cap \cE_r(u_2)$ or $u_2 \in F_{j_0}$ for some $j_0 \in U_{\mathrm{rem}}$ and $F_{j_0} \in \cE_r(j_0)$ avoiding $v$ (by $u_1 \leftrightarrow u_2$ symmetry, this covers $u_1 \in F_j$ too). Pick $F_{u_1} \in \cE_r(u_1)$ ($F_{u_1} := f^*$ in the first case) and, for each $j \in U_{\mathrm{rem}}$, pick $F_j \in \cE_r(j)$ avoiding $v$ (such $F_j$ exists because $j \notin \Sigma(v)$, using the given $F_{j_0}$ in the second case); note $v \notin F_j \implies u_1 \notin F_j$. Set $E_i := F_i \setminus \{u_1\}$ ($i \in I$).

On the proper $r$-ideal minor $H := \cN / u_1$, the vector $y := \bone_{V \setminus \{u_1\}} + e_v$ is an $r$-cover: edges of size $\ge r + 1$ lose at most $u_1$ and retain $\ge r$; $r$-edges avoiding $u_1$ retain $r$; and $r$-edges containing $u_1$ also contain $v \in N_{\cG}(u_1)$, giving $y(h \setminus \{u_1\}) = (r - 2) + 2 = r$. In particular, $y(E_i) = r$ for all $i \in I$. Define the nonnegative integer cost $c'(x) := |\{i \in I : x \in E_i\}| - \bone_{x = d_0}$ on $V(H)$. Then $c'(d_0) = s - 2 \ge 0$, and $c'(x) \ge 1$ for every $x \in V(H) \setminus \{d_0\}$ (since $u_2 \in E_{u_1} \cup E_{j_0}$, $j \in E_j$ for $j \in U_{\mathrm{rem}}$, and every $x \in X$ has $|\Sigma(x)| \ge 2 \implies \Sigma(x) \cap I \neq \emptyset$). Hence every cover $T \in b(H)$ satisfies $c'(T) \ge s - 1$: if $d_0 \notin T$, then $T$ hits all $s - 1$ edges $E_i$; if $d_0 \in T$, then $T$ hits some $e \in E(\cN_0)$ at a vertex $x \in V(H) \setminus \{d_0\}$, giving $c'(T) \ge (s - 2) + 1 = s - 1$. Yet
\[
c' \cdot y \;=\; \sum_{i \in I} y(E_i) - y(d_0) \;=\; r(s - 1) - 1 \;<\; r(s - 1) \;\le\; r\,\tau^{(c')}(H),
\]
contradicting $r$-idealness of $H$.

(2) By~(1), $k(u_1) = k(u_2) = 1$, $y(F_\ell \setminus \{u_1\}) = r$ for all $\ell \in \{u_1\} \sqcup U_{\mathrm{rem}}$, and $y(F_{u_2} \setminus \{u_1\}) = r + 1$ (since $v \in F_{u_2}$ and $u_1 \notin F_{u_2}$). Thus
\[
c \cdot y \;=\; \sum_{\ell \in U_1} y(F_\ell \setminus \{u_1\}) + |U_1 \setminus \{u_1\}| \;=\; (s - 1)r + (r + 1) + (s - 1) \;=\; s r + s.
\]
For every $\ell \in \{u_1\} \sqcup U_{\mathrm{rem}}$, $y(F_\ell \setminus \{u_1\}) = r$ forces $|T \cap (F_\ell \setminus \{u_1\})| = 1$ for every $T \in \supp(\mu)$ and $r\Prb_\mu[x \in T] = y(x)$ for every $x \in F_\ell \setminus \{u_1\}$; in particular $r\Prb_\mu[d_0 \in T] = 1$. Any $T \in \supp(\mu)$ containing $d_0$ cannot contain any $j \in U_{\mathrm{rem}}$ (since $d_0, j \in F_j$) or any $w \in X$ (since $\Sigma(w) \cap (\{u_1\} \sqcup U_{\mathrm{rem}}) \neq \emptyset$ puts $w$ on some $F_i \ni d_0$); since $\cN_0 \neq \emptyset$ forbids $T = \{d_0\}$, we must have $T = \{d_0, u_2\} = T_0$, with weight $r\mu(T_0) = 1$ and cost $c(T_0) = s + 1 + 1 = s + 2$. Every $T \in \supp(\mu) \setminus \{T_0\}$ hits all $s$ projected edges $F_\ell \setminus \{u_1\}$, so $c(T) \ge s$, with $c(T) = s$ forcing $T \cap (U_1 \setminus \{u_1\}) = \emptyset$ (hence $T \subseteq X$ and $T$ covers $\cN_0 / U_1$) and $|T \cap F_\ell| = 1$ for all $\ell \in U_1$. All other $T \neq T_0$ have $c(T) \ge s + 1$. Summing gives
\[
s r + s \;=\; c \cdot y \;\ge\; (s + 2)\cdot 1 + s\,q_s + (s + 1)(r - 1 - q_s) \;=\; (s + 1)r + 1 - q_s,
\]
whence $q_s \ge r - s + 1 \ge 2$.

(3) When $r$ is even ($s = r - 1$ is odd) and $|\cE_r(u)| = 1$ for all $u \in U_1$, we have $k(x) = |\Sigma(x)|$ for all $x \in X$; a cover $T \subseteq X$ with $\sum_{x \in T} |\Sigma(x)| = r - 1$ cannot exist if every $|\Sigma(x)|$ is even. At $n = \binom{r - 1}{2} + r$, we have $|W| = \frac{r(r - 1)}{2}$, so~\eqref{eq:rank-floor} gives $\frac{r(r - 1)}{2} = |W| \le \frac{r + \Delta - 1}{\Delta + 1}|U_1| \le \frac{r}{2}|U_1|$, forcing $\Delta = 1$, $|U_1| = r - 1$, and $|X| = \binom{r - 1}{2}$; equality in $2|X| \le \sum_{x \in X} |\Sigma(x)| = \sum_{u \in U_1} |N_{\cG}(u)| \le (r - 1)(r - 2)$ then forces $|\Sigma(x)| = 2$ for all $x \in X$ and $|N_{\cG}(u)| = r - 2$ (hence $|\cE_r(u)| = 1$) for all $u \in U_1$.

(4) Since $T \cap \bigcup_{B \in \cB_0} B = \emptyset$, every $i \in T$ obeys $\sum_{S \ni i} p_S = 1$. Suppose $\sum_{|S| \ge 2} p_S \le 1$ and set $q_0 := 1 - \sum_{|S| \ge 2} p_S \ge 0$. Then $p_{\{i\}} = q_0 + \sum_{S \not\ni i, |S| \ge 2} p_S$ for each $i \in T$, and
\[
p_\emptyset \;=\; s - \sum_{S \neq \emptyset} p_S \;=\; (s - t) q_0 + \sum_{|S| \ge 2} (s - 1 - t + |S|) p_S \;\ge\; s - t \;\ge\; 2 \;>\; 0.
\]
Write $\cF_S := \{B \in \cB_1 : B \cap T = S\}$. Define a random multiset of $r - 1$ blocks from $\cB$ by taking $s$ blocks from $\cB_1$ (sampling proportionally to $(r - 1)\lambda_B$ inside each class $\cF_S$, omitting zero-probability events):
\begin{itemize}[leftmargin=*,nosep]
\item with probability $q_0$: one block from each $\cF_{\{i\}}$ ($i \in T$) plus $s - t$ copies of a single block $B_\emptyset \in \cF_\emptyset$;
\item for each $S \subseteq T$ ($|S| \ge 2$), with probability $p_S$: one block from $\cF_S$, one block from each $\cF_{\{i\}}$ ($i \in T \setminus S$), plus $s - 1 - t + |S|$ copies of a single block $B_\emptyset \in \cF_\emptyset$;
\end{itemize}
and, if $s < r - 1$, independently adding $r - 1 - s$ copies of a single block $B_0 \in \cB_0$ (sampled proportionally to $(r - 1)\lambda_{B_0}$). Every block $B \in \cB$ has exact expected multiplicity $(r - 1)\lambda_B$, so $y_\omega := e_{d_0} + \sum_{j=1}^{r-1} \bone_{B_j}$ satisfies $\E_\omega[y_\omega] = \bone_V$. On every outcome $\omega$: every $d_0$-edge gets $1 + (r - 1) = r$; every $h \in E(\cN_0)$ gets $y_\omega(U_1) = s$, at least $1$ on $h \setminus U_1$ from the $\cB_1$-blocks (which cover $T$), and at least $r - 1 - s$ on $h \setminus U_1$ from the $r - 1 - s$ copies of $B_0 \in \cB_0$ (as $B_0 \cap U_1 = \emptyset$), totaling $\ge r$. Because at most $t + 1 \le s - 1 < |U_1|$ distinct $\cB_1$-blocks are drawn (and $B_0 \cap U_1 = \emptyset$), the zero set $Z_\omega := \{v \in V : y_\omega(v) = 0\}$ meets $U_1$ and is nonempty. Proper-minor $r$-idealness of $\cN / Z_\omega$ gives $(z^*)^T y_\omega \ge r$ for every $\omega$, whence $r \le \E_\omega[(z^*)^T y_\omega] = z^*(V) = r - \delta < r$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:r8-exclusion}]
(1) Fix $r \ge 8$ and suppose $|U_1| = 6 < r - 1$. By Theorem~\ref{thm:base-structure}(4), $(\Delta + 1)(\Delta + 2) \le 6$ forces $\Delta = 1$, and~\eqref{eq:block-cap} gives $3 \le |B| \le \lfloor (6 + |B \cap U_1|)/2 \rfloor = 3$, so $|B| = 3$ for every $B \in \cB$. Hence $|W| = 3(r - 1)$, $|X| = 3r - 9$, $\mathrm{wt}(\cB_1) = 6$, and $\mathrm{wt}(\cB_0) = r - 7 \ge 1$. Moreover, every $B \in \cB_1$ obeys $\sum_{x \in B \setminus U_1} |\Sigma(x)| \le 5$ and every $B_0 \in \cB_0$ obeys $\sum_{x \in B_0} |\Sigma(x)| \le 6$, forcing $|\Sigma(x)| \in \{2, 3\}$ for all $x \in X$ and $|V_2| \ge 3r - 15 \ge 9 > 0$. Setting $\mathrm{def}(u) := (r - 2) - |N_{\cG}(u)| \ge 0$ for $u \in U_1$ and $n_3 := |\{x \in X : |\Sigma(x)| = 3\}|$, counting edges of $\cG$ gives $2(3r - 9) + n_3 = 6(r - 2) - \sum_{w \in U_1} \mathrm{def}(w)$, so $n_3 = 6 - \sum_{w \in U_1} \mathrm{def}(w)$.

We claim $\cE_r(u) \cap \cE_r(w) = \emptyset$ for all distinct $u, w \in U_1$. If some $f^* \in \cE_r(u) \cap \cE_r(w)$ existed, then $\{d_0, u, w\} \sqcup (N_{\cG}(u) \cup N_{\cG}(w)) \subseteq f^*$ ($|f^*| = r$) would give $|N_{\cG}(u) \cap N_{\cG}(w)| \ge (r - 2 - \mathrm{def}(u)) + (r - 2 - \mathrm{def}(w)) - (r - 3) = r - 1 - \mathrm{def}(u) - \mathrm{def}(w)$, leaving at least $(r - 1 - \mathrm{def}(u) - \mathrm{def}(w)) - n_3 \ge r - 7 \ge 1$ vertices $v \in V_2$ with $\Sigma(v) = \{u, w\}$, contradicting Lemma~\ref{lem:allr-tools}(1).

Now pick any $v \in V_2$ ($\Sigma(v) = \{u_1, u_2\}$) and indexed $r$-edges $(F_\ell \in \cE_r(\ell))_{\ell \in U_1}$ avoiding $v$ for $\ell \in U_1 \setminus \{u_1, u_2\}$. By pairwise star disjointness, $k(u) = 1$ for all $u \in U_1$. By exact transversality $|B \cap (F_\ell \setminus \{d_0\})| = 1$, every $B \in \cB$ obeys $\sum_{x \in B} k(x) = 6$: every $B_0 \in \cB_0$ ($|B_0| = 3$, $k \ge 2$) forces $k \equiv 2$ on $B_0$, and every $B \in \cB_1$ with $B \setminus U_1 = \{x, y\}$ satisfies $\{k(x), k(y)\} = \{3, 2\}$. Thus $X$ partitions into $X_3 := \{x \in X : k(x) = 3\}$ and $X_2 := \{x \in X : k(x) = 2\}$ with $\bigcup_{B \in \cB_0} B \subseteq X_2$ and $v \in X_2$. Counting $\sum_{x \in X} k(x) = 6(r - 2) = 2|X| + |X_3| = 6r - 18 + |X_3|$ determines $|X_3| = 6$ and $|X_2| = 3r - 15$.

Apply Lemma~\ref{lem:allr-tools}(2) at $s = 6$: $T_0 = \{d_0, u_2\}$ has weight $1$ (exhausting $y(u_2) = 1$), $q_6 \ge r - 5$, and every $T \in \supp(\mu) \setminus \{T_0\}$ (total weight $r - 1$) lies in $(U_1 \setminus \{u_1, u_2\}) \sqcup X_3 \sqcup X_2$. Write $a(T) := |T \cap (U_1 \setminus \{u_1, u_2\})|$, $b_3(T) := |T \cap X_3|$, $b_2(T) := |T \cap X_2|$; then $k(T) = a(T) + 3 b_3(T) + 2 b_2(T) \ge 6$. Summing over $T \neq T_0$ (using $y(U_1 \setminus \{u_1, u_2\}) = 4$, $y(X_3) = 6$, and $y(X_2) = 3r - 14$, since $v \in X_2$ has $y_v = 2$) holds with equality:
\[
6(r - 1) \;\le\; \sum_{T \neq T_0} r\mu(T)\,k(T) \;\le\; 1\cdot 4 + 3\cdot 6 + 2(3r - 14) \;=\; 6(r - 1).
\]
Hence $a(T) + 3 b_3(T) + 2 b_2(T) = 6$ for every $T \neq T_0$, and equality in the packing forces every coordinate of $X_3$ to be saturated, giving $\sum_{T \neq T_0} r\mu(T)\,b_3(T) = y(X_3) = 6$. If $a(T) = 0$ (mass $q_6 \ge r - 5$), then $b_3(T) \in \{0, 2\}$; yet $b_3(T) = 2$ would make $T \subseteq X_3$ a $2$-element transversal of $\cN_0 / U_1$ disjoint from $\bigcup_{B \in \cB_0} B \subseteq X_2$, contradicting Lemma~\ref{lem:allr-tools}(4) (with $s = 6, t = 2 \le 4$), so $b_3(T) = 0$. If $a(T) \ge 1$ (mass $(r - 1) - q_6 \le 4$), then $3 b_3(T) \le 6 - a(T) \le 5$ forces $b_3(T) \le 1$. Summing gives $6 = y(X_3) \le (r - 1) - q_6 \le 4$, a contradiction. By Theorem~\ref{thm:base-structure}(4), any common-apex example at $r \ge 8$ has $|U_1| = r - 1 \ge 7$ or $|U_1| \ge 6$, hence $|U_1| \ge 7$.

(2) Now take $r = 8$ and $|U_1| = 7$. By Theorem~\ref{thm:base-structure}(3)--(4) and Theorem~\ref{thm:boundary-r67} (which rules out $n = 22$), we have $\Delta = 1$, $n \in \{23, \dots, 29\}$ ($|X| = n - 8 \ge 15$), $|B \cap U_1| = 1$ for all $B \in \cB$ (so $\cB_0 = \emptyset$), and $|B \setminus U_1| \in \{2, 3\}$. Since $\sum_{x \in X} |\Sigma(x)| = \sum_{u \in U_1} |N_{\cG}(u)| \le 7 \cdot 6 = 42$ and $|\Sigma(x)| \ge 2$ on $X$, we get $|V_2| \ge 3|X| - 42 = 3n - 66 \ge 3 > 0$.

Apply Lemma~\ref{lem:allr-tools}(2) at $s = 7$ to obtain a transversal $T \subseteq X$ of $\cN_0 / U_1$ with $|T \cap F_\ell| = 1$ for all $\ell \in U_1$ and $\sum_{x \in T} k(x) = 7$. By Lemma~\ref{lem:allr-tools}(4) (with $s = 7, \cB_0 = \emptyset$), $|T| \ge 3$; since $k(x) \ge 2$ on $X$, $2|T| \le 7$ forces $|T| = 3$. Writing $T = \{t_1, t_2, t_3\}$ with $k(t_1) \ge k(t_2) \ge k(t_3) \ge 2$, the unique partition of $7$ is $(k(t_1), k(t_2), k(t_3)) = (3, 2, 2)$. Put $A(t_i) := \{\ell \in U_1 : t_i \in F_\ell\}$; exactness gives $U_1 = A(t_1) \sqcup A(t_2) \sqcup A(t_3)$ with $|A(t_1)| = 3$ and $|A(t_2)| = |A(t_3)| = 2$. For $i \in \{2, 3\}$, $2 \le |\Sigma(t_i)| \le |A(t_i)| = 2$ forces $\Sigma(t_i) = A(t_i)$ and $t_i \in V_2$.

We claim that no block $B = \{u\} \sqcup S \in \cB$ ($u \in U_1$, $S \subseteq X$) can contain $\{t_1, t_2\}$. Indeed, exact transversality $|B \cap (F_\ell \setminus \{d_0\})| = 1$ gives $\sum_{x \in S} k(x) = 7 - k(u)$ and forces $u \notin F_\ell$ for every $\ell \in A(t_1) \sqcup A(t_2)$ (already hit by $\{t_1, t_2\}$), so $\{\ell \in U_1 : u \in F_\ell\} \subseteq A(t_3)$ and $1 \le k(u) \le 2$. If $k(u) = 1$, then $\sum_{x \in S \setminus \{t_1, t_2\}} k(x) = 6 - 5 = 1$, impossible because $k(x) \ge 2$ on $X$. Thus $k(u) = 2$ and $\{\ell \in U_1 : u \in F_\ell\} = A(t_3) = \{u, \ell^*\}$ ($\ell^* \neq u$), so $F_{\ell^*} \in \cE_8(u) \cap \cE_8(\ell^*)$, directly contradicting Lemma~\ref{lem:allr-tools}(1) applied at $t_3 \in V_2$ (with $\Sigma(t_3) = \{u, \ell^*\}$).

Symmetrically, no block $B \in \cB$ contains $\{t_1, t_3\}$. Therefore $p_{\{t_1, t_2, t_3\}} = p_{\{t_1, t_2\}} = p_{\{t_1, t_3\}} = 0$, leaving $\sum_{S \subseteq T, |S| \ge 2} p_S = p_{\{t_2, t_3\}} \le 1$, directly contradicting Lemma~\ref{lem:allr-tools}(4) (with $s = 7, t = 3 \le 5$).
\end{proof}

\section{Proofs for Lehman-Minor Exclusions}
\label{app:lehman-ext}

This appendix collects the complete proofs of Lemma~\ref{lem:sharp-displacement}, Theorem~\ref{thm:sharp-pure}, Lemma~\ref{lem:protected-del}, Theorem~\ref{thm:sharp-dc}, and Theorem~\ref{thm:larger-order} from Section~\ref{sec:lehman-ext}.

\begin{proof}[Proof of Lemma~\ref{lem:sharp-displacement}]
(1) Form the proper $r$-ideal minor $\cN_u := (\cN \setminus (D \setminus \{u\})) / C$ on $\{u\} \sqcup W$, and assign capacity $r - h \ge 1$ at $u$ and $1$ on every site of $W$. Every edge of $\cM$ has size $\ge r + 1 > r$, and every $u$-private edge has ordinary trace of size $\ge h$ and thus receives at least $(r - h) + h = r$, with equality on every shortest trace of size $h$. In an $r$-ideal packing of these capacities on $\cN_u$, every shortest $u$-private edge is tight, forcing $r\Prb[u \in B_t] = r - h \ge 1 > 0$ and excluding its trace whenever $u$ is selected. Letting $U$ be the union of all shortest $u$-private traces and $W_0 := W \setminus U$, every draw selecting $u$ avoids $U$ and still covers $\cM$, so $W_0$ contains a cover of $\cM$.

Now fix any $j \in W_0$ and contract $j$ as well in $\cN_u$ (leaving capacities $r - h$ at $u$ and $1$ on $W \setminus \{j\}$). Every shortest $u$-private trace avoids $j$ and keeps capacity $r$; every longer $u$-private trace loses at most $j$ and retains size $\ge h$, hence capacity $\ge r$; every $\cM$-edge loses at most $j$ and retains $\ge r$ sites. Because the total capacity on $W \setminus \{j\}$ is $m - 1 = r s$ and every cover of $\cM$ has size $\ge s$, every supported draw must select an exact minimum cover $B_i$ of $\cM$ and saturate every coordinate of $W \setminus \{j\}$. Writing $\lambda_i$ for $r$ times the probability of $B_i$, we have $B^T \lambda = \bone - e_j$ and $\sum_i \lambda_i = r$. Multiplying on the left by $A$ and using $A B^T = J + d I$ gives $r\bone + d\lambda = A(\bone - e_j) = (r + 1)\bone - A e_j$, so
\begin{equation}
\label{eq:one-hole-law}
\lambda_i \;=\; \frac{1 - \bone_{j \in A_i}}{d} \qquad (i = 1, \dots, m).
\end{equation}
Notice that the derivation of~\eqref{eq:one-hole-law} uses only that the capacity vector is feasible on a proper $r$-ideal minor containing $\cM / j$ and restricts to $\bone_{W \setminus \{j\}}$ on $W \setminus \{j\}$; hence~\eqref{eq:one-hole-law} holds identically in any multi-root contraction with unit ordinary capacities on $W \setminus \{j\}$. On the event $\{u \in B_t\}$ (which has positive probability) in the packing on $\cN_u / j$, some supported cover $B_{i_1}$ lies inside $W_0 \setminus \{j\}$. Repeating with a hole $j' \in B_{i_1} \subseteq W_0$ produces a second distinct cover $B_{i_2} \subseteq W_0 \setminus \{j'\}$. Because $s \ge 2$ and every off-diagonal intersection $|A_i \cap B_k|$ equals $1 < s$, no single edge $A_i$ can contain both $B_{i_1}$ and $B_{i_2}$. Therefore, for \emph{every} index $i \in \{1, \dots, m\}$, there exists a hole $j \in W_0 \setminus A_i$ for which $B_i$ occurs with positive weight $\lambda_i = 1/d$. On any supported draw using $B_i$, every shortest $u$-private trace $P'$ is tight simultaneously, forcing $|B_i \cap P'| = 1 - \bone_{u \text{ in draw}} \in \{0, 1\}$. Thus $B\bone_{P'} = B\bone_{P}$ row by row; nonsingularity of $B$ yields $P' = P$. Whenever $|B_i \cap P| = 1$, $u$ is absent on that draw, so $B_i$ hits every $u$-private ordinary trace (including larger edges).

(2) By~(1), $B\bone_P = \bone - \bone_{I_u}$. Multiplying on the left by $A^T$ and using $A^T B = J + d I$ and $A^T \bone = (r + 1)\bone$ gives
\[
h\bone + d\bone_P \;=\; A^T B \bone_P \;=\; (r + 1)\bone - A^T \bone_{I_u} \;\Longrightarrow\; A^T \bone_{I_u} \;=\; (r + 1 - h)\bone - d\bone_P.
\]
If $h > 0$, evaluating at any $x \in P$ gives $0 \le (A^T \bone_{I_u})_x = r + 1 - h - d$, so $h \le r + 1 - d$.

(3) Let $S$ be any $u$-private ordinary trace of size $h + k$ ($k \ge 0$), and set $v := B(\bone_S - \bone_P)$. By~(1), every $B_i$ with $|B_i \cap P| = 1$ satisfies $|B_i \cap S| \ge 1$, while every $B_i$ with $|B_i \cap P| = 0$ satisfies $|B_i \cap S| \ge 0$; thus $v$ is a nonnegative integer vector. Multiplying by $A^T$ gives
\[
A^T v \;=\; (J + d I)(\bone_S - \bone_P) \;=\; k\bone + d(\bone_S - \bone_P).
\]
At any vertex $x \in P \setminus S$, the right-hand side is $k - d$, while $(A^T v)_x \ge 0$. Hence $k < d$ forces $P \setminus S = \emptyset$, i.e., $P \subseteq S$. If $d > |C|$, every $u$-private minimum $r$-edge has ordinary trace of size $\le r - 1 \le h + |C| < h + d$ and therefore contains $P$. If $|C| \le r - 2$, then $h \ge r - 1 - |C| \ge 1$, so~(2) gives $r - 1 - |C| \le h \le r + 1 - (s - 1) = r + 2 - s$, whence $s \le |C| + 3$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sharp-pure}]
Because $C = \emptyset$ and $D$ is an inclusion-minimal transversal of $\cN_r$, every root $u \in D$ is active and has shortest private ordinary trace $P_u$ of size $h = r - 1 > 0$.

(1) By Lemma~\ref{lem:sharp-displacement}(2) at $h = r - 1$, $r - 1 \le r + 1 - d$, so $d \le 2$ and $s = d + 1 \le 3$.

(2) Suppose $D = \{a, b\}$, with unique private minimum residuals $P := P_a$ and $Q := P_b$ (each of size $r - 1$). For each $x \in W$, let $J(x)$ be the family of joint minimum $r$-edges (containing both $a$ and $b$) that contain $x$, and put $L := W \setminus (P \cap Q)$. Partition $L$ into three types according as $x \in P \setminus Q$, $x \in Q \setminus P$, or $x \notin P \cup Q$. Within each type, distinct sites $x, y$ must have $J(x) \neq J(y)$ by the no-twins property (Lemma~\ref{lem:basic-mm}(3)). Moreover, $|W| \ge 2r + 1 > 2r - 2 \ge |P \cup Q|$, so sites outside $P \cup Q$ exist, and each has $J(x) \neq \emptyset$ by Lemma~\ref{lem:basic-mm}(1).

Choose $k \in L$ minimizing $|J(k)|$ and set $K := \{x \in L : J(x) = J(k)\}$. Pick a root (say $a$) whose private residual $P$ avoids $k$. In the proper $r$-ideal deletion $\cN \setminus k$ with unit capacities, the private edge $\{a\} \cup P$ survives tightly, so some supported draw selects $a$ (probability $1/r$). That draw avoids all of $P$ (hence avoids $P \cap Q$), and every selected vertex $x \in W \setminus \{k\}$ satisfies $J(x) \subseteq J(k)$ (any joint edge avoiding $k$ survives tightly and already contains $a$), so $x \in K$ by minimality of $|J(k)|$. Adjoining $k$ to the core sites of this draw yields a cover of $\cM$ contained in $K \setminus P$. Since $K$ has at most one vertex of each of the three types and avoids $P$, this cover has size at most $2$, forcing $s = 2$ (ruling out $s = 3$) and forcing $K$ to contain a site $j \notin P \cup Q$ (so $J(j) \neq \emptyset$).

Repeating the same deletion argument at $j \notin P \cup Q$—where both private edges $\{a\} \cup P$ and $\{b\} \cup Q$ survive—produces two \emph{distinct} $2$-element covers of $\cM$ inside $K$: a supported cover containing $a$ yields $B_i := \{j, q_K\}$ ($q_K \in K \cap (Q \setminus P)$), and a supported cover containing $b$ yields $B_\ell := \{j, p_K\}$ ($p_K \in K \cap (P \setminus Q)$). Since $j \in B_i \subseteq A_i$ by~\eqref{eq:sharp-identities} and $|A_i \cap B_\ell| = 1$, we have $B_\ell \setminus A_i = \{p_K\}$; set $k' := p_K \in P \setminus Q$. Form the proper contraction $\cN / k'$ with unit capacities on $W \setminus \{k'\}$, capacity $2$ on $a$ (the unique root whose private residual contains $k'$), and capacity $1$ on $b$. Every private minimum $r$-edge losing $k'$ recovers its unit from the doubled root $a$, every joint minimum $r$-edge losing $k'$ retains capacity $r$ (total root weight $3$ plus $r - 3$ remaining core sites), and every larger edge retains at least $r$ units. By~\eqref{eq:one-hole-law}, since $k' \notin A_i$, the cover $B_i$ occurs with positive probability. Take any joint edge $f \in J(j)$: because $K \subseteq \{x : J(x) = J(j)\}$, we have $K \subseteq f$, so $f \setminus \{k'\}$ is tight of capacity $r$ yet contains both vertices of $B_i$ (as $B_i \subseteq K \setminus \{k'\}$), contradicting exact tightness on $f \setminus \{k'\}$.

(3) Assume $s = 3$, so $d = 2$ and $|W| = 3r + 1$. For any minimum $r$-edge $f \in \cN_r$, set $S := f \cap D$, $h_f := |S| \ge 1$, $R := f \cap W$, and $U := \bigcup_{u \in S} P_u$. Define for each $i \in \{1, \dots, m\}$
\[
t_i \;:=\; |B_i \cap R| + \#\{u \in S : i \in I_u\} - 1,
\]
where $I_u = \{i : B_i \cap P_u = \emptyset\}$. We prove by induction on $h_f$ that $t \ge 0$, $R \subseteq U$, and $h_f \neq 2$. For $h_f = 1$, $R = P_u$, so $t = 0$ and $R \subseteq U$. Now fix $h_f \ge 2$ and assume $R' \subseteq \bigcup_{u \in S'} P_u$ for all minimum $r$-edges with $1 \le |S'| < h_f$.

Suppose first that $t_i < 0$ for some $i$; then $B_i \cap R = \emptyset$ and $|B_i \cap P_u| = 1$ for every $u \in S$. We derive a contradiction in three steps:
\begin{enumerate}[label=\textnormal{(\roman*)},leftmargin=*,nosep]
\item \emph{$U \subseteq A_i$:} Otherwise pick $j \in U \setminus A_i$ and work on the proper $r$-ideal minor $(\cN \setminus (D \setminus S)) / j$ with unit capacities on $W \setminus \{j\}$ and capacity $1 + \bone_{j \in P_u}$ at each $u \in S$. Every private minimum edge at $u \in S$ has projected capacity $r$; every minimum $r$-edge whose root intersection is a proper subset $S' \subsetneq S$ and that loses $j$ has $j \in \bigcup_{u \in S'} P_u$ by inductive containment and is compensated by a doubled root in $S'$; every minimum $r$-edge whose root intersection is $S$ and that loses $j$ is compensated because $j \in U$; and every larger edge retains $\ge r$ units. By~\eqref{eq:one-hole-law}, $B_i$ occurs with positive probability. Tightness of all private minimum edges excludes every root in $S$ on that draw (since $B_i \subseteq A_i$ avoids $j$), leaving $f \setminus \{j\}$ uncovered (since $S \subseteq f \setminus \{j\}$ is nonempty and $B_i \cap R = \emptyset$), a contradiction.
\item \emph{Two distinct roots $u, v \in S$ share a bad label $\ell \in I_u \cap I_v$:} By~(i), each $P_u$ ($u \in S$) is an $(r - 1)$-subset of the $(r + 1)$-set $A_i$ meeting the $3$-set $B_i \subseteq A_i$ once, so $P_u = (A_i \setminus B_i) \cup \{b_u\}$ for some $b_u \in B_i$. For any distinct $u, v \in S$, since $|I_u| = m - 3|P_u| = (3r + 1) - 3(r - 1) = 4$ (and similarly $|I_v| = 4$), either $P_u = P_v$ (so $I_u = I_v$ of size $4$) or $P_u \triangle P_v = \{b_u, b_v\}$, giving $\bone_{I_u} - \bone_{I_v} = B(e_{b_v} - e_{b_u})$ whose support has size at most $3 + 3 = 6 < 8 = |I_u| + |I_v|$ (as each column of $B$ has sum $3$); thus $I_u \cap I_v \neq \emptyset$.
\item \emph{Contradiction at the shared bad label $\ell \in I_u \cap I_v$:} Since $|W \setminus U| \ge (3r + 1) - (r + 1) = 2r > r + 1 = |A_\ell|$, choose $j \in W \setminus (U \cup A_\ell)$ and consider $(\cN \setminus (D \setminus S)) / j$ with unit capacities on $W \setminus \{j\}$. If some minimum $r$-edge with root intersection $S$ contains $j$, give one root in $S$ capacity $2$ and the rest $1$; otherwise give all roots in $S$ capacity $1$. Minimum $r$-edges whose root intersection is a proper subset of $S$ avoid $j$ by inductive containment, so the capacities are feasible and some minimum $r$-edge with root intersection $S$ is tight (one through $j$ in the doubled case, or $f$ otherwise). By~\eqref{eq:one-hole-law}, $B_\ell$ occurs with positive probability; because $\ell \in I_u \cap I_v$, its draw requires both $u$ and $v$, hitting that tight minimum $r$-edge at least twice, a contradiction.
\end{enumerate}
Hence $t \ge 0$. Defining $v := \sum_{u \in S} \bone_{P_u} - \bone_R$ (with $\sum v = (h_f - 1)r$), we have $t = (h_f - 1)\bone - B v$ and $\sum t = h_f - 1$. Multiplying by $A^T$ ($A^T B = J + 2 I$) yields
\[
2 v \;=\; (h_f - 1)\bone - A^T t.
\]
Because $t \ge 0$ and $\sum t = h_f - 1$, every entry of $A^T t$ is at most $h_f - 1$, so $v \ge 0$, which means $R \subseteq U$ and completes the induction. Moreover, if $h_f = 2$, then $t = e_i$ for a single index $i$, giving $2v = \bone - \bone_{A_i}$, impossible at every vertex outside $A_i$ (where $2v_x = 1$ is odd).

Finally, by Lemma~\ref{lem:basic-mm}(1), every $w \in W$ belongs to a minimum $r$-edge, so containment forces $W = \bigcup_{u \in D} P_u$ and $|D|(r - 1) \ge |W| = 3r + 1$. This contradicts $|D| = 3$ for all $r \ge 3$ and $|D| = 4$ for $r \in \{3, 4\}$. At $r = 3$, $|W| = 10$, no minimum triple has $|S| = 2$, and any triple with $|S| = 3$ avoids $W$, so the minimum-edge incidence of every vertex in $W$ is determined solely by the private pairs $P_u$ ($u \in D$). The multigraph $(W, \{P_u : u \in D\})$ has no isolated vertex (Lemma~\ref{lem:basic-mm}(1)) and no $2$-vertex component (its two vertices would be twins, contradicting Lemma~\ref{lem:basic-mm}(3)); every component of size $c \ge 3$ has at least $c - 1 \ge \frac{2}{3} c$ edges, giving $|D| \ge \lceil 20/3 \rceil = 7$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:protected-del}]
Suppose (i)--(iii) hold. Among all $j \in W \setminus (K \cup H)$, choose $j$ with inclusion-minimal incident set of minimum $r$-edges of $\cN$. Consider the proper $r$-ideal deletion $\cN \setminus j$ with unit capacities. Because $C \neq \emptyset$, every chosen minimum $r$-edge witnessing $c \in C$ at $a$ avoids $j$ (as $j \notin K$) and survives tightly, so $a$ lies on at least one surviving minimum $r$-edge. Choose a supported draw containing $a$ (probability $1/r$). By tightness of these chosen minimum $r$-edges, this draw avoids $C \cup K$. Since $j \notin H$, at least one $b$-private minimum $r$-edge survives tightly, so the draw contains at most one vertex of $\{b\} \cup H$; meanwhile $e_b$ avoids $j$ (as $P_0 \subseteq H$), so the draw must contain $b$ or a point of $P_0 \subseteq H$. For any other selected ordinary site $w \in W \setminus (K \cup H)$, every minimum $r$-edge of $\cN$ containing $w$ must also contain $j$: no minimum $r$-edge avoids $D$ (since $D$ covers $\cN_r$), an intact $r$-edge through $a$ is already hit at $a$, and an intact $b$-private $r$-edge is already hit at $b$ or $P_0$. Thus the incident set of minimum $r$-edges at $w$ is contained in that of $j$; minimality of $j$ and Lemma~\ref{lem:basic-mm}(3) (no twins) exclude any such $w$. Restoring $j$ yields a cover of $\cN$ avoiding $C$ whose ordinary part has size at most $2$ (namely $j$ plus at most one site of $H$), which covers $\cM$ and contradicts $\tau(\cM) \ge 3$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sharp-dc}]
Write $D = \{a, b\}$. Since $q = r + 1 > r$, $D$ is a transversal of $\cN_r$; because $\tau(\cN_r) \ge 2$, neither $a$ nor $b$ alone covers $\cN_r$, so both roots are active.

(1)--(2) By Lemma~\ref{lem:sharp-displacement}(3), $s \le \ell + 3$. Suppose $s \ge \ell + 2$, so $d = s - 1 > \ell = |C|$. By Lemma~\ref{lem:sharp-displacement}(3), at each root every private minimum $r$-edge contains that root's unique shortest private ordinary trace. If one root (say $a$) had minimum $r$-edge witnesses for all $\ell$ specials of $C$, then $|K| \le \ell(r - 2)$ and $|H| \le r - 1$, giving
\[
|K \cup H| \;\le\; \ell(r - 2) + (r - 1) \;<\; (\ell + 2)r + 1 \;\le\; r s + 1 \;=\; m,
\]
so Lemma~\ref{lem:protected-del} yields a contradiction (since $C \neq \emptyset$ and $s \ge \ell + 2 \ge 3$; see Figure~\ref{fig:lehman-ext}(a)). Thus each root must miss at least one special in every incident minimum $r$-edge. If $s = \ell + 3$, then $d = \ell + 2$, so Lemma~\ref{lem:sharp-displacement}(2) forces $h \le (r + 1) - (\ell + 2) = r - 1 - \ell$, which is the minimum possible value $r - 1 - |C|$; any private edge $e$ lifting a shortest private ordinary trace $P$ of size $r - 1 - \ell$ obeys $r \le |e| \le 1 + |C| + |P| = r$, forcing $e$ to be a private minimum $r$-edge containing \emph{all} $\ell$ specials of $C$, contradicting the condition just proved. Hence $s \le \ell + 2$. For $\ell = 1$, every special has a minimum $r$-edge witness through $a$ or $b$ (Lemma~\ref{lem:basic-mm}(1)), so one root covers $C$ and $s \ge 3$ is impossible, proving~(2).

(3) Suppose $|C| = 2$ ($C = \{c_1, c_2\}$) and $s \ge 4$. By~(1), we must have $s = 4$ ($m = 4r + 1$, $q = r + 1$, $d = 3$), and each root misses one special in all its minimum $r$-edges: without loss of generality, $c_1$ appears in no minimum $r$-edge through $b$, and $c_2$ appears in no minimum $r$-edge through $a$. In particular, no joint minimum $r$-edge contains $c_1$ or $c_2$, and by Lemma~\ref{lem:basic-mm}(1) each special has a private minimum $r$-edge at its own root. By Lemma~\ref{lem:sharp-displacement}(2)--(3), the shortest private traces $P$ (at $a$) and $Q$ (at $b$) cannot have size $r - 3$ (which would require both $c_1$ and $c_2$ in one private minimum) and satisfy $h \le r + 1 - 3 = r - 2$, forcing $|P| = |Q| = r - 2$. Moreover, by Lemma~\ref{lem:sharp-displacement}(3) ($d = 3 > 2$), every $a$-private minimum $r$-edge consists of $\{a\} \cup P$ plus one vertex from $\{c_1\} \cup U_a$ (where $U_a \subseteq W$ is the set of additional private ordinary vertices at $a$), and every $b$-private minimum $r$-edge consists of $\{b\} \cup Q$ plus one vertex from $\{c_2\} \cup U_b$ ($U_b \subseteq W$). We complete the contradiction in three steps (illustrated in Figure~\ref{fig:lehman-ext}(b)).

\emph{Step 1: $|U_a| \le 3$ and $|U_b| \le 3$.} Consider the proper $r$-ideal minor $\cN_1 := (\cN \setminus b) / c_2$. Every edge of $\cM$ retains at least $q = r + 1$ ordinary sites; every original $a$-private edge loses at most $c_2$ (which lies in no $a$-private minimum), so $\min_{h \in E(\cN_1)} |h| = r$. Any original $a$-private edge newly attaining size $r$ in $\cN_1$ had original size $r + 1$ and contained $c_2$, so its ordinary trace had size $r - 2$ or $r - 1 < (r - 2) + 3$ and therefore contained $P$ by Lemma~\ref{lem:sharp-displacement}(3). Hence every minimum $r$-edge of $\cN_1$ has the form $\{a\} \cup P \cup \{w\}$ with $w \in \{c_1\} \cup U'_a$ ($U_a \subseteq U'_a \subseteq W$). In a $\frac{1}{r}$-packing of $\bone_{V(\cN_1)}$ on $\cN_1$, tightness of all minimum $r$-edges places $c_1$ and every vertex of $U'_a$ on the exact same probability-$1/r$ event $\{c_1 \in B_t\}$ (scaled weight $1$). For every core edge $A_i$ of $\cM$, pick a root-free lift $e_i \in E(\cN \setminus \{a, b\})$ with $e_i \cap W = A_i$; on the remaining scaled weight $r - 1$ outside the event $\{c_1 \in B_t\}$, $e_i \setminus \{c_2\}$ must be hit inside $A_i \setminus U'_a$ (since both $c_1$ and $U'_a$ are absent on those draws), giving $|A_i \setminus U'_a| \ge r - 1$ and $|A_i \cap U'_a| \le (r + 1) - (r - 1) = 2$. Since $|P \cup (A_i \cap U'_a)| \le (r - 2) + 2 = r < r + 1 = |A_i|$, pick $j \in A_i \setminus (P \cup U'_a)$ and contract $j$ in $\cN_1$. Because $j$ lies in no minimum $r$-edge of $\cN_1$, $\bone_{V(\cN_1) \setminus \{j\}}$ is still an $r$-cover of $\cN_1 / j$, and the same count on $e_i \setminus \{c_2, j\}$ forces $|A_i \setminus (U'_a \cup \{j\})| \ge r - 1$, i.e., $|A_i \cap U'_a| \le 1$. Summing over all $m = 4r + 1$ core edges gives $(r + 1)|U_a| \le (r + 1)|U'_a| \le 4r + 1 < 4(r + 1)$, so $|U_a| \le 3$; symmetrically $|U_b| \le 3$.

\emph{Step 2: Every vertex in $U_a \cup U_b$ belongs to no other minimum $r$-edge.} Set $Z := W \setminus (P \cup Q \cup U_a \cup U_b)$; then $|Z| \ge (4r + 1) - 2(r - 2) - 6 = 2r - 1 > r - 2$ (for all $r \ge 4$). Every $z \in Z$ lies in no private minimum $r$-edge, so its incident family $J(z)$ of joint minimum $r$-edges is nonempty, and the sets $J(z)$ ($z \in Z$) are pairwise distinct by Lemma~\ref{lem:basic-mm}(3). Pick $j \in Z$ with inclusion-minimal $J(j)$, and consider the $\frac{1}{r}$-packing of $\bone_{V \setminus \{j\}}$ on $\cN \setminus j$. All private minimum $r$-edges survive tightly. On the event $\{b \in B_t\}$ (scaled weight $1$), all of $c_2, Q, U_b$ are absent. If $c_1$ were also absent on a positive-weight draw containing $b$, then $U_a$ would be absent (same event as $c_1$) and at most one point of $P$ could occur (tightness of $\{a, c_1\} \cup P$); any selected $w \in Z \setminus \{j\}$ would satisfy $J(w) \subseteq J(j)$ (any intact joint edge through $w$ already contains $b$), excluded by minimality of $J(j)$ and no twins. Restoring $j$ would leave a special-free cover of $\cM$ of size at most $2 < 4$, impossible. Hence the events $\{b \in B_t\}$ and $\{c_1 \in B_t\}$ (and $\{u \in B_t\}$ for all $u \in U_a$) coincide on a full unit of scaled weight; symmetrically $\{a \in B_t\}$ coincides with $\{c_2 \in B_t\}$ and all of $U_b$. Because $\{a, c_1\} \cup P$ and $\{b, c_2\} \cup Q$ are tight, these two events are disjoint, excluding any overlap of $U_a$ with $Q \cup U_b$ or of $U_b$ with $P$. Moreover, for any prescribed joint minimum $r$-edge $F_0$ ($|F_0 \cap W| = r - 2 < |Z|$), choosing $j \in Z \setminus F_0$ with minimal $J(j)$ among $Z \setminus F_0$ automatically makes $J(j)$ minimal among all of $Z$ (any smaller incident set also omits $F_0$), so $F_0$ survives on $\cN \setminus j$ and the tight event $\{b \in B_t\}$ (resp.\ $\{a \in B_t\}$) excludes all of $U_a$ (resp.\ $U_b$) from $F_0$. Thus every $u \in U_a$ occurs solely in its own $a$-private minimum $r$-edge, and symmetrically for $U_b$.

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[font=\small, >=Stealth]

\begin{scope}[shift={(-4.15, 0)}]
    \node[font=\bfseries\small] at (0, 3.15) {(a) Sharp $(2, 1)$ exclusion ($s \ge 3$)};

    \node[circle, draw=black, fill=accentamber!28, line width=0.9pt, minimum size=0.56cm, font=\scriptsize\bfseries] (a) at (-1.95, 2.25) {$a$};
    \node[diamond, draw=accentblue, fill=accentblue!18, line width=0.9pt, inner sep=2pt, font=\scriptsize\bfseries] (c) at (-0.65, 2.25) {$c$};
    \node[circle, draw=black, fill=accentamber!28, line width=0.9pt, minimum size=0.56cm, font=\scriptsize\bfseries] (b) at (1.15, 2.25) {$b$};

    \draw[draw=black!60, fill=openfill!55, rounded corners=4pt, line width=0.8pt] (-3.30, -1.75) rectangle (3.30, 1.35);
    \node[font=\scriptsize\bfseries, anchor=west] at (-3.18, -1.42) {$W$ ($m = rs + 1 \ge 3r + 1$)};

    \draw[draw=accentblue, fill=accentblue!14, rounded corners=3pt, line width=0.8pt] (-3.05, -0.95) rectangle (-0.75, 0.58);
    \node[font=\scriptsize\bfseries, text=accentblue!90!black] at (-1.90, 0.25) {$K$};
    \node[font=\tiny, text=accentblue!80!black, align=center] at (-1.90, -0.40) {$a$-edge through $c$\\$|K| \le r - 2$};

    \draw[draw=newfill!80!black, fill=priorfill!75, rounded corners=3pt, line width=0.8pt] (-0.45, -0.95) rectangle (2.10, 0.58);
    \node[font=\scriptsize\bfseries, text=newfill!85!black] at (0.82, 0.25) {$H \supseteq P$};
    \node[font=\tiny, text=newfill!80!black, align=center] at (0.82, -0.40) {all $b$-private minima\\$|H| \le r - 1$};

    \node[circle, draw=failline, fill=failfill!30, line width=1.1pt, minimum size=0.52cm, font=\scriptsize\bfseries] (j) at (2.72, -0.15) {$j$};
    \node[font=\tiny\bfseries, text=failline, align=center] at (2.72, -1.18) {minimal\\hole};

    \draw[accentblue, line width=0.9pt] (a) -- (c);
    \draw[accentblue, line width=0.9pt] (a) -- (-2.15, 0.58);
    \draw[accentblue, line width=0.9pt] (c) -- (-1.35, 0.58);
    \draw[newfill!80!black, line width=0.9pt] (b) -- (0.95, 0.58);

    \node[font=\scriptsize, align=center, text=black!75] at (0, -2.35)
        {Deleting $j \notin K \cup H$: a cover with $a$ avoids $c, K$, hits\\
        $\le 1$ site of $H$, leaving $\tau(\cM) \le 2 < 3 \le s$.};
\end{scope}

\begin{scope}[shift={(4.15, 0)}]
    \node[font=\bfseries\small] at (0, 3.15) {(b) Sharp $(2, 2)$ separated specials ($s = 4$)};

    \node[circle, draw=black, fill=accentamber!28, line width=0.9pt, minimum size=0.54cm, font=\scriptsize\bfseries] (a2) at (-2.15, 2.18) {$a$};
    \node[diamond, draw=accentblue, fill=accentblue!18, line width=0.9pt, inner sep=1.2pt, font=\scriptsize\bfseries] (x2) at (-0.85, 2.18) {$c_1$};
    \node[circle, draw=black, fill=accentamber!28, line width=0.9pt, minimum size=0.54cm, font=\scriptsize\bfseries] (b2) at (0.85, 2.18) {$b$};
    \node[diamond, draw=newfill!80!black, fill=priorfill, line width=0.9pt, inner sep=1.2pt, font=\scriptsize\bfseries] (y2) at (2.15, 2.18) {$c_2$};

    \draw[draw=black!60, fill=openfill!55, rounded corners=4pt, line width=0.8pt] (-3.30, -1.75) rectangle (3.30, 1.35);
    \node[font=\scriptsize\bfseries, anchor=east] at (3.18, 1.10) {$W$ ($m = 4r + 1$)};

    \draw[draw=accentblue, fill=accentblue!14, rounded corners=2pt, line width=0.8pt] (-3.10, 0.12) rectangle (-1.58, 0.78);
    \node[font=\tiny\bfseries, text=accentblue!90!black] at (-2.34, 0.45) {$P$ ($r-2$)};
    \draw[draw=accentblue, fill=accentblue!25, rounded corners=2pt, line width=0.8pt] (-1.42, 0.12) rectangle (-0.25, 0.78);
    \node[font=\tiny\bfseries, text=accentblue!90!black] at (-0.84, 0.45) {$U_a$ ($\le 3$)};

    \draw[draw=newfill!80!black, fill=priorfill!75, rounded corners=2pt, line width=0.8pt] (0.25, 0.12) rectangle (1.78, 0.78);
    \node[font=\tiny\bfseries, text=newfill!85!black] at (1.02, 0.45) {$Q$ ($r-2$)};
    \draw[draw=newfill!80!black, fill=newlight!55, rounded corners=2pt, line width=0.8pt] (1.92, 0.12) rectangle (3.10, 0.78);
    \node[font=\tiny\bfseries, text=newfill!85!black] at (2.51, 0.45) {$U_b$ ($\le 3$)};

    \draw[failline, line width=1.0pt, dashed, rounded corners=4pt] (-1.48, 2.58) -- (1.30, 2.58) -- (1.30, 1.72) -- (-0.18, 0.85) -- (-0.18, 0.04) -- (-1.48, 0.04) -- cycle;
    \node[font=\tiny\bfseries, text=failline, fill=white, inner sep=1pt] at (0.0, 2.66) {$T = \{b, c_1\} \cup U_a$};

    \draw[draw=black!55, fill=white, rounded corners=3pt, line width=0.8pt] (-3.10, -1.60) rectangle (3.10, -0.18);
    \node[font=\scriptsize\bfseries, anchor=west] at (-2.98, -0.44) {$Z$ ($|Z| \ge 2r - 1$, only in joint $r$-edges)};

    \draw[draw=failline, fill=failfill!18, rounded corners=2pt, line width=0.8pt] (-2.92, -1.46) rectangle (1.30, -0.72);
    \node[font=\tiny\bfseries, text=failline, align=center] at (-0.81, -1.09) {$(F \setminus T) \cap Z$ ($|F \setminus T| \le r - 2$)\\fixed \emph{before} choosing $j$};
    \node[circle, draw=failline, fill=failfill!35, line width=1.0pt, minimum size=0.46cm, font=\scriptsize\bfseries] (j2) at (2.22, -0.88) {$j$};
    \node[font=\tiny\bfseries, text=failline] at (2.22, -1.36) {$j \in Z \setminus F$};

    \node[font=\scriptsize, align=center, text=black!75] at (0, -2.35)
        {Deleting $j \in Z \setminus F$ forces $(r - 1 - \delta_0) + 2\delta_0$\\
        $= r - 1 + \delta_0 > r - 2$ expected hits in $F \setminus T$.};
\end{scope}

\end{tikzpicture}%
}
\caption{Geometric obstructions in the proof of Theorem~\ref{thm:sharp-dc} ($m = rs + 1$, $r \ge 4$). (a)~In the $(2, 1)$ case ($s \ge 3$), deleting an ordinary site $j \notin K \cup H$ with inclusion-minimal incident set of minimum $r$-edges forces a cover of $\cM$ of size at most $2$. (b)~In the $(2, 2)$ separated-special case ($s = 4$, $C = \{c_1, c_2\}$), fixing a complement witness $F$ for the cover $T = \{b, c_1\} \cup U_a$ of $\cN$ \emph{before} deleting a hole $j \in Z \setminus F$ with inclusion-minimal $J(j)$ forces every site $w \in Z \setminus \{j\}$ with $J(w) \subseteq J(j)$ into $(F \setminus T) \cap Z$; writing $\delta_0 \ge 0$ for the scaled mass of the event $\{b \in B_t,\, c_1 \notin B_t\}$ in the $\frac{1}{r}$-packing on $\cN \setminus j$ then yields the contradiction $r - 1 + \delta_0 \le |F \setminus T| \le r - 2$.}
\label{fig:lehman-ext}
\end{figure}

\emph{Step 3: Fixed transversal $T = \{b, c_1\} \cup U_a$ and witness chosen before the final hole.} We first verify that $T := \{b, c_1\} \cup U_a$ is a cover of $\cN$. If $U_a \neq \emptyset$, pick $u \in U_a$ and form $\cN \setminus u$: every joint minimum $r$-edge and both private minimum $r$-edges containing $c_1$ or $c_2$ survive by Step~2. On the event $\{b \in B_t\}$ of $\cN \setminus u$, all of $c_2, Q, U_b, Z$ are absent (since every $z \in Z$ lies in a surviving joint minimum $r$-edge through $b$); outside $\{c_1 \in B_t\}$, all of $U_a \setminus \{u\}$ are absent and at most one point of $P$ occurs, leaving at most two ordinary sites after restoring $u$, impossible. Hence $\{b \in B_t\}$ coincides with $\{c_1 \in B_t\}$, excluding $a$ and $P$ on that event, so restoring $u$ yields a cover of $\cN$ contained in $T$. If $U_a = \emptyset$, form $\cN \setminus c_1$: every $p \in P$ must belong to a $b$-private or joint minimum $r$-edge (else its sole minimum $r$-edge is $\{a, c_1\} \cup P$, making $p$ a twin of $c_1$ contrary to Lemma~\ref{lem:basic-mm}(3)). On the event $\{b \in B_t\}$ of $\cN \setminus c_1$, every $p \in P$ and every vertex of $W \setminus P$ is excluded by its $b$-private or joint witness, $c_2$ is excluded by $\{b, c_2\} \cup Q$, and $a$ is excluded by a surviving joint minimum ($Z \neq \emptyset$), so restoring $c_1$ yields the cover $\{b, c_1\} = T$ of $\cN$.

By Lemma~\ref{lem:basic-mm}(4) applied to the nonempty cover $T$, there exists an edge $F \in E(\cN)$ with $|F \setminus T| \le r - 2$. Because $Z$ is disjoint from $T$ and $|Z| \ge 2r - 1 > r - 2$, we may select $j \in Z \setminus F$ with inclusion-minimal $J(j)$ among $Z \setminus F$. Then every $w \in Z \setminus \{j\}$ with $J(w) \subseteq J(j)$ must lie in $F \setminus T$.

Finally, form the $\frac{1}{r}$-packing of $\bone_{V \setminus \{j\}}$ on $\cN \setminus j$, using unnormalized mass $r$ in total. All private minima survive, so $T = \{b, c_1\} \cup U_a$ is hit only on the union of the unit-mass event $\{b \in B_t\}$ and the unit-mass event $\{c_1 \in B_t\}$. Let $\delta_0 \ge 0$ be the mass of the event $\{b \in B_t,\, c_1 \notin B_t\}$; then the union of the two events has mass $1 + \delta_0$, leaving mass $r - 1 - \delta_0$ completely avoiding $T$. On every draw avoiding $T$, the surviving edge $F$ requires at least $1$ hit in $F \setminus T$. On every draw in $\{b \in B_t,\, c_1 \notin B_t\}$ (mass $\delta_0$), there are no specials, no sites of $U_a \cup Q \cup U_b$, and at most one site of $P$; restoring $j$ must cover $\cM$ ($\tau(\cM) = 4$), so at least \emph{two} selected sites $w_1, w_2 \in Z \setminus \{j\}$ are required, both satisfying $J(w_i) \subseteq J(j)$ and hence both lying in $F \setminus T$. Summing expected hits inside $F \setminus T$ gives
\[
|F \setminus T| \;\ge\; (r - 1 - \delta_0)\cdot 1 + \delta_0 \cdot 2 \;=\; r - 1 + \delta_0 \;>\; r - 2 \;\ge\; |F \setminus T|,
\]
a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:larger-order}]
(1) Fix any index $k \in \{1, \dots, m\}$ and any matched site $x \in A_k \cap B_k$ (there are $d + 1$ choices of $x$). Set $H_{k, x} := (B_k \setminus A_k) \cup \{x\}$, of size $s - d$. Every edge $A_i$ meets $H_{k, x}$ in at most one vertex (for $i = k$, $A_k \cap H_{k, x} = \{x\}$; for $i \neq k$, $|A_i \cap B_k| = 1$). Defining weights $\alpha_i := (1 - |A_i \cap H_{k, x}|)/d \ge 0$, the identity $B^T A = J + d I$ gives $\sum_i \alpha_i = q - 1$ and $\sum_i \alpha_i \bone_{B_i} = \bone_W - \bone_{H_{k, x}}$. If $q = r + 1$, then $\sum_i \alpha_i = r$ and $y := \bone_W - \bone_{H_{k, x}}$ is an integral capacity vector on $W$ of total weight $m - (s - d) = (r + 1)s - d - s + d = r s$. If $d = 1$ and $q \ge r + 1$, then $\alpha_i \in \{0, 1\}$ selects $q - 1$ pairwise-disjoint covers $B_i$; trimming uniformly to any $r$ of them yields an integral capacity vector $y \in \{0, 1\}^W$ of total weight $r s$. In either case, $y \in \{0, 1\}^W$ has total weight $r s$ and unused site set $H' := \{w \in W : y_w = 0\}$ of size $m - r s$ (with $H' = H_{k, x}$ when $q = r + 1$).

On each resulting test vector $y$ (which is a sum $\sum_i \lambda_i \bone_{B_i}$ with $\sum_i \lambda_i = r$), set $h_y := \min_S y(S)$ over all $u$-private ordinary traces $S$, and assign capacity $r - h_y \ge 0$ at $u$ on the proper $r$-ideal minor $(\cN \setminus (D \setminus \{u\})) / C$. Because $y$ packs $r$ covers of $\cM$ and every $u$-private edge receives at least $(r - h_y) + h_y = r$, the capacities are feasible. Total ordinary capacity $r s$ forces every draw to select a minimum cover $B_i$ and saturate $y$; nonsingularity of $B$ uniquely determines the scaled cover weights as $\lambda_i$. Every bad cover ($g_i = 0$) requires $u$, so the root capacity $r - h_y$ satisfies $r - h_y \ge \sum_i \lambda_i (1 - g_i) = r - \sum_i \lambda_i g_i$, giving $h_y \le \sum_i \lambda_i g_i$. Conversely, every $u$-private trace hits every good cover, so $h_y \ge \sum_i \lambda_i g_i$, forcing equality $h_y = \sum_i \lambda_i g_i$. Since every $u$-private trace $S$ has size at least $h$, we have $y(P) = |P| - |H' \cap P| = h - |H' \cap P|$ and $h_y = \min_S (|S| - |H' \cap S|) \ge h - |H'|$, so
\[
\sum_{i = 1}^m \lambda_i e_i \;=\; y(P) - \sum_{i = 1}^m \lambda_i g_i \;=\; y(P) - h_y \;\le\; |H'| - |H' \cap P| \;=\; |H' \setminus P|.
\]
Uniformly average over all $m(d + 1)$ pairs $(k, x)$ (and over all $\binom{q - 1}{r}$ trimmings when $d = 1$): by the diagonal of $A^T B = J + d I$, each vertex $w \in W$ is an unmatched member of $s - d - 1$ covers and a matched member of $d + 1$ covers, so its hole probability in $H_{k, x}$ is $\frac{(s - d - 1)(d + 1) + (d + 1)}{m(d + 1)} = \frac{s - d}{m}$. Each cover $B_i$ has mean weight $(q - 1)/m$ before trimming and $r/m$ after trimming, while each vertex $w \in W$ has mean unused capacity $(m - r s)/m$. Averaging the displayed inequality gives $\frac{r}{m}\sum_i e_i \le \frac{m - r s}{m}(m - h)$, proving~\eqref{eq:excess-bound}.

(2) Extend the given list of at most $r$ covers to length $r$ by repeating one of its covers, and let $y := \sum_{j = 1}^r \bone_{B_{i_j}}$ be the sum of their incidence vectors on $W$ (so $\sum_{w \in W} y_w = r s$, and $y$ covers every edge of $\cM$ to width $r$). Put $h_y := \min_S y(S)$ over all $u$-private traces $S$, and assign capacity $\max(0, r - h_y)$ at $u$ on $(\cN \setminus (D \setminus \{u\})) / C$. As in~(1), total ordinary capacity $r s$ and nonsingularity of $B$ uniquely force the scaled cover weights to equal the list multiplicities. Let $g$ be the number of good covers in this extended length-$r$ list; since at least one bad cover is listed, $r - g \ge 1$ units of bad draws require $u$, forcing $\max(0, r - h_y) \ge r - g \ge 1$, so $r - h_y \ge r - g$ and hence $h_y \le g$. On the other hand, every $u$-private trace $S$ meets each of the $g$ good copies at least once, so $y(S) \ge g$. Thus any $u$-private trace $S$ attaining $h_y = g$ must avoid every listed bad cover and meet each listed good cover exactly once.

(3) \emph{Thin three-covers ($q = r + 1, s = 3, d = 1$):} If a good triple $B_i$ lay inside $Z_b$, at most three bad triples would cover $B_i$; listing those ($\le 3 \le r$) bad triples in~(2) would give a private trace missing $B_i$, contradicting goodness. If two forced vertices $v_1, v_2$ lay in a good triple $B_0$, list at most two bad triples covering the two points of $B_1 \setminus \{v_1\}$ (for the good triple $B_1$ forcing $v_1$), at most two bad triples covering $B_2 \setminus \{v_2\}$, and $B_0$ itself (at most $5 \le r$ listed triples, including at least one bad triple since $B_1 \setminus \{v_1\} \subseteq Z_b$ is nonempty): the trace $S$ from~(2) must contain both $v_1$ (to hit $B_1$) and $v_2$ (to hit $B_2$), hitting $B_0$ twice and contradicting exactness on $B_0$. Similarly, on an odd cycle of $k$ vertices joined by good triples whose third points in $Z_b$ are covered by $c \ge 1$ bad triples with $k + c \le r$, listing the $c$ bad triples and $k$ good triples forces the trace indicator to alternate $0, 1$ around an odd cycle, impossible.

\emph{Wider odd cycles ($s = 2, d = 1, m = 2q - 1$):} A shortest trace $P$ of size $h \le r - 1$ hits at most $2r - 2$ cycle edges, leaving at least $m - (2r - 2) \ge 3$ bad edges. Suppose a maximal run of consecutive good edges has odd length $2k + 1$ ($2k + 1 \le 2r - 2 \implies k \le r - 2$). List its two bounding bad edges together with the $k$ even-numbered good edges of the run (total $k + 2 \le r$ edges). By~(2), the resulting trace $S$ avoids both endpoints of the run; hitting the first good edge forces the second vertex into $S$, exactness on the second forces the third vertex out, and iterating leaves the $(2k + 1)$-st good edge uncovered, a contradiction. Hence every maximal good run has even length $2t_i$, so the number of good edges is even and $\Lambda = \sum_{i = 1}^m (|B_i \cap P| - g_i) = 2h - (\text{\# good edges})$ is even.

Finally, suppose $q = r + 2$ ($m = 2r + 3$), good edges exist, the equal number of alternating maximal good and bad runs have lengths $2t_i$ and $b_i$, and $o \ge 3$ of the $b_i$ are odd. Each even good path of length $2t_i$ has a unique minimum vertex cover $R_i$ consisting of its $t_i$ odd-position internal vertices; let $R := \bigcup_i R_i$. In each bad run of length $b_i$, list an edge cover of all its $b_i + 1$ vertices using $\lfloor b_i / 2 \rfloor + 1$ bad edges (pairing successive vertices and adding the last edge if needed), and in each good run list its $t_i - 1$ interior even-numbered edges $2, 4, \dots, 2t_i - 2$. Because every vertex of every bad run (including both endpoints of every good run) is excluded and the even good edges force exactness, every vertex outside $R$ is excluded while $R$ itself is forced. The total number of listed edges is
\[
\sum_i (t_i - 1) + \sum_i \left(\left\lfloor \frac{b_i}{2} \right\rfloor + 1\right) \;=\; \sum_i t_i + \sum_i \left\lfloor \frac{b_i}{2} \right\rfloor \;=\; \frac{2r + 3 - o}{2} \;\le\; r \qquad (o \ge 3).
\]
By~(2), $R$ itself is a $u$-private trace. Since every $u$-private trace must cover all the vertex-disjoint even good paths, every trace has size at least $|R|$ with equality only at $R$; thus $h = |R| = \sum_i t_i$, $\Lambda = 0$, and $R$ is unique.
\end{proof}

\section*{Acknowledgments}

This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author takes full responsibility for the paper.

\end{document}